\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amssymb,mathtools,enumitem}
\usepackage[margin=25mm,headheight=12pt,headsep=10pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\newcommand{\Zalg}{\mathcal Z}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Prob}{Prob}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.5em}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Property (SI) for Jiang-Su stabilized reduced group C*-algebras},pdfauthor={Xin Ma and Sheng Yin}}
\title[Property (SI) for reduced group algebras]{Property \textup{(SI)} for Jiang--Su stabilized\\ reduced group $C^*$-algebras}
\author{Xin Ma}
\address{Institute for Advanced Study in Mathematics, Harbin Institute of Technology, Harbin, 150001, China}
\email{xma17@hit.edu.cn}
\author{Sheng Yin}
\address{Institute for Advanced Study in Mathematics, Harbin Institute of Technology, Harbin, 150001, China}
\email{sheng.yin@hit.edu.cn}
\subjclass[2020]{46L05, 46L35, 46L55, 20F65, 20F67}
\keywords{Property (SI), Jiang--Su algebra, reduced group $C^*$-algebras, hyperbolic groups, relatively hyperbolic groups, graph products, bi-exactness, pure $C^*$-algebras}
\date{\today}
\begin{document}
\raggedbottom
\begin{abstract}
We prove that $C_r^*(G)\otimes\Zalg$ has property \textup{(SI)} for every non-elementary hyperbolic group $G$.
For relatively hyperbolic groups with exact peripheral subgroups we characterize nuclear compression by testing compressions of the peripheral group $C^*$-algebras by projections in $L(G)$ of vanishing trace.
For graph products of amenable groups we show that nuclear compression is equivalent to bi-exactness.
We also construct a $C^*$-simple acylindrically hyperbolic group for which property \textup{(SI)} fails after Jiang--Su stabilization.
We exhibit two strongly outer $\mathbb Z$-actions on $C_r^*(\mathbb F_2)\otimes\Zalg$ whose crossed products have the same Elliott invariant and scaled Cuntz semigroup but differ in property~\textup{(SI)}.
We also show that property~\textup{(SI)} can fail in inductive limits of $\Zalg$-stable algebras with property~\textup{(SI)}, and we establish sufficient conditions for pureness of crossed products and equivariant property~\textup{(SI)} under amenable group actions.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}\label{sec:intro}

Let $G$ be a countable discrete group, and let $\Zalg$ be the Jiang--Su algebra.
This paper studies property \textup{(SI)} for the minimal tensor product $A_G:=D_G\otimes\Zalg$ of the reduced group $C^*$-algebra $D_G:=C_r^*(G)$ with $\Zalg$.
Property \textup{(SI)} is a comparison property in the central sequence algebra $F_\omega(A)$ of a unital $C^*$-algebra $A$ (Definition~\ref{def:si}).
It asks that, for every central positive contraction $e$ that is uniformly small in trace and every central positive contraction $f$ whose powers stay uniformly large in trace, there be a central sequence $s$ with $s^*s=e$ on which $f$ acts as a unit.

Sato introduced property \textup{(SI)} in terms of projections \cite[Definition~3.3]{Sat09} and later formulated it using positive contractions \cite[Definition~3.3]{Sat10}.
Matui and Sato \cite[Theorem~1.1 and Definition~4.1]{MS12} used property \textup{(SI)} to deduce $\Zalg$-absorption from strict comparison for unital separable simple infinite-dimensional nuclear $C^*$-algebras with finitely many extremal traces (see also \cite{KR14}).
Outside the nuclear setting, even when $\Zalg$-absorption is built in by tensoring with $\Zalg$, the comparison required by property \textup{(SI)} is subtle because the comparing element must lie in the central sequence algebra of the tensor product.
In particular, Schafhauser, Tikuisis and White asked whether $C_r^*(\mathbb F_2)\otimes\Zalg$ has property \textup{(SI)} \cite[Problem~XCIII]{STW25}.
For $G=\mathbb F_2$, Theorem~\ref{intro:hyp} answers this question affirmatively.

Our approach passes through an analytic property of the group, which we call nuclear compression (Definition~\ref{def:nc}).
It requires that compressions of $D_G$ by sequences of projections in the group von Neumann algebra $L(G)$ whose traces tend to zero be nuclear as maps into the norm ultrapower.
Two further properties of the group enter the argument.
Weak amenability asks for finitely supported functions converging pointwise to one whose associated Schur multipliers are uniformly completely bounded, and the optimal bound is the Cowling--Haagerup constant (Definition~\ref{def:wa}).
Bi-exactness asks that an exact group admit a map into its probability measures that is asymptotically equivariant for left multiplication and asymptotically invariant under right multiplication (Definition~\ref{def:biexact}).
The remaining notation, including the ultrapowers used below, is fixed in Section~\ref{sec:prelim}.

Our first main result concerns non-elementary hyperbolic groups.

\begin{maintheorem}[Theorem~\ref{thm:hyp}]\label{intro:hyp}
Let $G$ be a non-elementary hyperbolic group.
Then $A_G$ has property \textup{(SI)}.
Moreover, for each positive contraction $h\in F_\omega(D_G)$ with $\tau_\omega(h)=0$, the map
\[
                         D_G\longrightarrow (D_G)_\omega,\qquad a\longmapsto ha
\]
is nuclear.
\end{maintheorem}

The following general criterion isolates the role of nuclear compression; $C^*$-simplicity is recalled in Section~\ref{sec:prelim}.

\begin{maintheorem}[Theorem~\ref{thm:analytic}]\label{intro:analytic}
Suppose $G$ is countably infinite, $C^*$-simple, weakly amenable and bi-exact.
If $G$ has nuclear compression, then $A_G$ has property \textup{(SI)}.
\end{maintheorem}

To apply Theorem~\ref{intro:analytic}, one has to verify nuclear compression.
For exact groups, nuclear compression is equivalent to nuclearity of compressions into tracial ultraproducts of normalized corners $(q_nL(G)q_n,\tau/t_n)$ (Theorem~\ref{thm:tracial}), and for relatively hyperbolic groups with exact peripheral subgroups it is characterized by testing the peripheral group $C^*$-algebras in these tracial ultraproducts.
The relevant notions of non-elementary groups and finite radicals are recalled in Section~\ref{sec:prelim}.

\begin{maintheorem}[Theorem~\ref{thm:relative} and Corollaries~\ref{cor:relative-nc} and~\ref{cor:relative-si}]\label{intro:relative}
Let $G$ be a countable group hyperbolic relative to a finite family of exact subgroups $H_1,\ldots,H_m$.
Then $G$ has nuclear compression if and only if for every $\omega$ and all nonzero projections $q_n\in L(G)$ with $t_n:=\tau(q_n)\to_\omega0$, each of the maps
\[
 C_r^*(H_i)\longrightarrow
       \prod\nolimits^\omega(q_n L(G)q_n,\tau/t_n),\qquad
                       a\longmapsto[(q_na q_n)]
\]
is nuclear.
In particular $G$ has nuclear compression if every $H_i$ is amenable or is isomorphic to a subgroup of a hyperbolic group.
If $G$ is finitely generated, non-elementary, has trivial finite radical and the $H_i$ are finitely generated of polynomial growth, then $A_G$ has property \textup{(SI)}.
\end{maintheorem}

For graph products of amenable groups, nuclear compression is characterized by bi-exactness and by a condition on the defining graph.

\begin{maintheorem}[Theorem~\ref{thm:graph} and Corollary~\ref{cor:graph-si}]\label{intro:graph}
Let $P$ be the graph product of countably many nontrivial countable amenable groups.
The following are equivalent.
\begin{enumerate}
\item $P$ is bi-exact.
\item $P$ has nuclear compression.
\item There are no disjoint sets of vertices joined by all possible edges between the two sets such that one set generates a nonamenable subgroup and the other generates an infinite subgroup.
\end{enumerate}
If these conditions hold and $P$ is infinite and $C^*$-simple, then $A_P$ has property \textup{(SI)}.
\end{maintheorem}

Special cases of the equivalence \textup{(i)}$\Leftrightarrow$\textup{(iii)} and related strong solidity dichotomies were previously obtained for Coxeter groups, virtually cocompact special groups, and certain finite-group or finite-dimensional graph products \cite{BC24,BGO25,Oya24,Hos26,KEY26}; see Section~\ref{proof:d}.

Finally, the remaining hypotheses of Theorem~\ref{intro:analytic} do not imply property \textup{(SI)} without nuclear compression.

\begin{maintheorem}[Theorem~\ref{thm:failure}]\label{intro:failure}
There is a countably infinite $C^*$-simple acylindrically hyperbolic group $G$ with trivial finite radical which is bi-exact and has Cowling--Haagerup constant one, such that $D_G\otimes B$ fails property \textup{(SI)} for every unital $C^*$-algebra $B$ admitting a tracial state.
Moreover, $G$ is the increasing union of malnormal non-elementary hyperbolic subgroups $G_j$ with trivial finite radical.
\end{maintheorem}

The theorems are related as follows.
Theorem~\ref{intro:analytic} is the general criterion.
The proofs of Theorems~\ref{intro:hyp}, \ref{intro:relative} and~\ref{intro:graph} verify nuclear compression for the respective classes of groups.
Their assertions about property \textup{(SI)} then follow from Theorem~\ref{intro:analytic} or, for Theorem~\ref{intro:hyp}, from the results behind it applied to the summands determined by the finite radical.
The group $G$ of Theorem~\ref{intro:failure} is countably infinite, $C^*$-simple and bi-exact, and it is weakly amenable since its Cowling--Haagerup constant is one.
Taking $B=\Zalg$ in Theorem~\ref{intro:failure} shows that $A_G$ fails property \textup{(SI)}, so $G$ does not have nuclear compression by Theorem~\ref{intro:analytic} (Corollary~\ref{cor:no-nc}).
Hence the implication from bi-exactness to nuclear compression in Theorem~\ref{intro:graph} does not extend beyond graph products of amenable groups (Remark~\ref{rem:graph-limit}).

Theorems~\ref{intro:hyp} and~\ref{intro:failure} also show that property \textup{(SI)} can be lost in an inductive limit with injective connecting maps, even after tensoring every algebra with $\Zalg$.
The failure in the limit answers a question in \cite[p.~3198]{Kir12} about the converse implication from $\Zalg$-stability.
A different failure occurs for crossed products of $C_r^*(\mathbb F_2)\otimes\Zalg$ by $\mathbb Z$.
For an infinite order monodromy $P\in\mathrm{SL}_2(\mathbb Z)$ we show that the crossed product has property \textup{(SI)} precisely when $|\Tr P|>2$ (Theorem~\ref{thm:monodromy}).
One can therefore arrange that two strongly outer actions give crossed products with the same Elliott invariant and scaled Cuntz semigroup but different answers for property \textup{(SI)} (Corollary~\ref{cor:equal-invariants}).

Our results and methods also bear on two further questions in \cite[Problems~XCII and~XCV]{STW25}.
The tensor square of $C_r^*(\mathbb F_2)\otimes\Zalg$ gives a counterexample to the first assertion of Problem~XCV (Corollary~\ref{cor:tensor-square}).
For Problem~XCII we consider actions of countable discrete amenable groups on simple separable infinite-dimensional unital $C^*$-algebras with unique trace.
If the algebra is pure and its trace is the only normalized $2$-quasitrace, then every strongly outer action has pure crossed product (Theorem~\ref{thm:pure-action}).
If the algebra absorbs $\Zalg$ and has property \textup{(SI)}, faithfulness on the tracial central sequence algebra gives equivariant property \textup{(SI)} for the action.
In this case every intermediate algebra absorbs $\Zalg$ (Theorem~\ref{thm:invariant-witness}).

The paper is organized as follows.
In Section~\ref{sec:prelim}, we fix notation and recall property~\textup{(SI)}, nuclear compression, weak amenability and bi-exactness.
In Section~\ref{sec:nc}, we characterize nuclear compression through tracial ultraproducts of normalized corners and deduce nuclearity of multiplication by central sequences of trace zero under weak amenability (Theorems~\ref{thm:tracial} and~\ref{thm:mult}).
In Section~\ref{sec:si}, we obtain property~\textup{(SI)} from nuclearity of multiplication by such central sequences via excision and dimension-drop algebras, and prove Theorem~\ref{intro:analytic} (Theorems~\ref{thm:abstract} and~\ref{thm:analytic}).
Section~\ref{sec:spatial} develops a row estimate (Lemma~\ref{lem:levels}), a self-improving bound for operators split into blocks of group elements and its form for geodesic words (Propositions~\ref{prop:boot} and~\ref{prop:geodesic}), a comparison with the minimal tensor norm (Proposition~\ref{prop:tensor}), a permutation bound for powers (Proposition~\ref{prop:powers}) and an amenable-stabilizer criterion for actions on Stone--\v Cech compactifications (Lemma~\ref{lem:stone-cech}).
In Section~\ref{proof:c}, we combine these estimates with geometric estimates on the coned-off relative Cayley graph and a Fourier multiplier extension from peripheral subgroups (Proposition~\ref{prop:extend}) to prove Theorem~\ref{intro:relative}.
In Section~\ref{proof:a}, we deduce Theorem~\ref{intro:hyp} by applying Theorem~\ref{thm:relative} with the empty peripheral family and decomposing over the finite radical.
Section~\ref{proof:d} proves Theorem~\ref{intro:graph} by applying the estimates of Section~\ref{sec:spatial} to reduced syllable splittings in graph products.
Section~\ref{proof:e} constructs an increasing union of malnormal hyperbolic subgroups together with a quadratic form obstructing the comparison witness in property~\textup{(SI)}, proving Theorem~\ref{intro:failure}, and deduces that the resulting group is bi-exact without nuclear compression (Corollary~\ref{cor:no-nc}).
Section~\ref{sec:applications} treats excision, quasitraces and central sequences in tensor products.
Section~\ref{sec:monodromy} applies a slice at an amenable subgroup to once-punctured torus bundles and computes the invariants of the examples.
Finally, Section~\ref{sec:actions} studies pureness of crossed products and equivariant property \textup{(SI)}.

\subsection*{Disclosure of AI Assistance}
The authors used \href{https://github.com/vtejdn/acme}{ACME}, a framework for autonomous and collaborative mathematical exploration, in this research.
The authors set the research objectives, contributed mathematical insights and guided key decisions.
Within this framework, AI agents autonomously explored possible solutions and proof strategies.
This manuscript records the exploration and its findings, which are shared openly for interested readers.

\section{Preliminaries}\label{sec:prelim}

In this section, we fix notation and recall the definitions used throughout the paper.

\subsection{Group algebras and ultrapowers}
Let $G$ be a countable discrete group.
We write $D_G:=C_r^*(G)$, $M_G:=L(G)$ and $A_G:=D_G\otimes\Zalg$, where $\Zalg$ is the Jiang--Su algebra \cite{JS99} and $\otimes$ is the minimal tensor product.
We use $\odot$ for the algebraic tensor product and take inner products linear in the first variable.
We denote the left regular unitaries by $u_g$, the group trace by $\tau$, the Fourier coefficients by $\widehat x(g):=\tau(xu_g^*)$ and the trace-preserving expectation onto $L(H)$ by $E_H$ for $H\le G$.

Let $\omega$ be a free ultrafilter on $\mathbb N$.
For a unital $C^*$-algebra $A$ with tracial state space $T(A)\ne\varnothing$, put
\[
 A_\omega:=\ell^\infty(\mathbb N,A)/\{(a_n):\lim_\omega\|a_n\|=0\},\qquad
 F_\omega(A):=A_\omega\cap A',\qquad
 \tau_\omega([(a_n)]):=\lim_\omega\tau(a_n).
\]
We write $M^\omega$ for the tracial ultrapower of a finite von Neumann algebra with a specified faithful normal tracial state, using the $2$-norm in the ideal.
We also put
\[
 J_A=J_{A,\omega}:=\{[(a_n)]:\lim_\omega\sup_{\tau\in T(A)}\tau(a_n^*a_n)=0\}.
\]

\subsection{Property (SI)}
\begin{definition}\label{def:si}
Let $A$ be a unital $C^*$-algebra with $T(A)\ne\varnothing$.
We say that $A$ has property \textup{(SI)} \cite[Definition~4.1]{MS12}, \cite[Definition~2.6]{KR14} if for every free ultrafilter $\omega$ on $\mathbb N$ and all positive contractions $e=[(e_n)],f=[(f_n)]\in F_\omega(A)$, represented by positive contractive lifts $(e_n),(f_n)$, satisfying
\[
 e\in J_A,
 \qquad \inf_{m\ge1}\lim_\omega\inf_{\tau\in T(A)}\tau(f_n^m)>0
\]
there exists $s\in F_\omega(A)$ with $s^*s=e$ and $fs=s$.
We call such pairs $(e,f)$ admissible.
If the condition holds for a fixed free ultrafilter $\omega$, we say that $A$ has property \textup{(SI)} at $\omega$.
\end{definition}

We allow arbitrary unital $C^*$-algebras with $T(A)\ne\varnothing$.
For simple unital algebras \cite[Definition~2.6]{KR14} uses a fixed $\omega$.
In the separable simple case \cite[Lemma~5.2]{KR14} identifies the conditions for one and for every $\omega$ with the original sequence formulation of \cite[Definition~4.1]{MS12}.

\subsection{Nuclear compression}
A completely positive map is nuclear if it is a point-norm limit of completely positive factorizations through matrices (see \cite[Definition~2.1.1]{BO08}).
\begin{definition}\label{def:nc}
We say $G$ has \emph{nuclear compression} if for every $\omega$ and projections $q_n\in M_G$ whose traces $t_n:=\tau(q_n)$ satisfy $t_n\to_\omega0$, the compression $a\mapsto qaq$ from $D_G$ to $q(M_G)_\omega q$ is nuclear, where $q:=[(q_n)]$.
For $q_n\ne0$ we also use
\[
 N_q:=\prod\nolimits^\omega(q_nM_Gq_n,\tau/t_n),\qquad
 \sigma_q([(b_n)]):=\lim_\omega\tau(b_n)/t_n,\qquad
 \Phi_q(a):=[(q_naq_n)]\in N_q.
\]
Here we divide out the sequences with $\|b_n\|_2/\sqrt{t_n}\to_\omega0$.
\end{definition}

To characterize nuclearity of the tracial compressions $\Phi_q$ via minimal tensor norms (Section~\ref{b:spatial}), we associate to any completely positive map $\Phi\colon B\to N$ from a unital $C^*$-algebra $B$ to a finite von Neumann algebra $N$ with faithful normal tracial state $\sigma$ the linear functional $\Omega_\Phi$ on $B\odot N^{\mathrm{op}}$ determined by $\Omega_\Phi(a\otimes b^{\mathrm{op}}):=\sigma(\Phi(a)b)$.

\subsection{Approximation properties of groups}
A group $G$ is $C^*$-simple if $D_G$ is simple (see \cite{BKKO17}).
It is exact if minimal tensoring with $D_G$ preserves short exact sequences of $C^*$-algebras (see \cite[Theorem~3]{Oza00} and \cite[Section~5.1]{BO08}).

\begin{definition}\label{def:wa}
A countable discrete group $G$ is weakly amenable \cite{CH89}, \cite[Section~12.3]{BO08} if there are finitely supported functions $\varphi_i$ on $G$ converging pointwise to $1$ such that the Herz--Schur norms of the $\varphi_i$, that is, the completely bounded Schur multiplier norms of the matrices $[\varphi_i(st^{-1})]_{s,t\in G}$, are uniformly bounded.
The infimum of the uniform bounds is the Cowling--Haagerup constant of $G$.
\end{definition}

Let $\Prob(G)\subset\ell^1(G)$ denote the set of probability measures on $G$, on which $G$ acts by left translation.

\begin{definition}\label{def:biexact}
We call $G$ bi-exact \cite{Oza04}, \cite[Section~15.2]{BO08} if it is exact and admits $\mu\colon G\to\Prob(G)$ with $\|\mu(sgt)-s\mu(g)\|_1\to0$ as $g$ leaves finite sets, for all $s,t\in G$.
\end{definition}

Equivalently, $G$ is bi-exact if and only if the left-right translation action of $G\times G$ on the Stone--\v Cech remainder $\partial G:=\beta G\setminus G$ is topologically amenable \cite[Definition~2.3 and Lemma~2.4]{PV14}; see also \cite[Section~15.2]{BO08}.

\subsection{Hyperbolic and relatively hyperbolic groups}
Throughout, a hyperbolic group means a word-hyperbolic group \cite{Gro87}.
For a countable discrete group $G$ and a finite family of subgroups $H_1,\ldots,H_m$, we say that $G$ is hyperbolic relative to $H_1,\ldots,H_m$ if there exists a finite symmetric relative generating set $S\subset G\setminus\{1\}$ such that the coned-off relative Cayley graph is hyperbolic and the peripheral relative metrics are proper, equivalently such that the coned-off relative Cayley graph is hyperbolic and fine; see \cite[Definition~4.25 and Proposition~4.28]{DGO17} and \cite[Sections~3--5 and Theorem~5.1]{Hru10} for the equivalence of standard formulations for countable groups, and Section~\ref{c:geo} for the explicit graph and metric conventions used below.
For acylindrically hyperbolic groups, see \cite[Definition~1.3]{Osi16}.
A hyperbolic group is non-elementary if it is not virtually cyclic.
A relatively hyperbolic group is non-elementary if it is neither virtually cyclic nor equal to one of its peripheral subgroups.
The finite radical of a group, when it exists, is its largest finite normal subgroup.

\subsection{A bimodule representation}\label{sec:column}
Let $q=[(q_n)]$ be as in Definition~\ref{def:nc} with all $q_n\ne0$, and write $M:=M_G$.

\begin{definition}\label{def:column}
In the Hilbert space ultraproduct of the closed subspaces $L^2(M,\tau/t_n)q_n:=\overline{Mq_n}\subset L^2(M,\tau/t_n)$, let $\mathcal K_q^0$ be the subspace of classes $x=[(x_n)]$ represented by uniformly bounded sequences $(x_n)$ with $x_n\in Mq_n$ and $\sup_n\|x_n\|<\infty$, and let $\mathcal K_q$ be the closure of $\mathcal K_q^0$.
For $a\in M$ and $b=[(b_n)]\in N_q$, put
\[
 \pi_q(a\otimes b^{\mathrm{op}})x:=[(ax_nb_n)],\qquad
 \Phi_x(a):=[(x_n^*ax_n)]\in N_q\qquad(x\in\mathcal K_q^0).
\]
\end{definition}

The right action descends by $\|x_nb_n\|_2\le\|x_n\|\|b_n\|_2$ and is bounded by the quotient norm.
It is normal since its vector functionals on $\mathcal K_q^0$ have densities $\Phi_x(1)$.
It commutes with left multiplication by bounded sequences in $M$.
The vector functional of $\pi_q$ at $x\in\mathcal K_q^0$ is $\Omega_{\Phi_x}$, with $\Phi_\xi=\Phi_q$ for $\xi=[(q_n)]$.

\section{Nuclear compression and tracial ultraproduct criteria}\label{sec:nc}

In this section, we characterize nuclear compression through the tracial ultraproducts $N_q$ of normalized corners $(q_nM_Gq_n,\tau/t_n)$ and prove nuclearity of multiplication by central sequences of trace zero under weak amenability.
We first pass from the tracial ultraproducts $N_q$ to compressions in the norm ultrapower.
We then prove nuclearity of multiplication by a central positive contraction of trace zero.

\subsection{Tracial compressions}\label{b:spatial}
Put $D:=D_G$, $M:=M_G$.
We first characterize nuclearity of a map into a tracial von Neumann algebra by its pairing with the opposite algebra (compare \cite[Section~3.8]{BO08}).

\begin{proposition}\label{prop:spatial}
Let $\Phi\colon B\to N$ be a completely positive map from a separable unital exact $C^*$-algebra $B$ to a finite von Neumann algebra $N$ with faithful normal tracial state $\sigma$.
Then $\Phi$ is nuclear if and only if the functional $\Omega_\Phi$ on $B\odot N^{\mathrm{op}}$ is continuous for the minimal tensor norm.
\end{proposition}

\begin{proof}
The pairing is positive on squares by complete positivity and traciality.
Its cyclic representation is bounded on each tensor factor by applying positivity to $y^*(\|c\|^2-c^*c)y$ for $c$ in either factor.
Hence the pairing extends to the maximal tensor product.
Thus it is continuous for the minimal tensor norm on matrix domains, hence for matrix factorizations.
The bound $\sigma(\Phi(1))$ passes to point-norm limits.
Conversely, embed $B$ unitally in $\mathcal O_2$ \cite[Theorem~2.8]{KP00} and extend $\Omega_\Phi$ positively from $B\otimes N^{\mathrm{op}}$ to $\mathcal O_2\otimes N^{\mathrm{op}}$.
Let $\pi,\rho,\eta$ be the two GNS actions and cyclic vector.
Then $V\widehat b:=\rho(b^{\mathrm{op}})\eta$ intertwines right multiplication on $L^2(N)$ with $\rho$ and $\|V\widehat b\|^2=\sigma(\Phi(1)bb^*)\le\|\Phi(1)\|\|b\|_2^2$.
Since $V$ intertwines right multiplication on $L^2(N)$ with $\rho$, every operator $V^*\pi(a)V$ commutes with right multiplication by $N^{\mathrm{op}}$ and therefore lies in the left copy of $N$; pairing with each $b\in N$ shows that $V^*\pi(\cdot)V$ extends $\Phi$.
Now use nuclearity of $\mathcal O_2$.
\end{proof}

Applied to the bimodule representation $\pi_q$ of Section~\ref{sec:column}, Proposition~\ref{prop:spatial} gives a minimal tensor norm criterion on subgroups.

\begin{proposition}\label{prop:subgroup}
Let $H\le G$ be an exact subgroup.
Then $\Phi_q|_{D_H}$ is nuclear for all $\omega$ and all sequences $q$ of nonzero projections in $M_G$ with $\tau(q_n)\to_\omega0$ if and only if $\pi_q$ is continuous for the minimal tensor norm on $D_H\odot N_q^{\mathrm{op}}$ for all such $\omega$ and $q$.
\end{proposition}

\begin{proof}
Let $x=[(x_n)]\in\mathcal K_q^0$, and take $p_n:=\supp(x_nx_n^*)$, replacing zero by $q_n$.
Since $\tau(p_n)\le t_n$, the map $[(c_n)]\mapsto[(x_n^*c_nx_n)]$ from $N_p$ to $N_q$ is well defined by the scaled $2$-norms.
Indeed for a bounded sequence $c_n\in p_nMp_n$,
\[
 \frac{\|x_n^*c_nx_n\|_2}{\sqrt{t_n}}\le
 \|x_n\|^2 \left(\frac{\tau(p_n)}{t_n}\right)^{1/2}
 \frac{\|c_n\|_2}{\sqrt{\tau(p_n)}} .
\]
Composing with $\Phi_p$ gives $\Phi_x$.
If all the indicated compressions are nuclear, the pairing of Proposition~\ref{prop:spatial} applied to $\Phi_x|_{D_H}$ annihilates the square $y^*y$ of every element $y\in\ker(D_H\otimes_{\max}N_q^{\mathrm{op}}\to D_H\otimes N_q^{\mathrm{op}})$.
Thus $\|\pi_q(y)x\|^2=0$ for every $x\in\mathcal K_q^0$, so $\pi_q$ is continuous for the minimal tensor norm on $D_H\odot N_q^{\mathrm{op}}$.
The converse follows at $\xi$.
\end{proof}

\subsection{The norm of a compression}\label{b:norm}
Put $U:=C^*(\mathbb F_\infty)$, $I:=\ker(D\otimes_{\max}U\to D\otimes U)$ and let $j\colon D\otimes_{\max}U\to M\otimes_{\max}U$ be canonical.

\begin{lemma}\label{lem:tensor-test}
Suppose that $G$ is exact, and let $\varphi\colon D\to C$ be a completely positive contraction into a unital $C^*$-algebra $C$.
Then $\varphi$ is nuclear if and only if $(\varphi\otimes_{\max}\id_U)(I)=0$.
\end{lemma}

\begin{proof}
One direction follows by matrix factorizations.
Conversely the induced contraction $D\otimes U\to C\otimes_{\max}U$ is completely positive.
For any quotient $E=U/L$, compose with the map to $C\otimes_{\max}E$.
The composition annihilates $D\otimes L$ and exactness identifies $(D\otimes U)/(D\otimes L)$ with $D\otimes E$.
Thus $\varphi\odot\id_E$ extends to a completely positive contraction $D\otimes E\to C\otimes_{\max}E$.
This covers all unital $C^*$-algebras $E$ by testing in separable unital subalgebras.
Apply \cite[Theorem~7.11 and Corollary~10.16]{Pis20} to the unital map $(a,t)\mapsto\varphi(a)+t(1-\varphi(1))$ on $D\oplus\mathbb C$, which has the same tensor bounds.
\end{proof}

By the lifting property of $U$, the canonical $*$-homomorphism $C_\omega\otimes_{\max}U\to(C\otimes_{\max}U)_\omega$ is isometric \cite[Lemma~6.1 and Theorem~7.1]{Pis22}.
These two facts give the following characterization of nuclear compression for exact groups.

\begin{theorem}\label{thm:tracial}
Let $G$ be exact.
Then $G$ has nuclear compression if and only if $\Phi_q$ is nuclear for every $\omega$ and every sequence $q$ of nonzero projections in $M_G$ with $\tau(q_n)\to_\omega0$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:tracial}]
One implication follows by taking quotients.
For the converse assume that $\Phi_q$ is nuclear for all $\omega$ and all shrinking sequences $q$.
We may take all the projections nonzero, since otherwise we can change them off a set in $\omega$ or the compression is zero.
For the map $\varphi(a):=[(q_naq_n)]$ into $M_\omega$ the image of $yy^*$ has norm
\[
 \lim_\omega\|(q_n\otimes 1)j(y)j(y)^*(q_n\otimes 1)\|
   =\lim_\omega\|(q_n\otimes1)j(y)\|^2.
\]
Since the positive cone of $I$ consists of such squares, Lemma~\ref{lem:tensor-test} and the canonical isometric embedding $M_\omega\otimes_{\max}U\hookrightarrow(M\otimes_{\max}U)_\omega$ \cite[Lemma~6.1 and Theorem~7.1]{Pis22} show that nuclear compression is equivalent to
\[
 \lim_{\tau(p)\to0}\|(p\otimes1)j(y)\|=0\qquad (y\in I,\ p\in M\text{ a projection}).
\]
Indeed compression back onto the corner is completely positive and any failure is witnessed by a sequence with $\tau(p_n)\le 2^{-n}$.

\smallskip\noindent\emph{Reduction to an equivariant map.}
Let $z$ be the central support in $M^{**}$ of the identity representation of $M$, $S:=(1-z)M^{**}$ and $\kappa(a):=(1-z)a$.
We show that nuclearity of $\kappa|_D$ implies this limit.
Indeed if the estimate fails, take states on $M\otimes_{\max}U$ with values at least $\varepsilon>0$ on $j(y)^*(p_n\otimes1)j(y)$.
A weak$^*$ cluster point has the same lower bound with $p_n$ replaced by each $r_k:=\bigvee_{n\ge k}p_n$.
In its GNS representation extend the first tensor factor normally to $M^{**}$, still commuting with the second tensor factor.
On the image of $z$, $r_k$ tends strongly to zero since $\tau(r_k)\to0$.
On the complement $j(y)$ acts by zero if $\kappa|_D$ is nuclear, by Lemma~\ref{lem:tensor-test}.
This contradicts the lower bound.

By exactness $\mathcal R:=\ell^\infty(G)\rtimes_r G$ is nuclear and equals the full crossed product \cite[Theorem~3]{Oza00}, \cite[Theorem~3.4 and Proposition~4.3]{AD02}.
Thus it suffices to have a unital positive map $m\colon\ell^\infty(G)\to S$ equivariant for left translation and $\alpha_s:=\Ad\kappa(u_s)$.
Indeed $m$ is completely positive.
In a minimal dilation $m(f)=V^*\pi(f)V$, equivariance gives unitaries
$W_s\pi(f)V\eta=\pi(s\cdot f)V\kappa(u_s)\eta$
by preservation of inner products and the inverse formula for $s^{-1}$.
They implement the action, so compression of the integrated representation gives the extension $fu_s\mapsto m(f)\kappa(u_s)$ of $\kappa|_D$ through $\mathcal R$.

\smallskip\noindent\emph{Separating finite relations.}
If no such $m$ exists, choose a finite partition $(C_j)$ of $G$ and relations $s_i C_{I_i}=C_{J_i}$, $1\le i\le l$, with $C_I:=\bigcup_{j\in I}C_j$, such that the equations $R_i(Y)=0$, where
\[
 R_i(Y):=\alpha_{s_i}(Y_{I_i})-Y_{J_i},\qquad Y_I:=\sum_{j\in I}Y_j,
\]
have no solution among positive partitions of unity in $S$.
Indeed finite additivity, normalization and equivariance are closed conditions on the product of ultraweakly compact positive unit balls indexed by subsets of $G$.
Solving each finite system on a common refinement would give a solution on all subsets, hence $m$ by uniform approximation by simple functions.

Separate the compact convex set of tuples $(R_i(Y))$ from zero by normal self-adjoint functionals $\varphi_i$ with $\sum_i\|\varphi_i\|=1$ and $\sum_i\varphi_i(R_i(Y))\ge4\delta>0$.
Pull back to $M$ by $\kappa$, now using $\alpha_s:=\Ad u_s$.
For a projection $p$ of arbitrarily small trace we can arrange $\sum_i\|\varphi_i-p\varphi_i p\|<\delta$.
Indeed approximate $1-z$ by positive contractions $a\in M$ by Kaplansky density.
Then $\tau(a)\to0$ while $\varphi_i^\pm(\kappa(a))\to\|\varphi_i^\pm\|$ for the original functionals.
Take $p:=1_{(1/2,1]}(a)$ and use $1-p\le2(1-a)$ and Cauchy--Schwarz.
For any positive partition in $M$ its image under $\kappa$ is a partition in $S$.
Since $\|R_i(Y)\|\le 1$, the loss in the separating inequality is less than $\delta$ after compression.
Thus $\max_i\|pR_i(Y)p\|\ge3\delta$ for every partition in $M$.
Separate these compressed tuples from the ball of radius $2\delta$ in $(pMp)_{\rm sa}^l$ in the ultraweak topology.
These sets are disjoint and compact since the partitions are in a bounded product of ultraweakly compact intervals.
Approximating the separating $L^1$ densities in trace norm by bounded self-adjoint elements $d_i\in pMp$ and normalizing gives
\[
 \sum_i\|d_i\|_1=1,\qquad \inf_Y\sum_i\tau(d_iR_i(Y))>\delta .
\]

\smallskip\noindent\emph{Random logarithmic spectral slicing.}
To extract a single projection with uniformly bounded densities, we slice $a$, $a_i$ and $b$ on a randomized logarithmic grid so that their spectral projections almost agree.
Put $a:=\sum_i|d_i|$, $a_i:=\alpha_{s_i}^{-1}(a)$ and $b:=a+\sum_i a_i$.
Let $P_j(c)$ be the spectral projection for $[e^{\theta+jL},e^{\theta+(j+1)L})$, $j\in\mathbb Z$, with $\theta$ uniform on $[0,L)$.
For $c=a,a_i$ we have
\[
 \mathbb E_\theta\sum_j\|(P_j(c)-P_j(b))c^{1/2}\|_2^2\le 2(l+2)/L .
\]
Indeed the joint law of right multiplication by $c$ and left multiplication by $b$ at $c^{1/2}$ is a probability measure on $(0,\infty)^2$ since $c\le b$.
For variables $x,y$ in that order, the integrals of $y/x$ and $x/y$ are respectively $\tau(b\supp c)\le l+1$ and $\lim_{\varepsilon\downarrow0}\tau(c(b+\varepsilon)^{-1}c)\le1$.
The sum before averaging equals twice the mass of pairs in distinct intervals, whose separation probability is bounded by $|\log(y/x)|/L\le(y/x+x/y)/L$.
For $v=v^*$ with $|v|\le c$, put $P_j:=P_j(b)$, $Q_j:=P_j(c)$.
Writing $v=\operatorname{sign}(v)|v|^{1/2}|v|^{1/2}$, expand the difference one side at a time and apply Cauchy--Schwarz twice to get
\[
 \sum_j\|P_jvP_j-Q_jvQ_j\|_1
 \le 2\|v\|_1^{1/2}\Big(\sum_j\|(P_j-Q_j)c^{1/2}\|_2^2\Big)^{1/2}.
\]
Apply this to $(v,c)=(d_i,a),(\alpha_{s_i}^{-1}(d_i),a_i)$.
Choose $L$ depending only on $l,\delta$ so the sum of all errors has expectation below $\delta/2$ and fix such a shift.

Write $e_j:=P_j(a)$.
Given independent choices of partitions $Y^{(j)}$, form $\sum_j P_jY^{(j)}P_j$ componentwise in the strong topology, adding $1-\supp b$ to the first entry.
In the separating inequality move $\alpha_{s_i}$ across the trace.
Both densities are supported under $\supp b$ and $P_j(a_i)=\alpha_{s_i}^{-1}(e_j)$.
In the term containing $\alpha_{s_i}$ we replace
$P_j\alpha_{s_i}^{-1}(d_i)P_j$ by $\alpha_{s_i}^{-1}(e_jd_ie_j)$.
In the other term we replace $P_jd_iP_j$ by $e_jd_ie_j$.
Moving the automorphisms back and using the two trace norm errors gives
\[
 \sum_{j,i}\tau(e_jd_ie_jR_i(Y^{(j)}))>\delta/2,
\]
with absolute convergence since $\sum_j\|e_jd_ie_j\|_1\le\|d_i\|_1$.
As $\sum_j\tau(ae_j)=1$, some nonzero $e=e_j$ satisfies
\[
 h_i:=\tau(e)ed_ie/\tau(ae),\qquad
 \inf_Y\sum_i\tau(h_iR_i(Y))/\tau(e)\ge\delta/4 .
\]
Otherwise choosing each partition to violate this bound and summing with weights $\tau(ae_j)$ contradicts the last inequality.
For the left endpoint $\lambda$ of the selected interval, we have
\[
 \lambda e\le eae\le \lambda\exp(L)e,\qquad
 -eae\le ed_ie\le eae,\qquad \|h_i\|\le \exp(L).
\]

\smallskip\noindent\emph{Contradiction via Stinespring dilation.}
This bound is independent of $\tau(p)$.
Taking projections $p$ of trace tending to zero, we obtain $e_n,h_{i,n}$ and put $q_n:=e_n\vee\bigvee_i u_{s_i}^*e_nu_{s_i}$.
Then $t_n\le(l+1)\tau(e_n)\to0$.
Nuclearity of $\Phi_q$ gives a unital completely positive extension $\Psi\colon\mathcal R\to N_q$ by extending the first maps in contractive matrix factorizations \cite{Arv69} and taking a point-ultraweak cluster point.
Represent $N_q$ faithfully and take a Stinespring dilation $\Psi=V^*\pi(\cdot)V$.
For $s=s_i$ and $e=[(e_n)]$ we have
\[
 \big|\pi(u_s)^*Ve-V\Phi_q(u_s)^*e\big|^2
   =e-e\Phi_q(u_s)\Phi_q(u_s)^*e=0
\]
since $u_s^*e_nu_s\le q_n$.
Hence $Y_j:=\Psi(1_{C_j})$ satisfies
$e\Phi_q(u_s)Y_{I_i}\Phi_q(u_s)^*e=eY_{J_i}e$.
Lift $Y$ to positive partitions of $q_n$ by conjugating positive lifts of sum $c_n$ by $\max(c_n,q_n)^{-1/2}$ in the corner and adding the remainder to the first member.
Add $1-q_n$ there to obtain partitions $Y^{(n)}$ of $1$.
Since $e_n,u_s^*e_nu_s\le q_n$, we have $[(e_nR_i(Y^{(n)})e_n)]=0$.
Pairing with $[(h_{i,n})]$ under $\sigma_q$ and summing contradicts the lower bound $\delta/(4(l+1))$.
This proves nuclear compression and completes the proof of Theorem~\ref{thm:tracial}.
\end{proof}

\subsection{Multiplication in the norm ultrapower}\label{b:mult}
We now add weak amenability and first show that $j$ is isometric on $I$.

\begin{lemma}\label{lem:j-isometric}
Suppose that $G$ is exact and weakly amenable and has nuclear compression.
Then $j$ is isometric on $I$.
\end{lemma}

\begin{proof}
Take a point-weak$^*$ cluster point $T\colon M\to D^{**}$ of the Fourier multipliers $\sum_s\varphi_i(s)\widehat x(s)u_s$.
They are uniformly completely bounded on $M$ by the Schur multiplier bounds since $x_{s,t}=\widehat x(st^{-1})$.
Hence $T$ is completely bounded and fixes $D$ by density of group polynomials.

In any irreducible representation of $D\otimes_{\max}U$ the commuting representations $\pi,\rho$ act on a separable space and $P:=\pi(D)''$ is a factor since its center commutes with both.
Thus the central support of the regular representation in $D^{**}$ has image one or zero under $\bar\pi\colon D^{**}\to P$.
In the former case $\pi$ extends normally to $M$ commuting with $\rho$, giving factorization through $j$.
In the latter case the central support $e$ of $\pi$ is orthogonal to the regular support.
Approximating $e$ on the trace vector and successively on a dense sequence for $\pi$, choose positive contractions $a_n\in D$ with $\tau(a_n)\to0$ and $\pi(a_n)\to1$ strongly.
The spectral projections of $a_n$ above $\sqrt{\tau(a_n)}+1/n$ have trace tending to zero and cutting $a_n$ by them changes it by $o(1)$ in norm.
Writing $p_n$ for these projections, we have
\[
 [(a_nda_n)]=[(a_n)]\,[(p_ndp_n)]\,[(a_n)] .
\]
Hence $d\mapsto[(a_nda_n)]$ into $M_\omega$ is nuclear by compression.
Composing with the completely bounded map $[(x_n)]\mapsto\lim_\omega\bar\pi T(x_n)$ (ultraweak limit) gives $\pi$.
Indeed $T(a_nda_n)=a_nda_n$ and $\pi(a_n)\pi(d)\pi(a_n)\to\pi(d)$ strongly.

Embed $D$ unitally in $\mathcal O_2$ as in Proposition~\ref{prop:spatial} \cite[Theorem~2.8]{KP00} and extend the first maps of contractive matrix factorizations of this nuclear map to $\mathcal O_2$ by Arveson's extension theorem \cite{Arv69}.
Composing as before and passing to a point-ultraweak cluster point gives a completely bounded extension $R\colon\mathcal O_2\to P$ of $\pi$.
The composition of $R^{**}$ with $P^{**}\to P$ agrees with $\bar\pi$ on $D^{**}$ by normality.
Restricting to $e\mathcal O_2^{**}e$ and composing with $(\bar\pi|_{eD^{**}})^{-1}$ gives a completely bounded projection onto $eD^{**}$.
The ambient corner is injective by nuclearity.
Precomposing with a conditional expectation onto this corner in a faithful normal representation gives injectivity of $eD^{**}\cong P$ by \cite[Theorem~3.1]{CS94}.
Thus $\pi$ extends completely positively to $\mathcal O_2$ with values in $P$ and is nuclear.
Since $P$ commutes with $\rho$, Lemma~\ref{lem:tensor-test} shows this representation annihilates $I$.
In either case the norm at $y\in I$ is bounded by $\|j(y)\|$.
Taking the supremum over irreducible representations shows that $j$ is isometric on $I$.
\end{proof}

\begin{theorem}\label{thm:mult}
Suppose that $G$ is exact and weakly amenable and has nuclear compression.
Then for every positive contraction $h\in F_\omega(D_G)$ with $\tau_\omega(h)=0$, the map $D_G\to(D_G)_\omega$, $d\mapsto hd$, is nuclear.
\end{theorem}

\begin{proof}
For a positive contraction $h=[(h_n)]\in F_\omega(D)$ with $\tau_\omega(h)=0$ take positive contractive lifts and $p_n:=1_{(\varepsilon,1]}(h_n)$.
For $y\in I$, Lemma~\ref{lem:j-isometric} gives
\[
 \|(h_n\otimes1)y\|=\|(h_n\otimes1)j(y)\|
 \le\|(p_n\otimes1)j(y)\|+\varepsilon\|y\|.
\]
Since $\tau(p_n)\to_\omega0$ for every $\varepsilon>0$, the left side tends to zero along $\omega$.
By the canonical isometric embedding $D_\omega\otimes_{\max}U\hookrightarrow(D\otimes_{\max}U)_\omega$ \cite[Lemma~6.1 and Theorem~7.1]{Pis22} and Lemma~\ref{lem:tensor-test}, $d\mapsto hd=h^{1/2}dh^{1/2}$ into $D_\omega$ is nuclear.
\end{proof}

\section{From nuclearity of multiplication by central sequences to property (SI)}\label{sec:si}

In this section, we obtain property \textup{(SI)} from nuclearity of multiplication by central sequences of trace zero and prove Theorem~\ref{intro:analytic}.
The main step is to obtain comparison for arbitrary admissible pairs in the tensor product.

\begin{theorem}\label{thm:abstract}
Let $D$ be a separable simple unital exact $C^*$-algebra with unique trace $\tau$ whose GNS von Neumann algebra $M:=\pi_\tau(D)''$ is a $\mathrm{II}_1$ factor with $M'\cap M^\omega=\mathbb C$.
Suppose $d\mapsto hd$ into $D_\omega$ is nuclear for all positive contractions $h\in F_\omega(D)\cap J_D$.
Then $D\otimes\Zalg$ has property \textup{(SI)} at $\omega$.
\end{theorem}

Throughout this section we fix $D$, $\tau$, $M$ and $\omega$ satisfying the hypotheses of Theorem~\ref{thm:abstract}, and we put $A:=D\otimes\Zalg$.
Put $V:=\bigotimes_1^\infty M_2$ (the CAR algebra) and $A_V:=D\otimes V$.
Both products are simple and exact by nuclearity of the second factors and have unique trace since slices of a trace by positive elements are tracial.
Both absorb $\Zalg$ by strong self-absorption of $\Zalg$ \cite{JS99}, \cite[Definition~1.3 and Section~1]{TW07} and $\Zalg$-stability of $V$ (embed $M_2\oplus M_3$ unitally in tail copies of $M_8$ and apply \cite[Theorem~2.5]{KR15}).

\subsection{Excision}\label{b:excision}
We first show that excision produces fullness in the central sequence algebra.

\begin{lemma}\label{lem:excision}
Let $h\in F_\omega(D)\cap J_D$ be a positive contraction and put $H:=h\otimes1$.
Then there exists $s\in F_\omega(A)$ with $(1-H)s=s$ and $s^*as=Ha$ for all $a\in A$.
In particular, $1-H$ is full in $F_\omega(A)$.
\end{lemma}

\begin{proof}
Put $f:=1-H$.
Multiplication by $H$ on $A$ is nuclear by tensoring with $\id_{\Zalg}$ and composing with $D_\omega\otimes\Zalg\to A_\omega$.
Approximate by compositions of completely positive contractions $\gamma\colon A\to M_k$, $\eta\colon M_k\to A_\omega$.
We may assume $\eta(M_k)\subset J_A$ by compressing by $H^{1/m}$ for large $m$ since $H^{1+2/m}\to H$.
Write $[c_{li}]_{l,i=1}^k:=[\eta(e_{ij})]_{i,j=1}^k{}^{1/2}\in M_k(J_A)_+$, so that $\sum_l c_{li}^*c_{lj}=\eta(e_{ij})$.
By the $\sigma$-ideal property \cite[Proposition~4.6]{KR14} choose a positive contraction $e_0\in J_A$ commuting with $A,f,c_{li}$ and acting as a unit on all $c_{li}$.

Set $r:=k^2$ and identify $T:=M_r(A)$ with $M_k(M_k(A))$.
The fixed nuclear map $\Gamma(X):=(1_k\otimes\gamma(X_{11}))\otimes1_A$ on $T$ can be excised in the pair $1_r\otimes e_0,1_r\otimes f$.
Indeed $T$ is simple, separable, unital, exact, stably finite and $\Zalg$-stable.
Its normalized $2$-quasitraces are traces \cite[Theorem~8]{STW25}, so strict comparison \cite[Corollary~4.6]{Ror04} gives local weak comparison with constant one.
Also $\tau_\omega(f^j)=1$ for each $j$ since $1-f^j\le jH$.
By \cite[Definition~2.5, Lemma~5.4 and Proposition~5.10]{KR14} there exists $W\in T_\omega$ with $(1_r\otimes f)W=W$ and $W^*XW=\Gamma(X)(1_r\otimes e_0)$ for $X\in T$.
Taking $X=e_{11}\otimes a$, the doubly indexed first row $(w_{li})$ of $W$ satisfies $w_{li}^*aw_{mj}=\delta_{lm}\gamma(a)_{ij}e_0$.
Set $v:=\sum_{l,i}w_{li}c_{li}$.
Then $fv=v$ and
\[
 v^*av=\sum_{l,i,j}\gamma(a)_{ij}c_{li}^*e_0c_{lj}
       =\sum_{i,j}\gamma(a)_{ij}\eta(e_{ij})
       =\eta\gamma(a).
\]
In particular $\|v\|\le1$.

Diagonal selection gives $s\in A_\omega$ with $fs=s$ and $s^*as=Ha$ for all $a\in A$.
Here and below use bounded lifts, testing a dense sequence and the required identities.
On decreasing sets in $\omega$ require the first $j$ tests within $2/j$ for lifts of an approximant with errors below $1/j$.
At $n$ take the largest successful $j\le n$, or zero if none.
Expanding $(as-sa)^*(as-sa)$ gives zero since $H$ is central, so $s\in F_\omega(A)$.
Thus $1-H$ is full there since $1=f+s^*fs$.
\end{proof}

\subsection{From fullness to comparison}\label{b:fullness}
Fullness of the elements $1-h$ yields property \textup{(SI)} by the following criterion.

\begin{proposition}\label{prop:fullness}
Let $C$ be $A$ or $A_V$, and put $B:=F_\omega(C)$ and $I:=B\cap J_C$.
If $1-h$ is full in $B$ for every positive contraction $h\in I$, then $C$ has property \textup{(SI)} at $\omega$.
\end{proposition}

\begin{proof}
The GNS von Neumann algebra of $C$ with respect to its unique trace is $N:=M\overline\otimes R$ with $R$ the hyperfinite $\mathrm{II}_1$ factor by nuclearity and uniqueness of trace of the second tensor factor \cite[Section~6]{STW25}.
By \cite[Theorem~3.3]{KR14} we have $B/I=N'\cap N^\omega$, a factor by \cite[Corollary~2.6]{IS19} and $M'\cap M^\omega=\mathbb C$.
It is simple since a nonzero ideal contains a nonzero spectral projection by bounded Borel functional calculus, hence the unit by finite factor comparison.
If $K$ were another maximal ideal then $I+K=B$.
A positive contraction $h\in I$ lifting the unit of $B/K$ would satisfy $1-h\in K$, contrary to fullness.
Thus $I$ is the unique maximal ideal.
Hence every $b\in B_+\setminus I$ is full.

Any normalized $2$-quasitrace $\rho$ on $B$ vanishes on $I_+$.
Indeed $L:=\{x:\rho(x^*x)=0\}$ is a closed ideal by continuity \cite{MR23}, $\rho(xx^*)=\rho(x^*x)$ and $\rho(x^*x+y^*y)\le2(\rho(xx^*)+\rho(yy^*))$, using $vv^*\le2\operatorname{diag}(xx^*,yy^*)$ for $v:=(x,y)^t\in M_{2,1}(B)$ and the matrix extension.
Choose positive contractions in $I$ with $\rho$-values tending to their supremum $m$.
They have a common positive contractive unit $h\in I$ by the $\sigma$-ideal property \cite[Proposition~4.6]{KR14} applied to the separable subalgebra generated by these contractions and the constant sequences from $C$.
Then $\rho(h^2)=\rho(h)=m$ by domination.
For each $x\in I$ choose likewise a common unit $k\in I$ for $x,h$.
Since $k\ge h$ and they commute, $\rho(k-h)=0$.
Thus $(1-h)x=(k-h)x\in L$.
For $b,c\in B$ we have $b(1-h)cx\in L$ since $cx\in I$.
Approximating the unit by sums of $b(1-h)c$ gives $I\subset L$.

The Cuntz semigroup $W(B)$ of finite matrices (with Cuntz subequivalence denoted by $\precsim$) is almost unperforated by \cite[Theorem~3.6]{PTV25}.
For $e\in I_+$ and $b\in B_+\setminus I$, fullness gives $[1]\le k[b]$ for some $k$.
For every dimension function $d$ with $d([b])=1$, we have $1\le d([1])\le k$.
Its lower semicontinuous regularization $\bar d$ agrees with $d$ at the unit.
By \cite[Section~4]{Ror04}, $\bar d/d([1])$ comes from a normalized $2$-quasitrace $\rho$.
As all $e^{1/j}$ belong to $I$,
\[
 \sup_{\varepsilon>0}d([(e-\varepsilon)_+])=\bar d(e)
       =d([1])\lim_j\rho(e^{1/j})=0<d([b]).
\]
Thus $(e-\varepsilon)_+\precsim b$ for every $\varepsilon>0$ by \cite[Section~4 and Corollary~4.7]{Ror04}, hence $e\precsim b$.

For an admissible pair $e,f$ the spectral measure of $f$ for the ultrapower trace has mass $\lim_{m\to\infty}\tau_\omega(f^m)>0$ at one, since $\inf_{m\ge1}\tau_\omega(f^m)>0$.
Choose continuous $0\le g_j\le1$ supported in $[1-1/j,1]$ with $g_j(1)=1$.
Then $g_j(f)\notin I$.
By comparison we have $e\precsim g_j(f)$, so we may choose $v_j\in B$ such that
\[
 s_j:=g_j(f)^{1/2}v_j,\qquad \|s_j^*s_j-e\|<1/j.
\]
Since $\|(1-f)s_j\|\le\|s_j\|/j$, diagonal selection including commutators gives (SI).
\end{proof}

\subsection{Averaging in the CAR algebra}\label{b:car}
To verify the fullness criterion for $A_V$, we average over unitaries in the central sequence algebra of $V$.

\begin{lemma}\label{lem:car}
Let $x\in F_\omega(A_V)$, and let $E:=\id_D\otimes\tau_V$, applied coordinatewise.
Then $E(x)\otimes1$ lies in the closed convex hull of $F_\omega(V)$-unitary conjugates of $x$.
\end{lemma}

\begin{proof}
For $y\in D\otimes M_r$ put $d:=(\id_D\otimes\operatorname{tr}_r)y$ and $z:=y-d\otimes1$.
Let $g_{ja},t_{ja}$ ($j\le m$, $a\le r$) be free generators in $C_r^*(\mathbb F_{2mr})$ and $W\in M_r(\mathbb C)$ the $r\times r$ discrete Fourier transform matrix.
Put $w_j:=\operatorname{diag}(g_{ja})W\operatorname{diag}(t_{ja})$.
In entry $(a,b)$ of $w_j(y\otimes1)w_j^*$ the words $g_{ja}t_{jp}t_{jq}^*g_{jb}^*$ are trivial exactly when $a=b,p=q$, contributing $\delta_{ab}d$ since $|W_{ap}|^2=1/r$.
Thus for $z_j:=w_j(z\otimes1)w_j^*$ and the projection $P_j$ onto words starting in family $j$ including inverses,
$z_j=P_jz_j+(1-P_j)z_jP_j$ by absence of cancellation.
The first terms have orthogonal ranges, as do the adjoints of the second terms, whence $\|\sum_jz_j\|\le2\sqrt m\|z\|$.

Up to arbitrary error the same bound holds with the free generators replaced by unitaries in a common $M_{2^l}$.
Indeed strong asymptotic freeness \cite[Theorem~1.4]{CM14} embeds the reduced free group algebra into $\prod_l M_{2^l}/\bigoplus_l M_{2^l}$ by choosing Haar matrices with norm convergence on a countable dense family of polynomials.
Tensoring with $D\otimes M_r$ preserves the quotient sequence by exactness.
The quotient norm is the limsup of coordinate norms by the faithful direct sum representation and truncation of initial segments.

Average lifts of $x$ over the unitaries in the first $k$ tensor factors of $V$.
The norm change is $o_\omega(1)$ for fixed $k$ by compactness and centrality.
Take $k=k_n\to_\omega\infty$ diagonally and approximate the averages within $1/n$ by $y_n$ in $D$ tensored with finite stages of the remaining tail.
Apply the matrix estimate with fixed $m$ and error $1/n$, placing the extra matrices farther out.
The resulting $m$ unitaries belong in the ultrapower to $F_\omega(V)$ and the average differs from $E(x)\otimes1$ by at most $4\sup_n\|y_n\|/\sqrt m$.
Since $m$ is arbitrary, this proves the lemma.
\end{proof}

\begin{proposition}\label{prop:av}
The algebra $A_V\cong A\otimes V$ has property \textup{(SI)} at $\omega$.
\end{proposition}

\begin{proof}
Embed $\Zalg$ unitally in successive tails of $V$.
Tensoring coordinatewise with $\id_D$ gives a unital homomorphism $F_\omega(A)\to F_\omega(A_V)$ since the images commute eventually with every initial matrix algebra.
Hence the fullness proved by excision in Lemma~\ref{lem:excision} holds also in $F_\omega(A_V)$.
For a positive contraction $x\in F_\omega(A_V)\cap J_{A_V}$, modulo the ideal generated by $1-x$ all conjugates of $x$ equal one, hence so does $E(x)\otimes1$ by Lemma~\ref{lem:car}.
But $E(x)\in F_\omega(D)\cap J_D$ by bimodularity and trace preservation, so the quotient is zero.
This proves (SI) for $A_V\cong A\otimes V$ by the fullness criterion of Proposition~\ref{prop:fullness}.
\end{proof}

\subsection{Passing through dimension-drop algebras}\label{b:drop}
We now complete the proof of Theorem~\ref{thm:abstract} by passing from $A\otimes V$ to $A$ through dimension-drop algebras.

\begin{proof}[Proof of Theorem~\ref{thm:abstract}]
Given a positive contraction $H=[(h_n)]\in F_\omega(A)\cap J_A$, put $b_n:=1-h_n$ using positive contractive lifts.
Apply (SI) in $A\otimes V$ (Proposition~\ref{prop:av}) to $H\otimes1,(1-H)\otimes1$.
Approximating contractive lifts of the witness within $1/n$ by contractions $x_n\in A\otimes M_{r_n}$ in finite stages, we obtain, writing $a^{(r)}:=a\otimes1_r$,
\[
 \|[x_n,a^{(r_n)}]\|\to_\omega0\quad(a\in A),\qquad
 \|x_n^* b_n^{(r_n)}x_n-h_n^{(r_n)}\|\to_\omega0 .
\]
Suppress $n$ and let $X_1:=1$, $X_2:=x_n$, $r:=r_n$.
Then $\sum_j X_j^* b^{(r)} X_j\ge1/2$ on a set in $\omega$.
For the inclusion $W\colon\mathbb C^r\to\mathbb C^{r+1}$ onto the first coordinates let $V_1:=W^*$ and $V_2$ send the last basis vector to the first and vanish on the others.
Since $\sum_iV_i^*V_i=1$, the four contractions $Z_{ji}:=WX_jV_i$ satisfy the same lower bound in size $r+1$ with the same commutator bounds.
Place $X_j$ and $Z_{ji}$ on the first and second matrix tensor factors of $A\otimes M_r\otimes M_{r+1}$, writing $X_j^{[1]}:=X_j\otimes1_{r+1}$ and $Z_{ji}^{[2]}:=1_r\otimes Z_{ji}$.
The six functions $\sqrt{1-t}\,X_j^{[1]}$ and $\sqrt t\,Z_{ji}^{[2]}$ belong to $A\otimes I_{r,r+1}$, where
\[
 I_{r,r+1}:=\{f\in C([0,1],M_r\otimes M_{r+1}):
 f(0)\in M_r\otimes1,\ f(1)\in1\otimes M_{r+1}\}.
\]
Their compressions of $b\otimes1$ sum to at least $1/2$ pointwise.

Embed $I_{r,r+1}$ unitally in $\Zalg$ \cite[Theorem~2.1(i)]{Ror04}.
By strong self-absorption choose isomorphisms $\psi_n\colon A\otimes\Zalg\to A$ with $\|\psi_n(a\otimes1)-a\|<1/n$ for $a=b_n$ and the first $n$ elements of a dense sequence in $A$.
The six images represent elements $Y_i\in F_\omega(A)$ by the commutator bounds, with $\sum_iY_i^*(1-H)Y_i\ge1/2$.
Thus $1-H$ is full, and Proposition~\ref{prop:fullness} with $C=A$ gives (SI) at $\omega$.
\end{proof}

\subsection{Proof of Theorem~\ref{intro:analytic}}\label{proof:b}
We now prove Theorem~\ref{intro:analytic}, which we restate.

\begin{theorem}\label{thm:analytic}
Suppose $G$ is countably infinite, $C^*$-simple, weakly amenable and bi-exact.
If $G$ has nuclear compression, then $A_G$ has property \textup{(SI)}.
\end{theorem}

\begin{proof}
Under the hypotheses of Theorem~\ref{thm:analytic}, bi-exactness implies exactness, and $\tau$ is unique by \cite[Theorem~1.3]{BKKO17}.
Every nontrivial conjugacy class is infinite since otherwise its sum is nonscalar central in $D_G$.
Thus $M_G$ is a $\mathrm{II}_1$ factor.
A conjugation-invariant mean on $G\setminus\{1\}$ vanishes on finite sets.
Averaging the map $\mu$ in the definition of bi-exactness against such a mean would give a left invariant mean, impossible since amenability would give a character of $D_G$ (so $G$ is not inner amenable; see \cite[Proposition~2 and Theorem~6]{Oza04} and \cite[Section~15.1]{BO08}).
Hence conjugation on $\ell^2(G\setminus\{1\})$ has spectral gap, since squared moduli of almost invariant unit vectors would yield such a mean.
Applying the gap to Fourier vectors off the identity gives $M_G'\cap M_G^\omega=\mathbb C$ (compare Effros's criterion \cite{Eff75}).
The multiplication and comparison arguments, Theorems~\ref{thm:mult} and~\ref{thm:abstract} with $D=D_G$, now prove Theorem~\ref{thm:analytic}.
\end{proof}

\section{Minimal tensor norm estimates}\label{sec:spatial}

In this section, we develop estimates for proving continuity of the representation $\pi_q$ of Definition~\ref{def:column} for the minimal tensor norm.
They consist of an estimate for rows, a self-improving bound for operators split into blocks of group elements, a passage to the minimal tensor norm and a permutation argument for powers, and we also record an amenable-stabilizer criterion for actions on Stone--\v Cech compactifications.
To show that $\pi_q$ is continuous for the minimal tensor norm on $D_G\odot N_q^{\mathrm{op}}$, we combine these tools in sequence: Lemma~\ref{lem:levels} bounds row pairings with a controlled overlap term, Propositions~\ref{prop:boot} and~\ref{prop:geodesic} deduce a self-improving bound on $\Lambda_R$ from block decompositions, Proposition~\ref{prop:tensor} lifts the bound on $\Lambda_R$ to a minimal tensor norm estimate with polynomial growth in $R$, and Proposition~\ref{prop:powers} passes to $n$-th powers and takes $n$-th roots to remove that polynomial factor.
These tools are used in Sections~\ref{proof:c} and~\ref{proof:d}, while Lemma~\ref{lem:stone-cech} is also used in Section~\ref{proof:e}.
Let $G$ be a countable discrete group and let $q$ be a sequence of nonzero projections as in Definition~\ref{def:nc}.
Write $M:=M_G$, $B:=N_q^{\mathrm{op}}$ and $\pi:=\pi_q$.

\subsection{An estimate for rows}\label{sum:levels}
Use the unnormalized matrix trace together with $\tau$, so $\|X\|_p=\|(XX^*)^{1/2}\|_p$ for a row.
Here and below $C$ may increase from line to line.

\begin{lemma}\label{lem:levels}
At coordinate $n$ let $B_v\in M_{I,J}(q_nMq_n)$ for $v$ in a finite set $V\subset G$, with fixed finite index sets $I,J$.
Suppose
\[
 \sum_v B_vB_v^*\le 1,\qquad \sum_v B_v^*B_v\le 1,\qquad
 T_B X:=\sum_v u_v XB_v\quad (X\in L^2(M)^{1\times I}).
\]
Let $P_1,P_2$ be Fourier multipliers with symbols in $[0,1]$ and norms at most $A\ge1$ on rows in $L^4$ and $L^{4/3}$.
For $L^4$ rows $Z,Z'$ supported where the respective symbols are nonzero, suppose $D_1:=ZZ^*$ and $D_2:=Z'Z'^*$ satisfy
\begin{equation}\label{c:overlap}
 \sum_{v\in V}\tau(D_2u_vD_1u_v^*)\le A\|D_1\|_2\|D_2\|_2+C_0\tau(D_1)\tau(D_2).
\end{equation}
Then for $P_1X=X$, $P_2Y=Y$, $\|X\|_2,\|Y\|_2\le1$ and $0<\theta\le1$ we have
\begin{equation}\label{c:levels}
 |\langle T_BX,Y\rangle|\le CA^C(\theta^{-1}+\theta^{1/3}\|T_B\|)+o_\omega(1).
\end{equation}
The error is uniform for fixed $I,J,V,A,C_0$.
\end{lemma}

\begin{proof}
Choose a dyadic $M_0\ge\max(1,\sqrt{C_0})$.
For dyadic $\alpha\ge M_0$ set $X_\alpha:=1_{[\alpha,2\alpha)}((XX^*)^{1/2})X$, $Z_\alpha:=P_1X_\alpha$, $m_\alpha:=\|X_\alpha\|_2$.
Use $Y_\gamma,Z'_\gamma,s_\gamma$ for the other row.
After applying $P_1$, the part below $M_0$ multiplied on the right by $\operatorname{diag}_I(q_n)$ has $2$-norm at most $AM_0^{1/2}(|I|t_n)^{1/4}$ by H\"older's inequality.
The analogous estimate holds for $Y$.
These parts cost $o_\omega(1)$ since $\|T_B\|\le|V|$ and the two diagonal projections can be inserted in the pairing.
Since $P_1X=X$ and $P_2Y=Y$, applying the multipliers after the spectral cuts recovers the original rows on summing all levels.
The sums converge in $L^2$ by contractivity and orthogonality before multiplication.
In particular $\sum_\alpha m_\alpha^2,\sum_\gamma s_\gamma^2\le1$.

For a pair of levels abbreviate $Z:=Z_\alpha$, $Z':=Z'_\gamma$, $m:=m_\alpha$, $s:=s_\gamma$.
We have
\[
 \|Z\|_2\le m,\qquad \|Z\|_4^2\le2A^2\alpha m,\qquad
 \|Z\|_{4/3}^{4/3}\le A^{4/3}\alpha^{-2/3}m^2.
\]
Thus \eqref{c:overlap} is bounded by $5A^5\alpha\gamma ms$.
We now perform a second spectral cut at level $\eta\alpha$: the large-singular-value part $Z_+$ is bounded by Cauchy--Schwarz using \eqref{c:overlap}, while the remaining part $Z_-$ is controlled in $2$-norm by $\|T_B\|$.
For $\alpha\ge\gamma$ cut $Z=Z_++Z_-$ above and below the singular value $\eta\alpha$ with $0<\eta\le1$.
Then $\|Z_-\|_2\le A^{2/3}\eta^{1/3}m$.
Write $Z_+=D_+^{1/2}U$, $Z'=D_2^{1/2}W$ in polar form.
We have $D_+\le D_1$ and
\[
 \sum_v\|UB_vW^*\|_2^2\le \tau(UU^*)\le m^2/(\eta\alpha)^2.
\]
The other matrix inequality gives the bound $\tau(WW^*)$.
The second spectral cut need not preserve Fourier support.
However, $D_+\le D_1$ gives
\[
 \sum_v\|D_2^{1/2}u_vD_+^{1/2}\|_2^2
 \le\sum_v\tau(D_2u_vD_1u_v^*)\le 5A^5\alpha\gamma ms.
\]
Applying Cauchy--Schwarz to $\sum_v\tau(D_2^{1/2}u_vD_+^{1/2}UB_vW^*)$ and estimating $Z_-$ by the operator norm now gives
\[
 |\langle T_B Z,Z'\rangle|\le CA^C
 \left(\eta^{-1}(\gamma/\alpha)^{1/2}m^{3/2}s^{1/2}
       +\eta^{1/3}\|T_B\|ms\right).
\]
For $\gamma>\alpha$ cut the other row, interchanging $\alpha,m$ and $\gamma,s$.
Take $\eta:=\theta 2^{-d/4}$ for $d:=|\log_2(\alpha/\gamma)|$.
On each diagonal of fixed $\log_2(\alpha/\gamma)$, the sums of $m^{3/2}s^{1/2}$, $m^{1/2}s^{3/2}$ and $ms$ are at most one by H\"older's inequality.
Summing $2^{-d/4}$ and $2^{-d/12}$ proves \eqref{c:levels}.
\end{proof}

\subsection{Splitting words}\label{sum:boot}
We now set up the splitting of words into blocks.

\begin{definition}\label{def:split}
Let $U_0,\ldots,U_R\subset G$ be pairwise disjoint finite subsets equipped with splitting indicators $\chi_{i,j}\colon U_i\times U_j\to\{0,1\}$ ($i+j\le R$) supported on $\{(a,c)\in U_i\times U_j:ac\in U_{i+j}\}$, such that every $g\in U_l$ ($0\le l\le R$) occurs in at least one compatible split $g=ac$ with $i+j=l$ and $\chi_{i,j}(a,c)=1$.
For rectangular coefficients $b_g\in M_{I,J}(q_nMq_n)$ ($g\in U_l$) as above put
\[
 F_l(b):=\max_{i+j=l}\big\|\big[\chi_{i,j}(a,c)\,b_{ac}\big]_{c\in U_j,a\in U_i}\big\|,\qquad
 \Lambda_R:=\sup_{l\le R,I,J}\lim_\omega\sup_{F_l(b)\le1}\|T_b\|.
\]
\end{definition}
The widths precede the ultralimit, $\|b_g\|\le F_l(b)$ for every $g\in U_l$, and $\Lambda_R\le\max_{l\le R}|U_l|<\infty$.

The following general block-decomposition estimate bounds $\Lambda_R$.

\begin{proposition}\label{prop:boot}
Suppose there exist $M_1,K_0,A\ge1$ such that for each $0\le l\le R$ and finite widths $I,J$, there are $M_2\le M_1$ and, for each $1\le\beta\le M_2$, a finite set $V_\beta\subset G$, finite dimensions $I_\beta,J_\beta$, and (whenever $|V_\beta|>A$) multipliers $P_{1,\beta},P_{2,\beta}$ as in Lemma~\ref{lem:levels} with norm bound $A$ and overlap constant $C_\beta$ in \eqref{c:overlap}, all depending only on $(l,I,J,\beta)$, with the following property.
For each coordinate $n$ and family $b_g\in M_{I,J}(q_nMq_n)$ with $F_l(b)\le1$, there exist block matrices $B_v^{(\beta)}\in M_{I_\beta,J_\beta}(q_nMq_n)$ ($v\in V_\beta$), depending only on $(l,I,J,\beta,n,b)$, satisfying
\[
 \max\left(\Big\|\sum_{v\in V_\beta}B_v^{(\beta)}B_v^{(\beta)*}\Big\|^{1/2},
           \Big\|\sum_{v\in V_\beta}B_v^{(\beta)*}B_v^{(\beta)}\Big\|^{1/2}\right)\le K_0,\qquad
 \lim_\omega\sup_{F_l(b)\le1}\|T_{B^{(\beta)}}\|\le K_0\Lambda_R,
\]
such that for all unit rows $X,Y$ there exist rows $X^{(\beta)},Y^{(\beta)}$ of $2$-norms at most $A$ (fixed by $P_{1,\beta},P_{2,\beta}$ whenever $|V_\beta|>A$) with
\[
 |\langle T_bX,Y\rangle|\le M_1A+\sum_{\beta=1}^{M_2}|\langle T_{B^{(\beta)}}X^{(\beta)},Y^{(\beta)}\rangle|.
\]
Then $\Lambda_R\le C(M_1K_0A)^C$.
\end{proposition}

\begin{proof}
Blocks with $|V_\beta|\le A$ cost at most $K_0A^3$, and normalizing $B^{(\beta)}$ by $K_0$ and $X^{(\beta)},Y^{(\beta)}$ by $A$ applies \eqref{c:levels} uniformly at coordinate $n$ to each remaining block.
Summing over $\beta\le M_2\le M_1$, taking suprema over $X,Y$ and $F_l(b)\le1$, passing to $\lim_\omega$, and taking the supremum over $l\le R$ and $I,J$ yields $\Lambda_R\le P(\theta^{-1}+\theta^{1/3}\Lambda_R)$ with $P:=CM_1K_0A^C\ge1$, whence setting $\theta:=(2P)^{-3}$ gives $\Lambda_R\le16P^4$.
\end{proof}

\begin{notation}[Selected geodesic words]\label{not:geodesic}
In the setting of Definition~\ref{def:split}, specialize to pairwise disjoint sets $U_0,\ldots,U_R\subset G$ with $U_0=\{1\}$ where each $g\in U_l$ has a unique selected word of length $l$ over a finite alphabet, closed under subwords, and $\chi_{i,j}(a,c)$ tests whether the concatenated selected words of $a$ and $c$ equal that of $ac$.
For $i+r+j=l$, set $B_v:=[b_{avc}]_{c,a}\in M_{I',J'}(q_nMq_n)$ ($v\in U_r$), setting entries to zero when the concatenation does not match the selected word of $avc$ and optionally restricting $v$ by prescribing letters at fixed positions; then $F_r(B)\le F_l(b)$ since for $v=de$ the split indices $ec$ and $ad$ have unique cuts and letter restrictions act separately, and the splits with $i=0$ or $j=0$ give $K_0=1$.
Let $J_0\le G$ be a subgroup containing the alphabet, equipped with a left-invariant word metric (possibly with an infinite generating set) whose Gromov product $(x|y):=(|x|+|y|-d(x,y))/2$ at $1$ satisfies $(x|z)\ge\min((x|y),(y|z))-\delta$.
Let $\xi\colon G\to J_0$ satisfy $\xi(hg)=h\xi(g)$ for all $h\in J_0$ and $g\in G$.
Fix constants $D_0>2\delta+2$, $L_0:=1+3\delta$ and $K>L_0$, and for $r\ge 2K$ partition $U_r$ into classes according to the first and last $K$ letters of each selected word.
\end{notation}

In the first application, $J_0=G$ and $\xi$ is the identity.
For geodesic words, the block-decomposition estimate takes the following form.

\begin{proposition}\label{prop:geodesic}
In the setting of Notation~\ref{not:geodesic}, assume that the selected words are geodesic in $J_0$, that $A$ is at least two plus the alphabet size, and that at each length $i$ at most $A$ endpoints $a$ of selected paths or their reversed inverse paths satisfy $(z|a)\ge i-D_0$ for each $z\in J_0$.
Assume further that for each $r\ge 2K$, each class of words $v\in U_r$ admits \eqref{c:overlap} and two multipliers $P_1,P_2$ as in Lemma~\ref{lem:levels} with norm bound $A$, such that the first symbol equals $1$ whenever $(\xi(w)|v^{-1})\le L_0$ and the second equals $1$ whenever $(\xi(z)|v)\le L_0$, for every $v$ in the class.
Then $\Lambda_R\le CA^C(1+R)^8$ with constants depending only on $K$.
\end{proposition}

\begin{proof}
For a word $g$ of length $l$ with prefixes $a_i$ put
$d_i(z):=1_{\{(\xi(z)|a_i)\ge i-D_0\}}$ and $h_i:=d_i-d_{i+1}$.
Use tildes on the reversed inverse path.
In $\langle u_gXb_g,Y\rangle$ use the telescoping identity
\[
 1=d_l(z)+\sum_{i<l}h_i(z)
       \left(\widetilde d_{l-i}(w)+\sum_{j<l-i}\widetilde h_j(w)\right)
\]
on the frequencies $w,z$ of the unit rows $X,Y$, respectively.
This decomposition locates the first depth $i$ where $\xi(z)$ separates from $g$, and symmetrically the first depth $j$ from the right where $\xi(w)$ separates from $g^{-1}$, isolating a middle subword $v$ whose Gromov products with both ends are bounded.
Write $P_d$ for Fourier multiplication.
For $F_l(b)\le1$ the first term costs at most $\sqrt A$ by the split at $l$ and the test row $(u_g^*P_{d_l}Y)_g$.
For $g=ac$, $|a|=i$, prescribe the first letter of $c$.
The next term uses the split at $i$ with rows $(u_cP_{\widetilde d_{l-i}}X)_c$, $(u_a^*P_{h_i}Y)_a$, each of norm at most $2\sqrt A$ by the count at consecutive depths since appending a fixed letter is injective.
Finally for $g=avc$ use the class above, prescribing all of $v$ as a singleton block if $r<2K$.
This gives the pairing for $T_B$ between the two rows
\[
 (u_cP_{\widetilde h_j}X)_c,\qquad (u_a^*P_{h_i}Y)_a
\]
of norms at most $2\sqrt A$, retaining only indices occurring in the class.
The symbols depend only on the indicated index and prescribed letters.
When $r\ge2K$, $h_i(z)\ne0$ implies, with $x:=\xi(z)$,
$(x|a)\ge i-D_0-\delta$ and $(x|g)<i+1-D_0+\delta$ by the product inequality.
Hence $(a^{-1}x|a^{-1}g)=(x|g)-(x|a)\le1+2\delta$ and $(a^{-1}x|v)\le L_0$, and likewise $(c\xi(w)|v^{-1})\le L_0$ on the input, using for each row index any one word in which it occurs.
Thus the class multipliers fix both rows, and the block-decomposition estimate of Proposition~\ref{prop:boot} with $K_0=1$ and $M_1\le(1+R)^2A^{2K}$ proves $\Lambda_R\le CA^C(1+R)^8$.
\end{proof}

\subsection{Passing to the tensor norm}\label{sum:lift}
We first record a lifting property of the tracial ultraproduct $N_q$ of normalized corners.

\begin{lemma}\label{lem:lift}
Any finite family of rectangular matrices of norm at most $b$ built from finitely many entries of $N_q$ and zeros admits simultaneous lifts of norm at most $b+\eta$ for every $\eta>0$.
\end{lemma}

\begin{proof}
For arbitrary bounded lifts $A_n$ the projections $e_n:=1_{(b+\eta,\infty)}(|A_n|)$ have trace $o_\omega(t_n)$ by continuous majorization vanishing on $[0,b]$.
By polar decomposition the right support of each column of $e_n$ has at most this trace.
Right multiply every lifted entry by the complement in $q_n$ of the join of these supports for all matrices.
This preserves the classes and annihilates every $e_n$ on the right after diagonal amplification.
\end{proof}

\begin{proposition}\label{prop:tensor}
Under the general setup of Definition~\ref{def:split}, suppose there is an integer $s\ge1$ such that for every $i+j=l\le R$ the compatible pairs partition into at most $s$ disjoint rectangles:
\[
 \{(a,c)\in U_i\times U_j:\chi_{i,j}(a,c)=1\}
 =\bigsqcup_{t=1}^{s_{i,j}}(A_{t,i}\times C_{t,j}),\qquad s_{i,j}\le s.
\]
For $z=\sum_g u_g\otimes y_g^{\mathrm{op}}$ supported on $\bigcup_{l\le R}U_l$ we have
\begin{equation}\label{c:tensor}
       F_l(y)\le s\|z\|_{\min},\qquad
       \|\pi(z)\|\le (R+1)\Lambda_R s\|z\|_{\min}.
\end{equation}
\end{proposition}

The rectangle hypothesis holds whenever a deterministic automaton with $s$ states over a finite alphabet has accepted length-$l$ words equal precisely to the selected words of $U_l$ ($0\le l\le R$), by grouping $(a,c)$ according to the state reached after reading $a$.

\begin{proof}
Represent $B$ faithfully on $\mathcal H=L^2(N_q)$ by right multiplication, $\rho(y^{\mathrm{op}})\xi=\xi y$.
Compressing $\sum_g\lambda_G(g)\otimes\rho(y_g^{\mathrm{op}})$ to rows $\{\delta_a:a\in A_{t,i}\}$ and columns $\{\delta_{c^{-1}}:c\in C_{t,j}\}$, conjugating each fiber $\mathcal H$ by $\xi\mapsto\xi^*$, and taking the operator adjoint yields left multiplication by $[y_{ac}]_{c\in C_{t,j},a\in A_{t,i}}$ of norm at most $\|z\|_{\min}$.
Padding by zero outside $C_{t,j}\times A_{t,i}$ and summing over $t\le s_{i,j}\le s$ gives $F_l(y)\le s\|z\|_{\min}$ by faithfulness of left multiplication and row-column adjoint symmetry.
Lift all splits simultaneously by Lemma~\ref{lem:lift} and apply the definition of $\Lambda_R$ at each length.
Rescaling the trace does not change the operator norms.
Because $U_0,\ldots,U_R$ are pairwise disjoint, summing over $0\le l\le R$ recovers $\pi(z)$ on $\mathcal K_q^0$, so density and $\eta\downarrow0$ prove \eqref{c:tensor}.
\end{proof}

\subsection{Powers and permutation representations}\label{geo:powers}
If $\pi$ fails to be continuous for the minimal tensor norm on $D_G\odot B$, density of group polynomials, taking $x^*x$ and scaling give a polynomial $z=\sum u_g\otimes b_g$ positive in the maximal tensor product with $\|z\|_{\min}=1$ and $Q:=\|\pi(z)\|>1$.
The following proposition controls the powers of such a polynomial.

\begin{proposition}\label{prop:powers}
Let $Y$ be a countable $G$-set, and suppose $\pi$ is continuous for the minimal tensor norm on $D_{G_y}\odot B$ for each stabilizer $G_y$.
Let $z=\sum u_g\otimes b_g$ be a polynomial positive in the maximal tensor product with $\|z\|_{\min}=1$ and $Q:=\|\pi(z)\|>1$.
Fix a finite $V\subset Y$.
For $g_1,\dots,g_n$ in the support of $z$ put
\[
 x_j:=g_1\cdots g_j,\qquad x_0:=1,\qquad
 m_y:=\#\{0\le j<n:y\in x_jV\},\qquad L:=\max(2,\lceil n^{2/3}\rceil).
\]
Then there are polynomials $w_n$ supported on the products $x_n$ admitting such a word with $m_y<L$ for all $y$, satisfying
\[
 \|w_n\|_{\min}\le1,\qquad \lim_n\|\pi(w_n)\|^{1/n}=Q.
\]
\end{proposition}

\begin{proof}
If $\pi$ is continuous for the minimal tensor norm on $D_J\odot B$, then $u_g\otimes b\mapsto\lambda_{G/J}(g)\otimes\pi(u_g\otimes b)$ is also continuous for the minimal tensor norm.
Indeed conjugate on each coset fiber $r_iJ$ by $\pi(u_{r_i}^*\otimes1)$.
For $z$ the $(i,j)$ entry becomes $\pi(\sum_{r_i^{-1}gr_j\in J}u_{r_i^{-1}gr_j}\otimes b_g)$.
Before applying $\pi$ this is the matrix in the regular decomposition over cosets.
Complete contractivity on finite submatrices proves the assertion.
It remains true with $G/J'$ if $J$ has finite index in $J'$, by using normalized indicators of fibers.

On $\ell^2(\mathbb Z)$ use the shift $S_0$ and the unit vector $\zeta(j):=\sqrt{2/(L+1)}\sin(\pi j/(L+1))$ for $1\le j\le L$, zero elsewhere.
Then $\varphi(a):=\langle S_0^a\zeta,\zeta\rangle$ vanishes for $a\ge L$ and $\varphi(1)=\cos(\pi/(L+1))$ by the sine addition formula.
Let $\kappa$ permute the factors in the tensor product over $Y$ with reference vector $\zeta$ and reference tensor $\Omega$.
The operator
$T:=\sum_g\kappa(g)\otimes\pi(u_g\otimes b_g)$
equals $\pi(z)$ on the reference summand with projection $P$, and has norm at most one on its orthogonal complement.
Indeed choose a common basis containing $\zeta$.
Each nonreference basis tensor has a nonempty finite set of changed coordinates.
Its stabilizer has a finite index subgroup fixing one such coordinate, so the preceding coset argument applies to each orbit.

Let $W$ shift the coordinates in $V$, acting trivially elsewhere.
Moving the permutations to the right gives $P(WT)^nP=\pi(w_n)$ on the reference summand, where
\[
 w_n:=\sum_{g_1,\ldots,g_n}
       \left(\prod_{y\in Y}\varphi(m_y)\right)
       u_{x_n}\otimes b_{g_1}\cdots b_{g_n}.
\]
This gives the asserted support.
In the minimal tensor product representation $\kappa(g)\otimes u_g$ is conjugate to $1\otimes u_g$ by applying $\kappa(x)^{-1}$ on fiber $x$.
The same compression therefore gives $\|w_n\|_{\min}\le1$.
The reference block of $W$ is $c:=\varphi(1)^{|V|}$, and the two off-diagonal norms are $a:=\sqrt{1-c^2}$.
Write $R_0:=WT/Q$ and $Z_0:=\pi(z)/Q$.
Block multiplication gives
\[
 d_{j+1}\le a+d_j/Q,\qquad
 \|PR_0^{j+1}P-Z_0 PR_0^jP\|\le 1-c+ad_j/Q,\qquad
 d_j:=\|(1-P)R_0^jP\|.
\]
Thus $d_j\le aQ/(Q-1)$ and $\|\pi(w_n)/Q^n-Z_0^n\|\le n(1-c+a^2/(Q-1))=O_V(n/L^2)\to0$.
Since $Z_0$ is positive of norm one, this proves the limit.
\end{proof}

\subsection{An amenable-stabilizer criterion}\label{sec:stone}
We record a standard criterion for amenability of actions on Stone--\v Cech compactifications (compare \cite[Section~5.1]{BO08}), used in Sections~\ref{proof:c}, \ref{proof:d} and~\ref{proof:e}.

\begin{lemma}\label{lem:stone-cech}
Let $K$ be an exact group acting on a set $X$ with amenable point stabilizers.
Then the induced action of $K$ on $\beta X$ is amenable.
\end{lemma}

\begin{proof}
Since $K$ is exact, its left translation action on $\beta K$ is amenable \cite[Theorem~3]{Oza00}.
For one representative $x_0$ of each $K$-orbit in $X$, the stabilizer $K_{x_0}$ is amenable, so we may choose a $K_{x_0}$-invariant probability measure $\nu_{x_0}$ on $\beta K$ and transport it equivariantly to a family $\{\nu_x\}_{x\in X}$ satisfying $\nu_{kx}=k_*\nu_x$ for all $k\in K$ and $x\in X$.
Given a finite subset $F\subset K$ and $\varepsilon>0$, amenability of $K\curvearrowright\beta K$ together with compactness and truncation yields a continuous map $\mu\colon\beta K\to\Prob(K)$ of common finite support with $\sup_{\xi\in\beta K}\|\mu(k\xi)-k\mu(\xi)\|_1<\varepsilon$ for all $k\in F$.
Integrating $\mu$ against $\nu_x$ defines a map $x\mapsto\int_{\beta K}\mu\,d\nu_x$ from $X$ into the probability measures on that finite support with the same equivariance error for $k\in F$, which extends continuously to $\beta X$.
\end{proof}

\section{Relatively hyperbolic groups}\label{proof:c}

In this section, we prove Theorem~\ref{intro:relative}.
Let $G$ be a countable group hyperbolic relative to a finite family of exact subgroups $H_1,\ldots,H_m$, and let $M$, $B$ and $\pi$ be as in Section~\ref{sec:spatial}.
We prove that $\pi$ is continuous for the minimal tensor norm on $D_G\odot B$ if its restrictions to $D_{H_i}\odot B$ are.
The projections defining $N_q$ will always be taken in the ambient group.
We restate Theorem~\ref{intro:relative} as the following theorem and two corollaries.

\begin{theorem}\label{thm:relative}
Let $G$ be a countable group hyperbolic relative to a finite family of exact subgroups $H_1,\ldots,H_m$.
Then $G$ has nuclear compression if and only if for every $\omega$ and all nonzero projections $q_n\in L(G)$ with $t_n:=\tau(q_n)\to_\omega0$, each of the maps
\[
 \Phi_q|_{D_{H_i}}\colon C_r^*(H_i)\longrightarrow N_q,\qquad
                       a\longmapsto[(q_na q_n)]
\]
is nuclear.
\end{theorem}

\begin{corollary}\label{cor:relative-nc}
Let $G$ be as in Theorem~\ref{thm:relative}.
If every $H_i$ is amenable or is isomorphic to a subgroup of a hyperbolic group, then $G$ has nuclear compression.
\end{corollary}

\begin{corollary}\label{cor:relative-si}
Let $G$ be as in Theorem~\ref{thm:relative}.
If $G$ is finitely generated, non-elementary, has trivial finite radical and the $H_i$ are finitely generated of polynomial growth, then $A_G$ has property \textup{(SI)}.
\end{corollary}

We establish the necessary estimates on the coned-off relative Cayley graph in Sections~\ref{c:geo}--\ref{c:conj} and prove Theorem~\ref{thm:relative} in Section~\ref{geo:periph}.
Using the multiplier extension of Section~\ref{c:ext}, we then prove Corollary~\ref{cor:relative-nc} in Section~\ref{c:hypsub} and Corollary~\ref{cor:relative-si} in Section~\ref{c:poly}.

\subsection{Geodesics in the relative Cayley graph}\label{c:geo}
Choose a finite symmetric relative generating set $S$, which may contain any prescribed finite subset of $G\setminus\{1\}$.
Use the disjoint alphabet of $S$ and the $H_i\setminus\{1\}$.
Subdivide the $S$-edges and replace each peripheral coset by a cone joined to its members, all half-edges of length $1/2$.
Distances between ordinary vertices are relative word distances.
By \cite[Proposition~4.28]{DGO17} the graph is hyperbolic and the peripheral relative metrics are proper.
Thus for a fixed neighbor of a cone $x$ only finitely many other neighbors can be reached within any given distance avoiding $x$.
Indeed after translation this path avoids the distinguished peripheral copy.
The graph is fine, meaning that each edge lies in only finitely many simple circuits of bounded length, since each turn on a simple circuit of bounded length has this bound, and ordinary vertices and midpoints have bounded degree.

At a cone $x$ a direction toward $u\ne x$ is a first neighbor on a geodesic to $u$.
For each type $i$ there is a finite symmetric $B_i\subset H_i$ containing $1$ such that directions toward $u,w$ differ by an element of $B_i$ whenever some geodesic $[u,w]$ avoids $x$.
To see this take points at distance $R_0>4\Delta+4$ on $[x,u],[x,w]$, stopping at shorter endpoints, where $\Delta$ is a thinness constant for geodesic triangles.
If a point at distance $R_0$ is within $\Delta$ of the other radial side, the two directions can be joined outside $x$ in length at most $2R_0+2\Delta$.
Otherwise both points are within $\Delta$ of $[u,w]$ and the intervening segment has length at most $2R_0+2\Delta$.
This again gives a bounded path avoiding $x$.
Use properness and translation to choose $B_i$.
Measure the size of a turn by the word length of the difference in $B_i$, possibly infinite.
A turn larger than one forces every geodesic between the endpoints through $x$, with either direction changing by at most one.

Let $\mathcal A_T$ consist of $S$ and the peripheral letters in $B_i^{\lceil T\rceil}$ for $T\ge1$.
Write $E_{l,T}$ for the endpoints admitting such a geodesic of length $l$ from $1$ and $U_{l,T}$ for those whose first shortest word in a fixed well ordering of the full alphabet uses $\mathcal A_T$.
Here we order shortest words lexicographically.
Put $N_T:=2+|\mathcal A_T|$, so that $N_T\le Ce^{CT}$.
Use a constant $\delta\ge1$ for the Gromov product inequality at every basepoint.

For clarity, $|x|=d(1,x)$ and we take all products at $1$ unless another basepoint is specified.
We record three consequences.

\smallskip\noindent\emph{Thinness and endpoint counts.}
First, consider two geodesics to $u,w$ and their vertices $a,b$ at integer depth $s$.
Then $a^{-1}b$ belongs to a fixed finite set if
\[
 s\le(u|w)-C_1,\quad\text{or}\quad u=w,\quad\text{or}\quad
 d(u,w)=1,\ s\le\min(|u|,|w|)-1,
 \qquad C_1>4\delta+2.
\]
Indeed $d(a,b)\le4\delta$ by two product inequalities.
At a cone on $[a,b]$ of depth greater than $s$, compare directions through $1$.
At one of depth less than $s$, compare through $u,w$ along the forward paths and $[u,w]$, which avoid the cone in each case.
Cone depths are half-integral, so every turn has size at most five.
The geodesic $[a,b]$ uses a fixed finite alphabet.
Comparing at depth $\max(0,s-\lceil D+C_1+1\rceil)$ and counting the remaining letters gives, for fixed $D$,
\begin{equation}\label{c:count}
 \#\{a\in E_{s,T}:(a|z)\ge s-D\}\le C N_T^C.
\end{equation}

\smallskip\noindent\emph{Automaton recognition.}
Second, the selected words for $U_{l,T}$, over all lengths, are closed under subwords and recognized by an automaton with at most $CN_T^C$ states.
Indeed consider a first failing prefix $pe$, where $p$ has length $l$ and $e$ is a letter.
An earlier geodesic of equal length stays within the finite set of differences just proved.
A shorter competitor has length $m=l$ or $l-1$ and stays within that set up to depth $\max(0,m-1)$ by the adjacent endpoint case.
Keep the set of reachable differences $d$ of simultaneous prefixes together with the signs of their lexicographic comparisons, starting at $1$ with equality.
On reading $x$ allow every competitor letter $y$ with $x^{-1}dy$ in the fixed finite set, updating at the first unequal letter.
Only finitely many tagged choices occur.
Reject an earlier competitor at difference $1$.
Also test the last one to three letters against strictly shorter endings of length zero or one from the corresponding saved sets, requiring final difference $1$.
Each test witnesses a better prefix and the preceding bounds detect every first failure.
Only three letters and four sets need be saved.

\smallskip\noindent\emph{Operator-norm bound on $E_{l,T}$.}
Third, for $f$ supported on $E_{l,T}$ we have
\begin{equation}\label{c:sphere}
 \|\lambda(f)\|\le C N_T^C(2l+1)\|f\|_2 .
\end{equation}
Fix paths to all elements, using $\mathcal A_T$ when possible.
For $|g|=l, |h|=m, |gh|=k$ cut $g$ at depths $i$ from the start and $j$ from the end, obtaining $a,b$, where
\[
 i:=\max(0,\lfloor(l+k-m)/2\rfloor-C_2),\qquad
 j:=\max(0,\lfloor(l+m-k)/2\rfloor-C_2)
\]
for an integer $C_2>C_1+1$.
Write $h=cd$ at depth $j$.
The first comparison at $1$ and $g$ shows that $a$ differs from the prefix of $gh$ by a fixed finite set and $b^{-1}gc$ belongs to a fixed finite set.
Since $a^{-1}b$ uses at most $2C_2+1$ letters, $w:=a^{-1}gc$ takes at most $CN_T^C$ values.
For fixed $w$ bound the pairing by
$\sum_{a,c,d}|f(awc^{-1})\xi(cd)\zeta(awd)|$, retaining respectively the prescribed prefix, the prescribed split and the finite difference condition.
These three matrices in $(a,c),(c,d),(a,d)$ have Hilbert--Schmidt norms bounded by $\|f\|_2,\|\xi\|_2,C\|\zeta\|_2$, since $g$ determines $a,c$ and each output allows boundedly many $a$.
Use Cauchy--Schwarz and sum over $w$.
At fixed $k-m$ the blocks indexed by word length have orthogonal inputs and outputs, giving \eqref{c:sphere}.

\subsection{The two Fourier multipliers}\label{c:mult}
For any basepoint $o$ and $e^{2\epsilon\delta}\le2$, $\epsilon>0$, Gromov's visual metric $d_0$ defined via chains (see \cite{Gro87} and \cite[Chapter~III.H]{BH99}) with link costs $e^{-\epsilon(u|w)_o}$ for distinct vertices satisfies
\[
 \tfrac12 e^{-\epsilon(u|w)_o}\le d_0(u,w)\le e^{-\epsilon(u|w)_o}\qquad(u\ne w).
\]
Indeed split a chain at the link containing its midpoint in cumulative cost.
Inductively the direct costs before and after that link are at most the total cost.
Two product inequalities prove the lower bound.

Put $L_T:=T+10$.
For a cone $x\ne o$ let $A_x$ consist of $x$ and those vertices reached from $o$ by a geodesic with turn larger than $L_T$ at $x$.
Every geodesic to such a vertex other than $x$ passes through $x$ with turn larger than $L_T-2$.
Intersecting sets are nested.
Indeed both cones lie on every geodesic to a common point.
Truncating a witnessing path at the deeper cone and using that prefix on paths through it gives the inclusion.
Thus the maximal sets are disjoint and cover all the sets, since depths decrease in half-integer steps.
Write $r_x:=e^{-\epsilon d(o,x)}$.
Each set has diameter at most $r_x$ in $d_0$.
For distinct maximal sets and an ordinary vertex $v$ reached with turns at most $\lceil T\rceil$,
\[
 d_0(A_x,A_y)\ge\tfrac12\min(r_x,r_y),\qquad d_0(v,A_x)\ge r_x/2.
\]
Indeed if $(u|w)_o>d(o,y)\ge d(o,x)$ with $u\in A_x,w\in A_y$, then $[u,w]$ avoids $y$.
Comparing directions there forces every geodesic from $o$ to $u$ through $y$, so $y\in A_x$, a contradiction.
If $(v|u)_o>d(o,x)$ for $u\in A_x$, the same comparison at $x$ forces a turn larger than $L_T-3$ on the chosen path to $v$.

For $0<\beta<1/4$ take the pseudometric $\rho$ obtained by taking the infimum over finite chains with link costs $d_0^\beta$, allowing zero-cost jumps inside each maximal set $A_x$.
Then $\rho(v,z)\ge c_*d_0(v,z)^\beta$ uniformly in $T$.
In fact remove repeated visits by jumping once in each set.
Write $s_j$ for paid $d_0$-lengths, $r_i$ for jump radii and $M_*:=\max r_i$ if there are jumps.
Separation between successive jumps of radius at least $t$ gives
\[
 \tfrac t2(\#\{i:r_i\ge t\}-1)\le\sum_j\min(s_j,t)+\sum_{r_i<t}r_i\qquad(0<t\le M_*).
\]
Integrate against $\beta t^{\beta-2}\,dt$ to obtain, omitting one largest jump,
\[
 \tfrac12\sum_i' r_i^\beta\le
 (1-\beta)^{-1}\left(\sum_j s_j^\beta+\beta\sum_i'r_i^\beta\right).
\]
Absorb the last sum.
Reaching the omitted set from $v$ costs distance at least $M_*/2$ in $d_0$, so the triangle inequality for $d_0^\beta$ also bounds $M_*^\beta$ by $C\sum_j s_j^\beta$.
This proves the claim.

We next note a general large-turn vanishing property.

\begin{lemma}\label{lem:turnvanish}
Let $o$ be equal to $1$ or a cone $p$, and use any $L\ge4$ in defining the sets $A_x$.
Let $f$ be any function on all vertices (when $o=1$) or on all vertices other than $o$ (when $o=p$) that is constant on every $A_x$ ($x\ne o$).
For $g,h\in G$ with $k=gh^{-1}$ satisfying $ko\ne o$, if some geodesic $[o,ko]$ has a turn larger than $2L+6$ at an interior cone $x\notin\{o,ko\}$, then
\begin{equation}\label{c:turnvanish}
 (f(g)-f(ko))(f(h)-f(k^{-1}o))=0.
\end{equation}
\end{lemma}

\begin{proof}
When $o=1$ and $g=1$ or $h=1$ one factor vanishes immediately; otherwise $g,h\ne o$, and a direction at $x$ toward $g$ differs by more than $L+3$ from the direction along $[o,ko]$ toward either $o$ or $ko$.
In the first case every geodesic from $o$ to $g$ passes through $x$ with turn exceeding $(L+3)-2>L$, so $g,ko\in A_x$ and $f(g)=f(ko)$.
In the second case translating on the left by $k^{-1}$ places $h,k^{-1}o\in A_{k^{-1}x}$ ($k^{-1}x\notin\{o,k^{-1}o\}$), so $f(h)=f(k^{-1}o)$.
\end{proof}

Return to $o=1$ and $L=L_T$.
For paths to $v$ sharing a prefix $a$ of fixed length $K$, with all letters in $\mathcal A_T$, take a symbol $b$ linear in $\rho(z,a)$ between $b_1/2$ and $b_1$, zero below and one above.
Here $b_0:=e^{-\epsilon L_0}/2$, $b_1:=c_*(b_0/2)^\beta$ and $K>L_0$ is so large that $e^{-\epsilon K}<b_0/2$ and $e^{-\epsilon K\beta}<b_1/4$.
Since $d_0(v,a)\le e^{-\epsilon K}$, the lower bound at $a$ and $\rho\le d_0^\beta$ give
\begin{equation}\label{c:symbol}
 (z|v)\le L_0\ \Longrightarrow\ b(z)=1,\qquad
 b(z)\ne0\ \Longrightarrow\ (z|v)\le H_0,\qquad
 |b(z)-b(w)|\le Ce^{-\epsilon\beta(z|w)}
\end{equation}
for a fixed $H_0$.
Use the reversed inverse paths for the input symbol.

For a polynomial row $W$ put $Z:=P_bW$, $F:=ZW^*$ and $b^\vee(g):=b(g^{-1})$, where $P_b$ denotes Fourier multiplication by $b$.
In
\[
 ZZ^*-P_b(F^*)-P_{b^\vee}(F)+P_bP_{b^\vee}(WW^*)
\]
the factor on $\widehat W_i(g)\overline{\widehat W_i(h)}$ at $k=gh^{-1}$ is
$(b(g)-b(k))(b(h)-b(k^{-1}))$.
At $k=1$ we have $g=h$, so the coefficient of the displayed expression is
\[
     \sum_{i,g}|b(g)-b(1)|^2|\widehat W_i(g)|^2\le\|W\|_2^2
\]
since $0\le b\le1$.
For $k\ne1$ the factor is bounded in modulus by $Ce^{-\epsilon\beta|k|}$ since $(g|k)+(h|k^{-1})=|k|$.
It vanishes by Lemma~\ref{lem:turnvanish} at $o=1$ whenever some geodesic $[1,k]$ has a turn larger than $2L_T+6$ at an interior cone.
The sum of the absolute coefficients before this factor is a matrix coefficient of the left regular representation,
$\sum_{i,g}|\widehat W_i(g)\widehat W_i(k^{-1}g)|$.
By duality in \eqref{c:sphere} its $\ell^2$-norm on $E_{l,2L_T+6}$ is at most $Ce^{CT}(2l+1)\|W\|_2^2$.
Summing over $l\ge1$ with exponential decay, adding the estimate at $1$ and using H\"older's inequality for $F$ gives
$\|Z\|_4^2\le2\|Z\|_4\|W\|_4+Ce^{CT}\|W\|_4^2$.
Thus the row norms are bounded by $Ce^{CT}$ on $L^4$ and, by duality, on $L^{4/3}$.

\subsection{Conjugating the middle word}\label{c:conj}
We now verify the overlap estimate \eqref{c:overlap} of Proposition~\ref{prop:geodesic} to obtain a restricted minimal tensor norm bound.
For a class $V$ of words of length $r$ as in Proposition~\ref{prop:geodesic} use the two preceding multipliers.
If $\widehat D_2(k')\ne0$, then
\begin{equation}\label{c:sign}
 ((k')^\nu|v)\le A_0\quad\text{for some }\nu=\pm1,\qquad A_0>2(H_0+\delta)+2.
\end{equation}
Indeed a contributing pair $k'=gh^{-1}$ has $(g|v),(h|v)\le H_0$.
If both products exceeded $A_0$, then $(g|k'),(h|(k')^{-1})\le H_0+\delta$, whereas their sum is $|k'|>A_0$.
Use $v^{-1}$ for $D_1$.

In \eqref{c:overlap} pair $k$ with $k':=vkv^{-1}$ by Plancherel.
Discard pairs for which either index belongs to the finite set $\bigcup_{l\le4R+4}E_{l,10L_T}$.
Each costs at most $\tau(D_1)\tau(D_2)$ by positivity.
Otherwise, for $t:=vk^\nu$,
\[
 ((k')^\nu|v)\ge(t|v)-\delta .
\]
For $|k|>4R+4$ this follows from $(t|(k')^\nu)\ge|k|-2r>r$.
In the other case translate a geodesic to $k^\nu$ by $v$.
It has a turn larger than $10L_T$ at some $y$.
Directions from $y$ toward $1,v$ differ by at most $\lceil T\rceil+2$ by the selected path, and similarly for $t,(k')^\nu$ by the translated reversed path.
Thus both geodesics from $1$ to $t,(k')^\nu$ pass through $y$ and $(t|(k')^\nu)\ge|y|\ge(t|v)$.
This proves the inequality.
By \eqref{c:sign} and $(t|v)+(k^\nu|v^{-1})=r$, each remaining nonzero pair has $(k^\nu|v^{-1})\ge r-A_0-\delta$ for some sign.
By \eqref{c:count} there are at most $Ce^{CT}$ choices of $v$ at fixed $k$ and, reversing the argument, at fixed $k'$.
Cauchy--Schwarz proves \eqref{c:overlap}.
Propositions~\ref{prop:geodesic} and~\ref{prop:tensor} now give, with constants independent of $R,T$,
\begin{equation}\label{c:restricted}
 \|\pi(z)\|\le C(1+R)^9 e^{CT}\|z\|_{\min}
 \qquad\left(\supp z\subset\bigcup_{l\le R} U_{l,T}\right).
\end{equation}

\subsection{The peripheral tests}\label{geo:periph}
\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Necessity follows directly by restriction to $C_r^*(H_i)$ and passage to the tracial quotient $N_q$.
For sufficiency, assume that each $\Phi_q|_{D_{H_i}}$ is nuclear for every $\omega$ and shrinking sequence $q$, so that $\pi$ is continuous for the minimal tensor norm on each $D_{H_i}\odot B$ (hence also on their conjugates) by Proposition~\ref{prop:subgroup}.
Take $Y=\bigsqcup_iG/H_i$ in Proposition~\ref{prop:powers}.
If $\pi$ fails to be continuous for the minimal tensor norm on $D_G\odot B$, let $z$, $Q$ and $w_n$ be as in Section~\ref{geo:powers}.
Include the nonidentity support of $z$ and its inverses in $S$.
For fixed $k\ge1$ let $V$ consist of all cones on simple circuits of at most $4k$ half-edges containing a half-edge of an $S$-step from $1$.
This is finite by fineness.
For a word contributing to $w_n$ consider a cone $y$ of a geodesic to $x_n$.
Choose directions from $y$ toward all $x_j$, using the geodesic at the endpoints.
In each block of at most $k$ steps the change is at most $k+2$, since each step avoids $y$.
If it exceeds one, every geodesic joining the block endpoints contains $y$.
Erase loops from the block path.
The geodesic segment through $y$ between consecutive intersections with the resulting simple path completes a simple circuit of at most $4k$ half-edges with part of that path.
Thus $y\in x_jV$ for some step in the block.

Fewer than $L=\max(2,\lceil n^{2/3}\rceil)$ blocks (Proposition~\ref{prop:powers}) have this property, so every turn is at most $\lceil n/k\rceil+(k+2)L+2$.
Use this value for $T$ in \eqref{c:restricted} and $R=n$.
Taking $n$-th roots yields $Q\le e^{C/k}$, impossible as $k\to\infty$ since the graph is fixed.
This includes the empty family, when one can simply take $w_n=z^n$ and $T=1$.

Exactness of $G$ from exactness of the peripheral subgroups is due to Ozawa \cite[Theorem~1 and Corollary~3]{Oza06b}.
In our setup, the coned-off relative Cayley graph has finite quotient under $G$.
Each vertex stabilizer $J$ is either finite or conjugate to one of the exact subgroups $H_i$, hence is exact, and acts freely on $G$.
By Lemma~\ref{lem:stone-cech}, the induced action $J\curvearrowright\beta G$ is amenable for every vertex stabilizer $J$.
Applying \cite[Theorem~1 and the observation before Corollary~2]{Oza06b} with auxiliary space $\beta G$, after pulling back along an extended orbit map, yields an amenable action of $G$ on a compact Hausdorff space, so $G$ is exact by \cite[Theorem~3]{Oza00}.
Proposition~\ref{prop:subgroup} and Theorem~\ref{thm:tracial} therefore give nuclear compression for $G$.
\end{proof}

\subsection{Extending a multiplier from a peripheral subgroup}\label{c:ext}

Fix $H=H_i$ and denote its cone by $p$ and the corresponding finite set $B_i\subset H_i$ from Section~\ref{c:geo} by $B_p$.
For $z\ne p$ write $\Theta(z)\subset H$ for the neighbors of $p$ on geodesics from $p$ to $z$.
On ordinary vertices choose $\theta(g)\in\Theta(g)$ equivariantly for left translation by $H$, by choosing on orbit representatives.

For $J=H,G$ write $L_J(b)$ for the norm of $P_b$ on $L^4$ rows, uniformly over finite widths.
\begin{proposition}\label{prop:extend}
There exist an $H$-equivariant map $\eta\colon G\to\Prob(H)$ and a finite symmetric $F\subset H$ containing $1$ such that
\begin{equation}\label{p:1}
 \eta(h)=\delta_h\ (h\in H),\qquad
 \supp\eta(g)\subset\theta(g)F,\qquad
 L_G(\widetilde b)\le C L_H(b),\quad
 \widetilde b(g):=\sum_{i\in H}\eta_i(g)b(i)
\end{equation}
for every real symbol $b$ with $L_H(b)<\infty$.
The same upper bound holds for the norm of $P_{\widetilde b}$ on $L^{4/3}$ rows.
\end{proposition}

\begin{proof}
\emph{Averaging the directions.}
Use the visual metric $d_0$ based at $p$ and collapse the sets $A_x$ for turns greater than $L_p:=12$ as above, with paid lengths $d_0^\beta$, $0<\beta<1/4$.
The resulting pseudometric $\rho$ is $H$-invariant.
We claim that for some $a>0$,
\[
 \rho(z,w)<a\quad\Longrightarrow\quad i^{-1}j\in B_p^3
 \qquad(i\in\Theta(z),\ j\in\Theta(w)).
\]
Indeed take a chain of cost $s<a$ and remove repeated jumps in the same maximal set.
By the integrated estimate above the sum of the $\beta$-powers of the radii, omitting a largest jump, is at most $Cs$.
Thus the parts on either side of that jump have $d_0$-diameter at most $(Cs)^{1/\beta}$, as does the whole chain without jumps.
Take $a$ so small that this is less than $1/2$.
Two distinct points this close have positive product at $p$, so a geodesic joining them avoids $p$ and any directions toward them differ by at most one.
The same is true across the omitted jump since both points admit geodesics through a common cone at positive depth.
This proves the claim by three comparisons.
We can also assume every neighbor of $p$ has $\rho$-distance at least $a$ from all other vertices.
It lies in no $A_x$, and a first nonconstant step costs at least $(e^{-\epsilon/2}/2)^\beta$ by its depth.

For $i\in H$ put $U_i:=\{z:i\in\Theta(z)\}$ and, on all vertices other than $p$, let
\[
 c_i(z):=(1-2\rho(z,U_i)/a)_+,\qquad
 \eta_i(z):=c_i(z)\Big/\sum_j c_j(z).
\]
The denominator is at least one and the support is contained in $i_0 F$ for every $i_0\in\Theta(z)$ with $F:=B_p^3$.
Hence $\eta$ is equivariant, equals the prescribed point masses on $H$ and is constant on each $A_x$.
At most $2|F|$ summands occur for a pair of vertices.
The Lipschitz estimate on each $c_i$ and normalization therefore give
$\|\eta(z)-\eta(w)\|_1\le C\rho(z,w)\le C d_0(z,w)^\beta$.

\smallskip\noindent\emph{The product off $H$.}
Normalize $L_H(b)\le1$, so $|b|\le1$ by testing single frequencies.
Write $f(z):=\sum_i\eta_i(z)b(i)$, $c(k):=f(kp)$ for $k\notin H$ and $c|_H:=0$.
Set $c^\vee(k):=c(k^{-1})$.
For a polynomial row $W$ put $Z:=P_fW$, $U:=ZW^*$.
We prove
\begin{equation}\label{p:5}
 \|(1-E_H)(ZZ^*-P_c(U^*)-P_{c^\vee}(U)+P_{cc^\vee}(WW^*))\|_2
 \le C\|W\|_2^2 .
\end{equation}
At $k=gh^{-1}\notin H$ the factor multiplying $\widehat W(g)\widehat W(h)^*$ in this difference is
\[
                  (f(g)-f(kp))(f(h)-f(k^{-1}p)).
\]
Put $w:=kp$ and $l:=d(p,w)$.
The identity $(g|w)_p+(h|k^{-1}p)_p=l$ follows from $g=kh$.
Thus the factor has modulus at most $Ce^{-\epsilon\beta l}$.

Choose one geodesic $[p,w]$ for each $k$.
Because $w=kp\ne p$ for $k\notin H$ and $f$ is constant on every $A_x$ ($x\ne p$), Lemma~\ref{lem:turnvanish} at basepoint $o=p$ with $L=L_p$ shows that the factor vanishes whenever $[p,w]$ has a turn larger than $2L_p+6$ at an interior cone.

Write $i,kj$ for the first and last ordinary vertices of $[p,w]$, where $i,j\in H$.
If $\theta(g)\notin iB_p^{L_p+4}$, the directions at $p$ force every geodesic from $w$ to $g$ through $p$ with turn greater than $L_p$.
Translating by $k^{-1}$ puts $h,k^{-1}p$ in $A_{k^{-1}p}$, so the second difference vanishes.
Reversing the path and translating gives the analogous restriction on $\theta(h)$.
Consequently for a nonzero term
\[
 \theta(g)\in iB_p^{L_p+4},\qquad
 \theta(h)\in jB_p^{L_p+4},\qquad
 k=ivj^{-1},\qquad v=i^{-1}kj\in E_{l-1,2L_p+6}.
\]
The last assertion uses the subsegment from $i$ to $kj$, including the case $l=1$.

Let $\xi_i$ be the vector of entrywise absolute Fourier coefficients of $W$ restricted to $\theta^{-1}(iB_p^{L_p+4})$.
Then $\sum_i\|\xi_i\|_2^2\le |B_p^{L_p+4}|\|W\|_2^2$.
Using a direct sum of regular representations, the modulus of the coefficient at $k$ is bounded by
\[
 C e^{-\epsilon\beta l}\langle\lambda(v)\lambda(j^{-1})\xi_j,\lambda(i^{-1})\xi_i\rangle .
\]
For fixed $l,i,j$ the inner products have $\ell^2$-norm over $v$ at most $C(1+l)\|\xi_i\|_2\|\xi_j\|_2$ by duality against \eqref{c:sphere} at the fixed turn bound $2L_p+6$.
The output frequencies are disjoint across triples $l,i,j$ by the choice of one path per $k$.
Squaring and summing over $i,j$ and then over $l$ with $\sum_l(1+l)^2e^{-2\epsilon\beta l}<\infty$ proves \eqref{p:5}.

\smallskip\noindent\emph{The product on $H$.}
Choose representatives $u$ of $Hu$ with $\theta(u)=1$, replacing $u$ by $\theta(u)^{-1}u$.
Write $W_i=\sum_u W_{i,u}\lambda(u)$ with $W_{i,u}\in\mathbb CH$ and collect all $W_{i,u}$ in one row $W_0$.
Then $W_0W_0^*=E_H(WW^*)$.
Use the analogous row $Z_0$ for $Z$.
Equivariance gives $f(hu)=\sum_{j\in F}\eta_j(u)b(hj)$.
For fixed $j$ the multiplier with symbol $b(\cdot j)$ is a row contraction on $L^4$, by right multiplication by $\lambda(j)$ before $P_b$ and by $\lambda(j)^*$ afterwards.
Multiplying entries indexed by $(i,u)$ by $\eta_j(u)$ also contracts the row, since it decreases the sum of the products with their adjoints.
The triangle inequality yields
\[
 \|E_H(ZZ^*)\|_2=\|Z_0\|_4^2\le |F|^2\|W_0\|_4^2\le |F|^2\|W\|_4^2.
\]
Together with \eqref{p:5}, $L^2$ contractivity for the symbols of modulus at most one and H\"older's inequality this gives
$\|Z\|_4^2\le 2\|Z\|_4\|W\|_4+C\|W\|_4^2$.
This proves \eqref{p:1} by density, and trace duality of rectangular corners gives the $L^{4/3}$ bound since $f$ is real.
\end{proof}

\subsection{Subgroups of hyperbolic groups}\label{c:hypsub}
We first record how Fourier support in a peripheral direction controls products.

\begin{lemma}\label{lem:directions}
Suppose a finite $L^4$ row $Z$ is supported where $\theta(g)\in U\subset H$.
If $\widehat{ZZ^*}(k)\ne0$, then there is a pair $g,h\in G$ with $k=gh^{-1}$ and $\theta(g),\theta(h)\in U$; in particular, $\theta(g)=k\theta(h)$ when $k\in H$, and when $k\notin H$ we have
\begin{equation}\label{p:8}
 i\in UB_p\quad\text{or}\quad j\in UB_p
 \qquad(i\in\Theta(kp),\ j\in\Theta(k^{-1}p)).
\end{equation}
For $v\in H$, the corresponding directions for $vkv^{-1}$ may be taken to be $vi$ and $vj$.
\end{lemma}

\begin{proof}
Absolute convergence by Cauchy--Schwarz yields a contributing pair $k=gh^{-1}$ with $\theta(g),\theta(h)\in U$, and $H$-equivariance of $\theta$ gives $\theta(g)=k\theta(h)$ when $k\in H$.
When $k\notin H$, failure of the first inclusion in \eqref{p:8} forces every geodesic from $kp$ to $g$ through $p$, while failure of the second, after translating by $k$, forces every geodesic from $p$ to $g$ through $kp$, a contradiction.
The final assertion follows from left $H$-equivariance of $\Theta$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:relative-nc}]
By Theorem~\ref{thm:relative}, it suffices to verify nuclearity of $\Phi_q|_{D_H}$ for each peripheral subgroup $H=H_i$.

\smallskip\noindent\emph{Case 1: $H$ is amenable.}
If $H$ is amenable, then $D_H$ is nuclear \cite[Theorem~3.4]{AD02}, so $\Phi_q|_{D_H}$ is nuclear.

\smallskip\noindent\emph{Case 2: $H$ is hyperbolic.}
Suppose next that $H$ itself is hyperbolic.
Use its word metric and lexicographically first geodesic paths with a fixed finite symmetric generating set.
All the counts, the automaton and \eqref{c:sphere} hold with fixed constants by the empty family case of the geometric arguments with $H$ in place of $G$.
Use $\xi=\theta$ for the two cuts of Proposition~\ref{prop:geodesic}, keeping the rows in $L^2(M)$.
Construct the two symbols on $H$ as in \eqref{c:symbol}, increasing the threshold $L_0$ there by $\max_{f\in F}|f|$ before choosing $K$.
Extend them by \eqref{p:1}.
As the product changes by at most $|f|$ under right multiplication of the variable by $f$, the extended symbols are one on the required sets.
On their supports we have respectively
\[
 (\theta(w)|v^{-1})\le L_1,\qquad(\theta(z)|v)\le L_1
\]
for a fixed $L_1$, with products taken in $H$.

To prove \eqref{c:overlap}, again pair $k$ with $k':=vkv^{-1}$.
For $k\in H$ the formula $k=\theta(g)\theta(h)^{-1}$ for contributing pairs gives \eqref{c:sign} with $L_1$ in place of $H_0$.
Discard the finitely many pairs with $|k|$ or $|k'|$ at most $4R+4$, at cost $C_R\tau(D_1)\tau(D_2)$.
The argument for $|k|>4R+4$ following \eqref{c:sign} bounds both multiplicities for the rest.
For $k\notin H$ fix directions $i,j$ as in Lemma~\ref{lem:directions}.
Apply \eqref{p:8} to $D_2$ at $k'$ with $vi,vj$.
Then $(vi|v)$ or $(vj|v)$ is at most $L_1+\max_{b\in B_p}|b|=:L_2$.
Thus $(i|v^{-1})$ or $(j|v^{-1})$ is at least $r-L_2$.
By \eqref{c:count} this leaves boundedly many choices of $v$ for fixed $k$.
Starting instead at $k'$ and using $D_1$ gives the reverse bound.
This proves \eqref{c:overlap} by Cauchy--Schwarz.
Consequently \eqref{c:tensor} gives a bound $C(1+R)^9\|z\|_{\min}$ for the restriction of $\pi$ to polynomials supported on the $H$-ball of radius $R$.
Applying it to $(z^*z)^n$ and taking $2n$-th roots proves continuity of $\pi$ for the minimal tensor norm on $D_H\odot B$.
In particular $\Phi_q|_{D_H}$ is nuclear, for arbitrary other peripherals.

\smallskip\noindent\emph{Case 3: $H$ embeds in a hyperbolic group $P$.}
Finally, suppose $H\le P$ with $P$ hyperbolic.
The group $\Gamma:=G*_H P$ is relatively hyperbolic with $P$ replacing $H$ (compare Dahmani's combination theorem \cite[Theorem~0.1(2)]{Dah03}).
Indeed by the normal form theorem \cite{Ser80}, $G\cap P=H$ and the graph of cosets of $G,P$ joined by cosets of $H$ is a tree.
With the same $S$ the new coned graph consists of copies of the old graph on the $G$-cosets, joined at the $P$-cones according to this tree.
A geodesic cannot leave and return to a copy, since it would repeat the exit cone.
Projecting triangle vertices to a copy by the first joining cone toward them gives a triangle or bigon there, hence uniform thinness.
A simple circuit stays in one copy, proving fineness.
A bounded path avoiding a peripheral cone between its neighbors, after erasing loops, completes a bounded circuit through the first edge.
This gives properness of the relative metrics, as required by \cite[Proposition~4.28]{DGO17}.
Use the same $q_n$ in $L(\Gamma)$.
Restrict the nuclear compression of $D_P$ into the tracial ultraproduct of normalized corners to $D_H$, then apply the map induced on corners by $E_G$.
This is well-defined by contraction in the normalized $2$-norm, and gives exactly the required $\Phi_q|_{D_H}$.
Since exactness passes to subgroups, every peripheral $H_i$ is exact and satisfies the criterion of Theorem~\ref{thm:relative}, proving Corollary~\ref{cor:relative-nc}.
\end{proof}

\subsection{Polynomial growth}\label{c:poly}
\begin{proof}[Proof of Corollary~\ref{cor:relative-si}]
A subsequence of word balls in each peripheral group is F{\o}lner since successive volume ratios have lower limit one.
Thus each peripheral is amenable, and Corollary~\ref{cor:relative-nc} gives nuclear compression.
Absorb finite peripherals into $S$, which preserves the other relative metrics.
Triviality of the finite radical gives $C^*$-simplicity by \cite[Theorem~2.35]{DGO17}, and amenability of the peripherals gives bi-exactness by \cite[Proposition~12 and the observation following it]{Oza06b}.
With no remaining peripherals weak amenability follows from \cite[Theorem~2]{Oza08}.
For one infinite peripheral use \cite[Theorem~B]{GRT26}, with the equivalence of relative hyperbolicity definitions in \cite[Theorems~4.4 and~5.1]{Hru10}.

For several infinite peripherals form the graph of groups with vertices $G,P:=\prod_i H_i$ and one oriented edge from $G$ to $P$ for each $H_i$, using its given and coordinate inclusions.
Regard $P$ as hyperbolic relative to itself by the star with leaves indexed by $P$.
The edges are parabolic at both ends and the outgoing groups at $G$ are maximal parabolic with no conjugate of another contained in them.
Indeed distinct peripheral vertices have finite stabilizer intersection, since the edge stabilizers are finite and there are finitely many geodesics joining two given vertices.
For the latter assertion compare with one fixed path, using fineness for the circuits formed between successive intersections.
By \cite[Corollary~1.5]{BW13} the fundamental group is hyperbolic relative to $P$.
It is finitely generated and $P$ has polynomial growth, so the single peripheral result applies.
Restrict the Herz--Schur multipliers $\varphi_i$ to the embedded vertex group $G$, which only compresses their Schur matrices.
Theorem~\ref{thm:analytic} now gives property \textup{(SI)}.
\end{proof}

\section{Hyperbolic groups}\label{proof:a}

In this section, we prove Theorem~\ref{intro:hyp}, which we restate.

\begin{theorem}\label{thm:hyp}
Let $G$ be a non-elementary hyperbolic group.
Then $A_G$ has property \textup{(SI)}.
Moreover, for each positive contraction $h\in F_\omega(D_G)$ with $\tau_\omega(h)=0$, the map
\[
                         D_G\longrightarrow (D_G)_\omega,\qquad a\longmapsto ha
\]
is nuclear.
\end{theorem}

\begin{proof}
Applying Theorem~\ref{thm:relative} with the empty peripheral family ($m=0$) gives nuclear compression for $G$, and exactness of $G$ follows from the empty-family case of the boundary-amenability argument in Section~\ref{geo:periph}, using Lemma~\ref{lem:stone-cech} and \cite[Theorem~1]{Oza06b}.
Since $G$ is weakly amenable by \cite[Theorem~2]{Oza08}, the multiplication result Theorem~\ref{thm:mult} gives the assertion about $a\mapsto ha$.

We include the standard argument for a possibly nontrivial finite radical (compare \cite{Gro87} and \cite[Theorem~III.$\Gamma$.3.2]{BH99}).
For a finite subgroup $F_0\le G$ take a vertex $x$ minimizing $R:=\max_{y\in F_0}d(x,y)$ in the Cayley graph.
Each $fx$, $f\in F_0$, is also a center.
By $\delta$-thinness applied to $x,fx,y$, a vertex midpoint $m$ of $[x,fx]$ satisfies
\[
 d(m,y)\le R-\lfloor d(x,fx)/2\rfloor+2\delta .
\]
Hence $x^{-1}F_0x$ is contained in the ball of radius $4\delta+2$.
A finite normal subgroup $K$ of largest order contains every finite normal subgroup by taking products.
The quotient $Q:=G/K$ is non-elementary hyperbolic since the quotient map is a quasi-isometry, and has trivial finite radical by taking inverse images.
Thus $Q$ is $C^*$-simple and not inner amenable \cite[Theorem~2.35]{DGO17}.

Put $C_K:=C^*(K)$.
The minimal projections $p$ of $C_K^G\subset Z(C_K)$ are the sums of the block units on the individual conjugation orbits.
Choose a section $s\colon Q\to G$ fixing $1$.
Then $pD_G$ is the reduced twisted crossed product of $pC_K$ by $Q$, with action $\Ad u_{s(x)}$ and cocycle $pu_{s(x)s(y)s(xy)^{-1}}$.
Indeed $E_K$ is faithful and kills $pC_Ku_{s(x)}$ for $x\ne1$, so its $pC_K$-valued inner product gives the regular completion.
Transitivity on the blocks gives simplicity for the action and a unique invariant tracial state.
Thus $pD_G$ is simple with unique trace $\tau(\cdot)/\tau(p)$ by \cite[Corollaries~1.2 and~1.4]{BK18}.

Let $(x_n)$ be bounded in $pM_G$ and central in the $2$-norm along $\omega$.
It commutes asymptotically with every $u_g$ since $p$ is central.
For $y\ne1$ in $Q$ set $\xi_n(y):=(\sum_{gK=y}|\widehat x_n(g)|^2)^{1/2}$.
The triangle inequality on cosets gives
\[
 \|\xi_n(t^{-1}\,\cdot\,t)-\xi_n\|_2
       \le\|u_g x_n u_g^*-x_n\|_2\qquad(gK=t).
\]
If $\lim_\omega\|\xi_n\|_2>0$, the normalized squares give a conjugation invariant mean on $Q\setminus\{1\}$.
Thus $\|x_n-E_K(x_n)\|_2\to_\omega0$.
Averaging $E_K(x_n)$ over the finite conjugation image in $\operatorname{Aut}(K)$ changes it by $o_\omega(1)$ in $2$-norm and gives an element of $pC_K^G=\mathbb Cp$.
The GNS von Neumann algebra $pM_G$ is an infinite-dimensional $\mathrm{II}_1$ factor since the $pu_{s(x)}$ are mutually orthogonal and nonzero.

Extending a central sequence by zero and compressing the nuclear multiplication map by $p$ gives the same nuclearity for $pD_G$ with its normalized trace.
The comparison result Theorem~\ref{thm:abstract} therefore applies to each exact summand.
Every trace on a summand of $A_G$ extends by zero to the other summands.
Both conditions on an admissible pair pass to each summand, and summing the finitely many witnesses gives $s^*s=e$ and $fs=s$.
\end{proof}

\section{Graph products}\label{proof:d}

In this section, we recall graph products of groups and prove Theorem~\ref{intro:graph}, which we restate as a theorem and a corollary.

\begin{definition}\label{def:graph-product}
Let $\Gamma=(J,E)$ be a simple graph with countable vertex set $J$ and edge set $E$, and let $\{V_j\}_{j\in J}$ be a family of nontrivial countable discrete groups indexed by $J$.
The \emph{graph product} $P$ of $\{V_j\}_{j\in J}$ along $\Gamma$ is the quotient of the free product $\mathop{*}_{j\in J}V_j$ by the relations $[g,h]=1$ for all $g\in V_i$, $h\in V_j$ with $\{i,j\}\in E$; see \cite[Definition~3.1]{Gre90} and \cite[Definitions~2.9--2.15]{Oya24}.
For a subset $I\subset J$, we write $P_I:=\langle V_j:j\in I\rangle$ for the subgroup generated by the vertex groups on $I$, $\ell(I):=\{j\in J:\{i,j\}\in E\text{ for all }i\in I\}$ for the link (set of common neighbors) of $I$, and $S_j:=\{j\}\cup\ell(\{j\})$ for the closed star of a vertex $j\in J$.
\end{definition}

\begin{theorem}\label{thm:graph}
Let $P$ be the graph product of countably many nontrivial countable amenable groups.
The following are equivalent.
\begin{enumerate}
\item $P$ is bi-exact.
\item $P$ has nuclear compression.
\item There are no disjoint sets of vertices joined by all possible edges between the two sets such that one set generates a nonamenable subgroup and the other generates an infinite subgroup.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:graph-si}
Let $P$ be as in Theorem~\ref{thm:graph}.
If the equivalent conditions of Theorem~\ref{thm:graph} hold and $P$ is infinite and $C^*$-simple, then $A_P$ has property \textup{(SI)}.
\end{corollary}

Before starting the proof, we note how Theorem~\ref{thm:graph} compares with prior bi-exactness and strong solidity results for graph products and Coxeter groups.
Dichotomies excluding $\mathbb Z\times\mathbb F_2$ were established for finitely generated right-angled Coxeter groups in \cite[Theorem~A and Theorem~4.5]{BC24} and for general Coxeter and virtually cocompact special groups in \cite[Theorems~1.1 and~1.3]{BGO25}; bi-exactness was also proved for infinite graph products of uniformly bounded finite groups over uniformly locally finite graphs of girth greater than four in \cite[Theorem~1.5]{Oya24} and classified for graph products of finite-dimensional von Neumann algebras in \cite[Corollary~1.5]{KEY26} (see also the relative bi-exactness results in \cite[Theorem~A]{Hos26} and \cite[Theorem~1.4]{KEY26}).
Theorem~\ref{thm:graph} establishes \textup{(i)}$\Leftrightarrow$\textup{(iii)} for arbitrary countable graphs and arbitrary countable amenable vertex groups, together with its equivalence with nuclear compression \textup{(ii)}.

We first show that $P$ is weakly amenable with constant one and exact, and that the failure of \textup{(iii)} excludes both \textup{(i)} and \textup{(ii)}.
We then recall reduced words in Section~\ref{d:words}, prove $\textup{(iii)}\Rightarrow\textup{(i)}$ in Section~\ref{d:biexact}, and establish the syllable estimates and complete the proofs of Theorem~\ref{thm:graph} and Corollary~\ref{cor:graph-si} in Sections~\ref{d:init}--\ref{d:powers}.

First, $P$ is weakly amenable with constant one.
Indeed, for finite $I$ apply \cite[Theorem~5.5]{Rec17} with the infinite amenable groups $V_j\times\mathbb Z$ on $I$.
Restrict the multipliers to $P_I$, a retract, and extend by zero to $P$ using the canonical conditional expectation onto $L(P_I)$.
These operations preserve the norm bound and every finite test lies in some $P_I$.
In particular $P$ is exact (a general consequence of weak amenability due to Kirchberg and Wassermann \cite{KW99}; see \cite[Section~12.3]{BO08}, and also \cite[Corollary~2.17]{CF17} for reduced graph products of exact $C^*$-algebras).
Indeed the multipliers give uniformly completely bounded finite rank maps $m_i$ on $D_P$ converging in point-norm to the identity.
For an ideal $L\triangleleft C$, if $x\in D_P\otimes C$ vanishes in $D_P\otimes(C/L)$, $(\varphi\otimes\id_C)(x)\in L$ for every $\varphi\in D_P^*$.
Consequently $(m_i\otimes\id_C)(x)\in D_P\otimes L$, and these elements converge in norm to $x$.

Suppose \textup{(iii)} fails.
There are commuting subgroups $U,H$ with $U$ nonamenable and $H$ infinite.
The diagonal copy of $U$ fixes each point of $\beta H\setminus H$, precluding amenability of the left-right action on $\beta P\setminus P$ and hence \textup{(i)} by the characterization following Definition~\ref{def:biexact} and \cite[proof of Lemma~2.4]{PV14}.
Also $L(H)$ is diffuse, since a minimal projection would give a matrix summand and hence a finite-dimensional subrepresentation of the regular representation, whose coefficients vanish at infinity.
Take nonzero projections $q_n\in L(H)$ of trace tending to zero.
Under \textup{(ii)}, $\Phi_q|_{D_U}$ is a nuclear unital homomorphism since $q_n$ commutes with $D_U$.
Extend the first maps of its contractive completely positive factorizations to $\mathcal B(\ell^2 U)$ by \cite[Theorem~1.2.3]{Arv69}.
A point-ultraweak cluster point of the compositions is unital completely positive with $D_U$ in its multiplicative domain.
Composing with $\sigma_q$ and restricting to the diagonal gives an invariant mean on $U$, a contradiction.

\subsection{Reduced words}\label{d:words}
Assume \textup{(iii)}.
Then $P_{\ell(I)}$ is finite if $P_I$ is nonamenable, and amenable if $P_I$ is infinite.
Write a word using nonidentity elements of vertex groups as syllables, labelled by the vertices.
It is reduced if between any two occurrences of one label some other label is nonadjacent to it.
Reduced words for the same element differ by interchanges of neighbors with adjacent labels \cite[Theorem~3.9]{Gre90}, \cite[Theorem~2.14]{Oya24}.
Write $|x|,\supp(x),L(x),T(x)$ for the reduced length, set of labels, possible initial syllables and possible terminal syllables of $x$.

Order occurrences by requiring each to precede all later ones with equal or nonadjacent label and taking transitive closure.
Moving successive minimal elements to the front shows that the linear extensions give precisely the reduced representatives.
Prefixes thus correspond to order ideals, determined by counts at each label.
For $I$ finite there are at most $(1+R)^{|I|}$ prefixes in $P_I$ of length at most $R$, for any word.
Two elements have a greatest common prefix $x\wedge y$.
Indeed, identifying occurrences by label and ordinal at that label, the union of two common prefix ideals is again common, since occurrences in opposite differences are incomparable and hence the defining relations agree.
Likewise there is a greatest $P_I$-prefix, equivariant under left multiplication by $P_I$ since the remainder has no initial label in $I$.
We use the reduced splittings \cite[Lemma~3.2]{CHR13}
\begin{equation}\label{d:cancel}
 x=u c w,\quad y=w^{-1}e z,\quad xy=u(ce)z,\qquad w^{-1}=x^{-1}\wedge y .
\end{equation}
After cancellation, collect the common terminal and initial labels in $c,e$.
These form a clique.
No coordinate cancels by maximality of $w^{-1}$, and any further reduction would give another common label.

By the normal form theorem \cite[Theorem~3.9]{Gre90}, $P_I$ is finite precisely for finite cliques of finite groups.
For $I$ finite, $P_I$ is amenable precisely when the complement graph consists of isolated vertices and disjoint edges with groups of order two at both ends (compare \cite[Definition~3.14 and Theorem~4.1]{AM15}).
Indeed these give amenable factors and infinite dihedral factors.
Otherwise there is a free product of two nontrivial groups, one of order at least three (use two nonneighbors of one vertex if necessary).
Three distinct elements of the factor of order at least three conjugate the other to subgroups generating their free product.
An invariant mean would assign mass at least $1/2$ to each of the three disjoint sets of words starting in a prescribed factor, by translating its complement.

\subsection{Bi-exactness}\label{d:biexact}
We use the characterization of bi-exactness via the left-right action on the Stone--\v Cech remainder recorded after Definition~\ref{def:biexact}, together with the Stone--\v Cech amenable-stabilizer criterion of Lemma~\ref{lem:stone-cech}.

First take $K=P_I$ infinite with $I$ finite.
For each cover $p<q$ in the order of $x\in K$, the labels $i,j$ are nonadjacent and distinct, since equal labels have an intervening obstruction.
Place $p,q$ consecutively and put mass one at the coset of the preceding prefix modulo $P_{I\cap\ell(\{i,j\})}$.
This coset is independent of the extension.
The predecessors of $q$ other than $p$ form an ideal, and any extra earlier occurrences can follow this ideal and are incomparable with both $p,q$.
At every syllable $c$ of infinite $V_j$ also put mass $l_j(c)$ at the coset of its preceding prefix modulo $P_{I\cap S_j}$, unchanged by interchanges.
Here $l_j$ is a proper symmetric subadditive length, obtained by giving successive inverse pairs positive integer costs tending to infinity and minimizing the total cost.
For the first coset the subgroup is amenable since $P_{\{i,j\}}$ is infinite and the link condition applies.
For the second, $P_{I\cap S_j}=V_j\times P_{I\cap\ell(\{j\})}$ is amenable by the same argument for the infinite group $V_j$.

Normalize on the disjoint union of these coset spaces to obtain $\mu_x$, chosen arbitrarily for zero mass.
The mass tends to infinity off finite sets by properness, since each nonminimal occurrence contributes a lower cover and there are at most $|I|$ minimal ones.
Left multiplication by a fixed syllable inserts, deletes or changes a minimal occurrence.
The unaffected covers persist with cosets translated on the left, as one may put the changed occurrence first.
There are at most $|I|$ incident covers since their other ends are incomparable.
A merger changes the weight at an infinite vertex by at most the length of the multiplier, which fixes the $P_{I\cap S_j}$-coset there.
Right multiplication acts similarly at a maximal occurrence without translating cosets.
Thus $\|\mu_{sxt^{-1}}-s\mu_x\|_1\to0$ at infinity for fixed $s,t$.
For a finite test in $K\times K$ replace each atom by a probability measure on $K$ with common finite support and equivariance error $\varepsilon$ for the tested group elements, using amenability of the stabilizers as above.
For the resulting $m_x$, the map $x\mapsto m_x\otimes m_{x^{-1}}$ extends to $\beta K$ with error at most $2\varepsilon$ on its remainder, proving \textup{(i)} for $K$.

For a finite test in $P\times P$ choose $I$ finite containing its labels and put $K:=P_I$,
\[
 I':=I\cup\bigcup\{\ell(F): F\subset I,\ P_F\text{ nonamenable}\}.
\]
This is finite.
On $\beta P_{I'}\setminus P_{I'}$ use the preceding result restricted to $K\times K$ (project probabilities equivariantly by choosing right coset representatives).
On $P\setminus P_{I'}$ all $K\times K$ stabilizers are amenable.
Indeed take $y$ of least length in a double coset $KxK$ there.
For $s,t\in K$ with $sy=yt$ both products are reduced.
Choose a label $j$ of $y$ outside $I'$.
For each $i\in I$ nonadjacent to $j$, counting $i$'s before the first $j$ gives none in $s$.
Thus the stabilizer at $y$ embeds by first projection in $P_{I\cap\ell(\{j\})}$, amenable by choice of $I'$.
Apply the stabilizer argument to this complementary piece and combine the maps on the two clopen remainders to get \textup{(i)}.

\subsection{Initial syllables}\label{d:init}
We prove \textup{(ii)} by showing that $\pi_q$ is continuous for the minimal tensor norm on $D_P\odot N_q^{\mathrm{op}}$ for every $q$.
For a syllable $d$ of label $j$ put $b(g):=1_{\{d\in L(g)\}}$.
Let $Z$ be the Fourier multiplier by $b$ applied to a polynomial row $W$ over $M=L(P)$.
With $H:=P_{\ell(\{j\})}$ and $K:=P_{S_j}$,
\[
 E_K(ZZ^*)=E_H(ZZ^*)\le E_H(WW^*).
\]
Indeed $b$ tests the $V_j$-component of the greatest $K$-prefix.
Thus two selected frequencies with quotient in $K$ have quotient in $H$, and $E_H(Z(W-Z)^*)=0$ by left $H$-invariance.
For $x=gh^{-1}\notin K$ we have
$(b(g)-b(x))(b(h)-b(x^{-1}))=0$.
To see this, write $x=ucw$, $h=w^{-1}ez$, $g=u(ce)z$ as in \eqref{d:cancel}.
If $u\notin H$, a syllable with label $j$ or a label nonadjacent to $j$ occurs in $u$.
No later occurrence of $j$ can become initial past this syllable, so $b(g)=b(x)$.
Likewise $w\notin H$ implies $b(h)=b(x^{-1})$.
Thus two changes require $u,w\in H$.
The clique must lie in $S_j$, as any label outside it blocks an initial $j$ on both sides.
This forces $x\in K$.
Expanding the identity off $K$ bounds the $2$-norm there of $ZZ^*$ by $\|WZ^*\|_2+\|ZW^*\|_2+\|WW^*\|_2$.
Thus $\|Z\|_4^2\le2\|W\|_4\|Z\|_4+2\|W\|_4^2$, giving uniform boundedness on row $L^4$ and by duality on $L^{4/3}$.

Fix finite $I$ and a finite symmetric set of syllables at each $j\in I$, taking all syllables at finite vertices.
For integers $R,T\ge1$ use the alphabet of nontrivial products of at most $T$ chosen syllables at a single vertex.
Let $U_l$ consist of the elements represented by reduced words of length $l\le R$ on this alphabet.
Write $\mathcal B:=C(1+R)^Ce^{CT}$, allowing $C$ depending only on $I$ and the chosen sets to increase.
There are at most $\mathcal B$ clique words (reduced words whose support is a clique), types $(\supp v,L(v),T(v))$ and words in $\bigcup_l U_l$ with amenable support, i.e. with $P_{\supp v}$ amenable.
Indeed the alphabet has size at most $Ce^{CT}$, initial and terminal labels are cliques, and each dihedral factor contributes at most $1+2R$ alternating words.
Types determine inverse types, reducedness of products by disjointness of facing vertex labels, and then the resulting type, since a syllable can pass a factor precisely when adjacent to all its labels.

\subsection{Conjugation}\label{d:conj}
Put $\chi_v(g):=1_{\{L(g)\cap L(v)=\varnothing\}}$ and fix a class $V\subset U_r$ of one type.
Since $L(v^{-1})=T(v)^{-1}$ depends only on the type of $v$, the two symbols $\chi_{v^{-1}},\chi_v$ are constant as $v$ varies in $V$, with multiplier bounds depending only on $I$ by multiplying complements of the preceding tests.
For $L^4$ rows $Z,Z'$ fixed respectively by these multipliers set $D:=ZZ^*$ and $E:=Z'Z'^*$.
We claim
\[
 \sum_{v\in V}\tau(Eu_vDu_v^*)\le\mathcal B\|D\|_2\|E\|_2+C_{R,T}\tau(D)\tau(E)
\]
for some finite $C_{R,T}$ independent of the rows.
In the Plancherel sum write $k':=vkv^{-1}$.
If $\widehat E(k')\ne0$, then $k'=gh^{-1}$ for frequencies of $Z'$ by absolute convergence at $k'$.
By \eqref{d:cancel}, $k'=u d z$ reduced with $u,z^{-1}$ prefixes of $g,h$ respectively and $d$ a clique word.

For each contributing pair we can choose a sign $\nu$ so that all common prefixes of $(k')^\nu$ and $v$ lie in a list of size at most $\mathcal B$ independent of $k,k'$.
If $P_{\supp u}$ is infinite take $\nu=1$.
The prefix ideal misses $u$, since otherwise a minimal occurrence would be initial in both $v$ and $g$.
Its labels thus belong to $\ell(\supp u)$, giving amenable support.
Otherwise take $\nu=-1$.
Now the ideal misses $z^{-1}$ by the test on $h$, leaving two clique words and at most $2|I|$ selected occurrences on our alphabet.

Put $t:=vk^\nu$ and apply \eqref{d:cancel} to $tv^{-1}=(k')^\nu$, writing $t=u_0c_0w_0$.
Split the ideal of $p:=t\wedge v$ in $t$ as $p_1p_2$ according to $u_0$ and $c_0w_0$.
Then $p_1$ prefixes $u_0$ and $v$, hence belongs to the preceding list.
If $p_2$ has amenable support it too has at most $\mathcal B$ choices.
Otherwise $P_{\ell(\supp p_2)}$ is finite.
Every omitted occurrence in $u_0$ precedes the selected part $p_2$ in the chosen representative and is incomparable with it by the ideal property.
Each omitted occurrence of $c_0$ commutes with the selected part of $c_0$ by the clique property and with the selected part of $w_0$ by the ideal property.
Thus all these omitted occurrences have labels in $\ell(\supp p_2)$.
Selected syllables lie in our alphabet since $p$ prefixes $v$, as do the syllables of $w_0$ since it cancels against $v^{-1}$.
The omitted occurrences just described are in a finite clique of finite groups and hence have bounded number and finitely many values.
As $\supp p_2\subset I$, only finitely many $t$, hence pairs $(v,k)$, occur in this last case.
Discard them.
Reducing $v^{-1}t=k^\nu$ cancels exactly $p$, giving $v=p c' z'$ with $c'$ a clique word and $(z')^{-1}$ a prefix of $k^\nu$.
The prefix count now gives at most $\mathcal B$ choices of $v$ for fixed $k$.
Reversing with $v^{-1}$ and $D$ gives the same bound for fixed $k'$, again up to finitely many pairs.
Cauchy--Schwarz proves the claim on the remaining pairs, and positivity bounds each discarded term by $\tau(D)\tau(E)$.

\subsection{Splitting the words}\label{d:split}
We now feed the syllable multipliers of Section~\ref{d:init} and the conjugation bound of Section~\ref{d:conj} into the block-decomposition estimate (Proposition~\ref{prop:boot}) and minimal tensor norm bound (Proposition~\ref{prop:tensor}).
Take the pairwise disjoint sets $U_0,\ldots,U_R$ of reduced words of syllable length $l\le R$ on our finite symmetric syllable alphabet ($U_0=\{1\}$), with splitting indicators $\chi_{i,j}(a,c):=1_{\{ac\in U_{i+j}\}}$ in the framework of Definition~\ref{def:split} and Proposition~\ref{prop:tensor}.
In $\langle T_bX,Y\rangle$ for unit rows and $F_l(b)\le1$, for each frequency $w$ of $X$ and $z$ of $Y$ use the unique splitting
\[
 g=avc,\qquad a:=g\wedge z,\qquad c^{-1}:=(a^{-1}g)^{-1}\wedge w.
\]
Group by lengths $i,r,j$ and types of $v,c$ into at most $\mathcal B$ blocks, with block index sets and dimensions fixed prior to $n,b,X,Y$.
In one block let $\rho_a(z)$ test that $a$ prefixes $z$ and $\chi_{vc}(a^{-1}z)=1$, and let $\lambda_c(w)$ test that $c^{-1}$ prefixes $w$ and $\chi_{v^{-1}}(cw)=1$; these greatest-prefix tests depend only on the indicated indices and fixed types.
Writing $P_f$ for Fourier multiplication, the block contribution is $\langle T_B X',Y'\rangle$ with
\[
 B_v:=[b_{avc}]_{c,a}\in M_{I',J'}(q_nMq_n),\qquad X':=(u_cP_{\lambda_c}X)_c,\qquad
 Y':=(u_a^*P_{\rho_a}Y)_a,
\]
using zeros outside the block, as seen on polynomial rows by moving $u_a$ across the pairing.
Both squared row norms are bounded by the prefix count $\mathcal B$, and $\chi_{v^{-1}},\chi_v$ fix the respective rows since $L(v)\subset L(vc)$.

Moreover $F_r(B)\le\mathcal B F_l(b)$: at a split $v=de$, repeating rows $ec$ and columns $ad$ in the split of $b$ at $i+|d|$ (omitting nonreduced indices) has multiplicities bounded by the prefix count, restricting the type of $c$ drops rows, and prescribing the type of $de$ partitions into at most $\mathcal B$ rectangles of types of $d,e$.
The splits with $i=0$ or $j=0$ bound both row and column square sums of $(B_v)_v$, and $r=0$ has $|V|=1$, so the block-decomposition estimate of Proposition~\ref{prop:boot} with $M_1,K_0,A\le\mathcal B$ and the conjugation bound above yields $\Lambda_R\le\mathcal B$.
Finally, by \eqref{d:cancel}, $a\in U_i$ and $c\in U_j$ satisfy $ac\in U_{i+j}$ if and only if the set of terminal vertex labels of $a$ is disjoint from the set of initial vertex labels of $c$.
Partitioning $U_i$ by its subset of terminal vertex labels in $I$ divides the compatible pairs into at most $2^{|I|}$ disjoint rectangles, so \eqref{c:tensor} in Proposition~\ref{prop:tensor} gives $\|\pi_q(z)\|\le\mathcal B\|z\|_{\min}$ for $z$ supported on $\bigcup_{l\le R}U_l$.

\subsection{Powers}\label{d:powers}
\begin{proof}[Proof of Theorem~\ref{thm:graph}]
The implications $\textup{(i)}\Rightarrow\textup{(iii)}$ and $\textup{(ii)}\Rightarrow\textup{(iii)}$, together with exactness of $P$, were proved at the start of Section~\ref{proof:d}, and $\textup{(iii)}\Rightarrow\textup{(i)}$ was proved in Section~\ref{d:biexact}.
It remains to prove $\textup{(iii)}\Rightarrow\textup{(ii)}$.
If $\pi_q$ fails to be continuous for the minimal tensor norm on $D_P\odot N_q^{\mathrm{op}}$, approximate by a group polynomial, square in the form $x^*x$ and normalize to get $z$ of minimal norm one with $Q:=\|\pi_q(z)\|>1$.
Choose the sets of syllables above to contain its letters, with $d\ge1$ bounding word lengths.
For every infinite vertex group occurring, $P_{S_j}$ is amenable, so $\pi_q$ is continuous for the minimal tensor norm on its conjugates.
Use the disjoint union of $P/P_{S_j}$ over these vertices.
For each $g\in\supp z$ choose a word and mark the coset of each prefix preceding such a syllable.
Apply Proposition~\ref{prop:powers} with this finite set of marks.
In a concatenation of $n$ words the marks are translated by the product of the preceding words.
Interchanging commuting neighbors preserves their cosets and syllables merging at one vertex have the same coset.
Hence fewer than $L=\max(2,\lceil n^{2/3}\rceil)$ visits per coset allow at most $dL$ original letters in each surviving syllable at an infinite vertex.
The resulting polynomials $w_n$ (take $z^n$ if there are no marks) have minimal norm at most one and satisfy
\[
 \|\pi_q(w_n)\|^{1/n}\longrightarrow Q,\qquad
 \|\pi_q(w_n)\|\le C(1+dn)^Ce^{CdL},
\]
by taking $R=dn$, $T=dL$.
This contradicts $Q>1$.
Thus $\pi_q$ is continuous for the minimal tensor norm on $D_P\odot N_q^{\mathrm{op}}$ for every $q$, and \textup{(ii)} follows by Proposition~\ref{prop:subgroup} and Theorem~\ref{thm:tracial}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:graph-si}]
As shown at the start of Section~\ref{proof:d}, $P$ is weakly amenable.
If the equivalent conditions of Theorem~\ref{thm:graph} hold and $P$ is infinite and $C^*$-simple, then $P$ is bi-exact and has nuclear compression, so Theorem~\ref{thm:analytic} gives property \textup{(SI)} for $A_P$.
\end{proof}

\section{A counterexample}\label{proof:e}

In this section, we prove Theorem~\ref{intro:failure}, which we restate, and deduce that the group constructed here does not have nuclear compression.

\begin{theorem}\label{thm:failure}
There is a countably infinite $C^*$-simple acylindrically hyperbolic group $G$ with trivial finite radical which is bi-exact and has Cowling--Haagerup constant one, such that $D_G\otimes B$ fails property \textup{(SI)} for every unital $C^*$-algebra $B$ admitting a tracial state.
Moreover, $G$ is the increasing union of malnormal non-elementary hyperbolic subgroups $G_j$ with trivial finite radical.
\end{theorem}

Sections~\ref{e:partial}--\ref{e:quad} construct the groups $G$ and $G_j$, verify their structural and analytic properties, and establish the quadratic-form estimate used to refute property \textup{(SI)} in Section~\ref{e:fail}.

\subsection{Two partial isomorphisms}\label{e:partial}
We first build a multiple HNN extension $\Gamma_n$ whose defining partial isomorphisms $\beta_a,\beta_b$ form a forest on $K_n\setminus\{0\}$ (forcing the free subgroup $F$ to be malnormal in Section~\ref{e:groups}) while an explicit projection $p_n\in D_{V_n}$ of trace $t_n=3\cdot 2^{-n}$ achieves the large overlap \eqref{e:overlap}.
Let $\mathbf k:=\mathbb Z/2\mathbb Z$ and $V_m:=\mathbf k^m$.
For partial linear isomorphisms we draw one edge from each nonzero vector in each domain to its image, retaining loops and parallel edges in the undirected graph.
Put
\[
 B_m:=\{w:w_m=0\},\qquad W_m:=\{w:w_1=w_m\},\qquad \sigma_m(0,u):=(u,0).
\]
We construct isomorphisms $T_m:B_m\to W_m$ such that $\sigma_m,T_m$ give a tree on $V_m\setminus\{0\}$.
Take $T_2(t,0):=(t,t)$.
For $m\ge3$ let $J$ reverse coordinates on $V_{m-1}$ and put $U:=JT_{m-1}^{-1}J$.
Since $J\sigma_{m-1}^{-1}J=\sigma_{m-1}$, reversing edges and applying $J$ gives a tree for $\sigma_{m-1},U$.
Define $T_m(u,0):=(Uu,0)$ for $u\in W_{m-1}$ and extend to an isomorphism onto $W_m$, since the image so far consists of all vectors with both end coordinates zero.
Deleting the last coordinate on $B_m$ gives exactly the preceding tree.
Each vector ending in one attaches to it once, as a shift source if it starts in zero and a $T_m$ target otherwise.

Fix $n\ge3$, put $q:=n-1$ and choose $v\in V_q\setminus(e_q+(1-T_q)B_q)$, possible by dimension, where $e_q$ is the last basis vector.
Put
\[
 \theta_b:=\sigma_n,\qquad
 \theta_a(t,u,t):=(t,T_q(u,0)+tv)\quad(u\in V_{q-1}).
\]
These maps are injective and give a tree.
Indeed on vectors starting in zero we recover the tree for $\sigma_q,T_q$ upon deleting that coordinate.
On vectors starting in one the remaining coordinates transform under $\theta_a$ by $(u,1)\mapsto T_q(u,0)+v$.
There is no fixed point by the choice of $v$.
On a longer cycle the differences of consecutive vertices would give a nonzero periodic orbit of $T_q$, impossible in a tree.
Thus this partial injection gives disjoint paths, including singletons, each with a unique terminal since the domain consists of the vectors ending in one.
The terminals are precisely the vectors in this part ending in zero.
Exactly these terminals receive one shift edge each from the preceding tree.

Let $F=\langle a,b\rangle$ be free, $S:=\{a,b,a^{-1},b^{-1}\}$, $\theta_{s^{-1}}:=\theta_s^{-1}$ and $D_s:=\operatorname{dom}\theta_s$.
Choose $c_s\in V_n\setminus D_s$ and new independent vectors $\eta_s$.
Set
\[
 K_n:=V_n\oplus\bigoplus_{s\in S}\mathbf k\eta_s,\qquad
 H_s:=V_n\oplus\mathbf k\eta_{s^{-1}},
\]
and define
\[
 \beta_s(d+xc_s+y\eta_{s^{-1}}):=\theta_s(d)+yc_{s^{-1}}+x\eta_s
\]
for $d\in D_s$ and $x,y\in\mathbf k$.
Then $\beta_s:H_s\to H_{s^{-1}}$ has inverse $\beta_{s^{-1}}$.
The graph of $\beta_a,\beta_b$ is a forest since its restriction to $V_n$ is the above tree and each vertex outside $V_n$ belongs to at most one $H_s$.
Form the multiple HNN extension
\[
 \Gamma_n:=\langle K_n,a,b\mid shs^{-1}=\beta_s(h),\ h\in H_s,\ s=a,b\rangle .
\]
For $C:=\{0,\alpha,\gamma\}$, where $\alpha,\gamma$ are the first and last coordinate forms, take the projection $p_n\in D_{V_n}$ corresponding to $C\subset\widehat{V_n}$ under the Fourier transform, namely
\[
 p_n:=2^{-n}\sum_{w\in V_n,\ x\in C}(-1)^{x(w)}u_w,\qquad t_n:=\tau(p_n)=3\cdot2^{-n}.
\]
All $u_sp_nu_s^*$ belong to the abelian algebra $D_{K_n}$.
For $w\in V_n$ we have $\beta_s(w)\in V_n$ exactly on $D_s$, so character orthogonality gives
\[
 \tau(p_nu_sp_nu_s^*)=2^{-2n}|D_s|\cdot
 \big|\{(x,y)\in C^2:x|_{D_s}=y\circ\theta_s\}\big|.
\]
For $a$ the restrictions are $0,t,t$ and the pullbacks are $0,t,(T_q(u,0))_q+tv_q$.
The last depends on $u$ by surjectivity, so the count is three.
For $b$ we get $0,0,w_n$ and $0,w_2,0$, giving four.
As $|D_s|=2^{n-1}$ and inverse letters give equal overlaps,
\begin{equation}\label{e:overlap}
 \sum_{s\in S}\tau(p_nu_sp_nu_s^*)=
 2\cdot 2^{-2n}2^{n-1}(3+4)=\tfrac73t_n .
\end{equation}

\subsection{The groups}\label{e:groups}
Let $U$ be free on $c,d$, put $F':=F*U$, $\Gamma'_i:=\Gamma_i*U$ and set
\[
 H:=\mathop{*}_{F,\,i\ge3}\Gamma_i,\quad G:=H*U,\qquad
 G=\mathop{*}_{F',\,i\ge3}\Gamma'_i,\quad
 G_j:=\mathop{*}_{F',\,3\le i\le j}\Gamma'_i .
\]
The two presentations agree by identifying the stable letters, with $c,d$ having trivial associated subgroups.

We use Bass--Serre normal forms and trees \cite[I.5]{Ser80}.
First we show $F'\cap gF'g^{-1}=\{1\}$ whenever $g\in\Gamma'_i\setminus F'$.
In the Bass--Serre tree of the HNN extension the vertices $fK_i$, $f\in F'$, span the Cayley tree $T$ of $F'$ by reducedness.
The intersection preserves $T,gT$.
If disjoint, their shortest joining segment has a fixed endpoint in $T$, so the intersection is trivial.
Otherwise, up to left and right multiplication by $F'$, we have $g=h\in K_i\setminus\{1\}$.
Retraction killing $K_i$ shows any word $w$ in the intersection commutes with $h$.
In $whw^{-1}$ the successive conjugations from the innermost letter out must all be defined, since at the first failure the remaining word is reduced of positive stable length.
Thus a nonempty reduced $w$ gives a closed walk without backtracking in the forest, a contradiction.
Likewise $F$ is malnormal in $\Gamma_i$.

In the tree of the star with center $F'$ and leaves $\Gamma'_i$, the common stabilizer of two distinct edges at a leaf is conjugate to $F'\cap gF'g^{-1}$ for some $g\in\Gamma'_i\setminus F'$, hence trivial.
Collapsing the subtree spanned by $F'$ and $\Gamma'_3,\ldots,\Gamma'_j$ gives center $G_j$ with the same property at the remaining leaves.
Hence $G_j$ is malnormal in $G$, since a path between distinct center vertices crosses a leaf.
Also $K_{j+1}\cap G_j=\{1\}$ by normal form, so the countable union is strictly increasing.
Similarly taking $\Gamma_n$ as center in $H$ shows it is malnormal in $H$, hence in $G$.

Each $\Gamma'_i$ is virtually free.
Indeed extend the regular permutation action of $K_i$ on itself by choosing for each letter a permutation intertwining the two associated subgroup actions, which are free with equally many orbits.
The kernel acts freely on the tree.
In the finite star all edge inclusions are isometric for the free basis enlarged at each leaf by $K_i$, by the retractions onto $F'$.
Every segment of length three has trivial pointwise stabilizer.
The acylindrical combination theorem \cite[p.~185]{Kap01} gives hyperbolicity of $G_j$, which contains $F$.
Both $G_j$ and $G$ are free products of two infinite groups, hence $C^*$-simple with unique trace \cite[Theorem~1.1]{PS79}.
Averaging over a nontrivial finite normal subgroup would give a nonscalar central projection.
The tree of $H*U$ has trivial edge stabilizers.
Moving both endpoints of a segment of length at least $2m+4$ by at most $m$ sends a middle edge into the segment within $m$ of its original position, by comparing distances to the initial endpoint.
Thus at most $2m+1$ elements do so.
This gives acylindricity, and the axes of $ac,bd$ diverge at both ends of the fundamental edge.

For bi-exactness we check amenability of the left-right action on the Stone--\v Cech remainder $\partial G$, using the characterization recorded after Definition~\ref{def:biexact} \cite[Definition~2.3 and Lemma~2.4]{PV14}.
Take $G_0:=G_j$ with $G_0\times G_0$ containing a given finite test.
Hyperbolicity of $G_0$ gives exactness of $G_0$ (hence of $G_0\times G_0$) and amenability of $(G_0\times G_0)\curvearrowright\partial G_0$ \cite[Proposition~12 and the following observation]{Oza06b}.
Because $G_0\times G_0$ acts freely on $G\setminus G_0$ by malnormality, the Stone--\v Cech amenable-stabilizer criterion of Lemma~\ref{lem:stone-cech} gives amenability of $(G_0\times G_0)\curvearrowright\beta(G\setminus G_0)$, and combining the resulting maps into $\Prob(G_0\times G_0)\subset\Prob(G\times G)$ on the two clopen pieces $\partial G_0$ and $\beta(G\setminus G_0)\setminus(G\setminus G_0)$ of $\partial G$ proves the assertion.

\subsection{Weak amenability}\label{e:wa}
Fix $j\ge3$ and put $G_0:=G_j$.
Let $X$ be the tree of the finite star for $G_0$ and $Y$ the HNN tree obtained by writing $G_0$ over $K:=\mathop{*}_{i=3}^j K_i$ with associated maps $\mathop{*}_{i=3}^j\beta_{t,i}$ for each letter $t$, restoring indices and including the trivial maps for $c,d$.
This presentation follows by multiplying the relations on the factors.
For $g\notin F'$ write $g=g_1\cdots g_m$ with $g_l\in\Gamma'_{i_l}\setminus F'$ and adjacent indices distinct.
Thus $d_X(F',gF')=2m$.
Minimize the total number $k$ of stable letters among all such spellings in the respective leaves.
The concatenation is HNN reduced over $K$.
Indeed a pinch (a reducible subword $tht^{-1}$ or $t^{-1}ht$ with $h$ in the corresponding associated subgroup) within a leaf contradicts minimality.
A pinch across leaves has
\[
 g_l=P t h_l,\qquad g_v=h_v\ (l<v<w),\qquad
 g_w=h_w t^{-1}Q,\qquad h_l\cdots h_w\in \mathop{*}_{i=3}^j H_{t,i} .
\]
Here $h_v\in K_{i_v}$ and only endpoints can be trivial.
Free product normal form gives $h_v\in H_{t,i_v}$ throughout.
Replacing the endpoint factors by $g_lt^{-1},tg_w$ and intermediate factors by $tg_vt^{-1}$ preserves the product and leaf conditions while removing two letters.
Thus $d_Y(K,gK)=k$.
At most $m+k$ base elements from the finite union of $K_i$ suffice, and on $F'$ the second distance is word length.
This proves properness on $X\times Y$, a two-dimensional CAT$(0)$ cube complex.
Hence $G_0$ has constant one \cite[Theorem~5.5]{GH10}.
Extending a multiplier by zero preserves its Schur multiplier norm, since the matrix splits into identical diagonal blocks on the right cosets $G_0g$, with zero entries between blocks.
Taking $j$ large for each finite test proves the claim for $G$.

\subsection{A quadratic form}\label{e:quad}
We now construct a self-adjoint operator $A_n$ whose expectation at $p_n$ is strictly positive while its quadratic form is nonpositive on $\ell^2(K_n)p_n^\perp$, creating the obstruction used in Section~\ref{e:fail}.
Fix $n$ and write $p:=p_n$, $\Gamma:=\Gamma_n$.
On $\mathcal H_n:=\ell^2(G)p$ put $v_s:=pu_sp$, $T_sx:=u_sxv_s^*$ and $I_s:=T_s^*T_s$.
Then $T_s^*=T_{s^{-1}}$ and $I_s$ is right multiplication by the projection $v_s^*v_s=pu_s^*pu_s\in D_{K_n}$.
Put $r:=\sqrt{4/3}$ and
\[
 A_n:=\sum_{s\in S}(T_s-r^{-1}I_s)-(r-r^{-1})1.
\]
This self-adjoint operator has norm at most $8+r$.
Since $T_sp=u_spu_s^*p$ and $\langle I_sp,p\rangle=\|T_sp\|_2^2$, \eqref{e:overlap} gives
\[
 t_n^{-1}\langle A_np,p\rangle=(1-r^{-1})7/3-(r-r^{-1})=(r-1)^2 .
\]
We show $\langle A_nx,x\rangle\le0$ for $x\perp\ell^2(K_n)p$.

Label $g\in\Gamma\setminus K_n$ by its first stable letter in reduced form.
The list of letters is well defined by HNN normal form and invariant under right multiplication by $K_n$.
On $G\setminus\Gamma$ the action $(h,k)g=hgk^{-1}$ of $F\times\Gamma$ is free by malnormality of $\Gamma$.
Identify each orbit with $F\times\Gamma$.
Orient the tree with edges $\{h,sh\}$ of $F$ towards one end and label $(h,k)$ by $t$ if the outgoing edge goes to $t^{-1}h$.

Let $P_t$ project onto the closed span of $u_gp$ for $g$ with label $t$.
The $P_t$ are mutually orthogonal, commute with $I_s$ by right $K_n$-invariance, and sum to the projection $P$ off $\ell^2(K_n)p$.
For $J_s:=P-P_{s^{-1}}$ we have $T_sJ_s=P_sT_sJ_s$.
Indeed if $h$ has label different from $s^{-1}$, the edge from $sh$ to $h$ is outgoing at $sh$, so $sh$ has label $s$.
Right multiplication by $\Gamma$ preserves this first coordinate.
Inside $\Gamma$, in $T_sx=u_sxu_s^*p$, prepending $s$ causes no cancellation on $J_s$ and appending $s^{-1}$ can cancel at most the last original letter, leaving the initial $s$.

Since $J_s$ commutes with $I_s$, $Q_s:=T_sJ_sT_s^*$ is a projection and $Q_s\le I_{s^{-1}}P_s$.
The range projections for the two initial parts of $T_s$ are therefore orthogonal.
For $x=Px$ this gives
\[
 \langle T_sx,x\rangle=
 \langle T_s I_sJ_sx,Q_sx\rangle+
 \langle T_s I_sP_{s^{-1}}x,(I_{s^{-1}}-Q_s)x\rangle .
\]
Weighted Cauchy--Schwarz gives
\begin{align*}
 2\operatorname{Re}\langle T_sx,x\rangle
 &\le r^{-1}\|I_sJ_sx\|^2+r\|I_sP_{s^{-1}}x\|^2
      +r\|Q_sx\|^2+r^{-1}\|(I_{s^{-1}}-Q_s)x\|^2\\
 &\le \sum_{t=s,s^{-1}}\big(r^{-1}\|I_tx\|^2+(r-r^{-1})\|P_{t^{-1}}x\|^2\big).
\end{align*}
Summing over $s=a,b$ and using $\sum_t\|P_tx\|^2=\|x\|^2$ proves the assertion.

\subsection{Failure of property (SI)}\label{e:fail}
\begin{proof}[Proof of Theorem~\ref{thm:failure}]
The structural and analytic properties of $G$ and the increasing chain $G_j$ were proved in Sections~\ref{e:groups} and~\ref{e:wa}.
It remains to show that $D_G\otimes B$ fails property \textup{(SI)} for every unital $C^*$-algebra $B$ admitting a tracial state.
Choose a symmetric probability measure $\mu$ positive everywhere on $G$ and put $w:=\sum_{k\ge0}2^{-k-1}\mu^{*k}$.
Since $2w=\delta_1+\mu*w$, we have $w(g^{-1}h)\le C_gw(h)$ for $C_g:=2/\mu(g)=C_{g^{-1}}$.
Thus the positive contractions
\[
 h_n:=\sum_{g\in G}w(g)u_gp_nu_g^*,\qquad
 d_n:=\frac{\log(1+l_nh_n)}{\log(1+l_n)},\qquad l_n:=t_n^{-1/2}
\]
satisfy $h_n\ge p_n/2$ (from the $k=0$ term $2^{-1}\delta_1$ of $w$) and $C_g^{-1}h_n\le u_gh_nu_g^*\le C_gh_n$.
Operator monotonicity of the logarithm gives
\[
 \|[u_g,d_n]\|\le\frac{\log C_g}{\log(1+l_n)},\qquad
 \|(1-d_n)p_n\|^2\le\|p_n(1-d_n)p_n\|
 \le1-\frac{\log(1+l_n/2)}{\log(1+l_n)} .
\]
Both tend to zero.
In $A=D_G\otimes B$ all tracial states restrict to $\tau$ on $D_G\otimes1$.
As $\tau(d_n)\le l_nt_n/\log(1+l_n)\to0$ and $(1-d_n)^m\ge1-md_n$, the pair $e=[(d_n)],1-e$ is admissible in $F_\omega(A)$.

If $x=[(x_n)]\in F_\omega(A)$ satisfies $x^*x=e$ and $ex=0$, then
\[
 \|(x_n^*x_n-1)p_n\|+\|p_nx_n\|\longrightarrow_\omega0
\]
by $p_nx_n=p_n(1-d_n)x_n+p_nd_nx_n$.
Use the regular representation and a tracial GNS representation of $B$ on $\mathcal L$ with unit vector $\zeta$.
On $\mathcal H_n\otimes\mathcal L$ let $X_n$ represent $x_n$, put $R_n:=A_n\otimes1$, $\xi_n:=t_n^{-1/2}p_n\otimes\zeta$ and $y_n:=X_n\xi_n$.
Right multiplications commute with $A$, so $\|[R_n,X_n]\|\le\sum_{s\in S}\|[u_s,x_n]\|\to_\omega0$.
As $p_n\xi_n=\xi_n$, we have $(X_n^*X_n-1)\xi_n\to_\omega0$.
Consequently
\[
 \langle R_n y_n,y_n\rangle
 =\langle R_n\xi_n,X_n^*X_n\xi_n\rangle+o_\omega(1)
 =(r-1)^2+o_\omega(1).
\]
But the projection $Q$ onto $\ell^2(K_n)p_n\otimes\mathcal L$ is dominated by left multiplication by $p_n\otimes1$, because $K_n$ is abelian so $p_nu_gp_n=u_gp_n$ for all $g\in K_n$.
Thus $\|Qy_n\|\le\|p_nx_n\|\to_\omega0$.
Applying the quadratic-form estimate of Section~\ref{e:quad} to the components of $(1-Q)y_n$ in an orthonormal basis of $\mathcal L$ gives $\langle R_ny_n,y_n\rangle\le2(8+r)\|y_n\|\|Qy_n\|$, a contradiction.
\end{proof}

\subsection{Bi-exactness without nuclear compression}\label{e:nc}
Combining Theorem~\ref{thm:failure} with Theorem~\ref{thm:analytic}, we obtain the following consequence.

\begin{corollary}\label{cor:no-nc}
The group $G$ of Theorem~\ref{thm:failure} is countably infinite, $C^*$-simple and bi-exact, has Cowling--Haagerup constant one, and does not have nuclear compression.
\end{corollary}

\begin{proof}
The first four properties are part of Theorem~\ref{thm:failure}.
Since the Cowling--Haagerup constant of $G$ is one, $G$ is weakly amenable by Definition~\ref{def:wa}.
The Jiang--Su algebra $\Zalg$ is unital and admits a tracial state, so Theorem~\ref{thm:failure} with $B=\Zalg$ shows that $A_G=D_G\otimes\Zalg$ fails property \textup{(SI)}.
If $G$ had nuclear compression, Theorem~\ref{thm:analytic} would give property \textup{(SI)} for $A_G$.
\end{proof}

\begin{remark}\label{rem:graph-limit}
Corollary~\ref{cor:no-nc} shows that bi-exactness does not imply nuclear compression in general, so the implication from \textup{(i)} to \textup{(ii)} in Theorem~\ref{thm:graph} depends on the graph product structure.
In particular, by Theorem~\ref{thm:graph}, the group $G$ of Theorem~\ref{thm:failure} is not isomorphic to a graph product of countably many nontrivial countable amenable groups.
\end{remark}

\section{Excision, quasitraces and tensor products}\label{sec:applications}

Throughout the rest of the paper we write $F:=\mathbb F_2$ and $D:=A_F=C_r^*(F)\otimes\Zalg$.
Theorem~\ref{thm:hyp} gives property \textup{(SI)} for $D$.
In this section we apply Theorems~\ref{thm:hyp} and~\ref{thm:failure} to excision, quasitraces and tensor slices; Section~\ref{sec:monodromy} pairs Lemma~\ref{lem:coset-slice} with Corollary~\ref{cor:relative-si} to construct monodromy crossed products with matching invariants, and Section~\ref{sec:actions} turns to positive permanence results for pureness and equivariant property \textup{(SI)} under amenable actions.

\subsection{Excision and inductive limits}
Recall from \cite[Definition~2.5 and Lemma~5.4]{KR14} that a completely positive map $\varphi\colon A\to A$ can be \emph{excised in small central sequences} if for each admissible pair $e,f$ one can find $s\in A_\omega$ satisfying
\[
                    fs=s,\qquad s^*as=\varphi(a)e\quad(a\in A).
\]
We use this formulation for simple separable unital algebras with unique trace.
Indeed, writing $\|x\|_{2,\omega}^2:=\tau_\omega(x^*x)$, we have $\sup_m\|1-f^m\|_{2,\omega}^2=1-\lim_m\tau_\omega(f^m)$ by spectral calculus.
For $\varphi=\id_A$ the equations imply $s^*s=e$ and, on expanding $(as-sa)^*(as-sa)$, also $as=sa$.
Conversely the witness in Definition~\ref{def:si} excises $\id_A$.

\begin{corollary}\label{cor:excision-limit}
There is a simple separable unital exact stably finite $C^*$-algebra with unique trace which absorbs $\Zalg$ and fails property \textup{(SI)} at every $\omega$.
Every nuclear completely positive self-map of this algebra can be excised in small central sequences, but its identity map cannot.
It is an inductive limit of simple separable unital exact $\Zalg$-stable $C^*$-algebras with unique trace and property \textup{(SI)}, with unital injective connecting maps.
\end{corollary}

\begin{proof}
Take $A_G$ for the group of Theorem~\ref{thm:failure}.
Bi-exactness gives exactness and $C^*$-simplicity gives uniqueness of trace by \cite[Theorem~1.3]{BKKO17}.
Tensoring with $\Zalg$ preserves simplicity and uniqueness of trace, and the faithful trace gives stable finiteness.
The pair $e,1-e$ in Section~\ref{e:fail} obstructs excision of the identity for every $\omega$, even though $\|1-(1-e)^m\|_{2,\omega}=0$ for every $m$.
The argument in Section~\ref{b:excision} applies to every nuclear completely positive self-map by strict comparison and \cite[Proposition~5.10]{KR14}.
Finally the canonical inclusions give $A_G=\varinjlim A_{G_j}$, since the group ring of $G$ is the union of those of the $G_j$.
Theorem~\ref{thm:hyp} applies at each stage, and the trivial finite radicals give $C^*$-simplicity as in Section~\ref{proof:a}.
\end{proof}

\begin{remark}\label{rem:kirchberg}
Corollary~\ref{cor:excision-limit} answers the question following Theorem~17 in Kirchberg's report on joint work with R{\o}rdam \cite[p.~3198]{Kir12}.
The identity map of $D$, on the other hand, can be excised in small central sequences by Theorem~\ref{thm:hyp} even though $D$ is nonnuclear: $D_F$ is nonnuclear by Lance's theorem \cite{Lan73} (see \cite[Theorem~2.6.8]{BO08}), and $D_F$ is the image of a conditional expectation on $D$.
\end{remark}

\subsection{Quasitraces on central sequence algebras}
The argument for Proposition~\ref{prop:fullness} gives a class of examples for \cite[Problem~I]{STW25}.
For the negative answer in general see Blackadar and R{\o}rdam \cite[Corollary~5.1]{BR26}.

\begin{corollary}\label{cor:quasitraces}
Let $U$ be an infinite-dimensional unital UHF algebra.
For $C=D$ or $C=D_F\otimes U$, every bounded $2$-quasitrace on $F_\omega(C)$ is a scalar multiple of $\tau_\omega$.
In the UHF case $F_\omega(C)$ is nonexact.
\end{corollary}

\begin{proof}
\emph{Uniqueness of $2$-quasitraces.}
The hypotheses on $D_F$ in Theorem~\ref{thm:abstract} follow from Theorem~\ref{thm:hyp} and the conjugation gap used in the proof of Theorem~\ref{thm:analytic}.
In the UHF case the proof of Proposition~\ref{prop:av} works with $U$ in place of $V$.
Indeed each infinite tail contains a unital copy of $M_2\oplus M_3$ since every sufficiently large integer is $2a+3b$ with $a,b\ge1$.
In Lemma~\ref{lem:car}, beyond the block supporting $y_n$, take increasingly long finite tensor blocks in the remaining tail.
Their matrix dimensions tend to infinity, so \cite[Theorem~1.4]{CM14} applies along those dimensions.
Thus in both cases, writing $B:=F_\omega(C)$ and $I:=B\cap J_C$, we have fullness of $1-h$ for every positive contraction $h\in I$.
The proof of Proposition~\ref{prop:fullness} shows that $B/I$ is a finite factor and that every normalized $2$-quasitrace $\rho$ on $B$ vanishes on $I_+$.

To see explicitly how $\rho$ descends, let $x,y\ge0$ have the same image.
By \cite[Proposition~4.6]{KR14} choose a positive contraction $h\in I$ commuting with $x,y$ and satisfying $h(x-y)=x-y$.
Additivity on commuting elements gives
\[
          \rho(x)=\rho((1-h)x)=\rho((1-h)y)=\rho(y).
\]
The same argument works in $M_2(B)$ with $h$ on the diagonal, since the matrix extension vanishes on $M_2(I)_+$ by domination by twice the diagonal.
Commuting positive classes admit commuting positive lifts by cutting both lifts by $1-h$ with $h$ acting as a unit on the commutator.
Thus $\rho$ descends to a normalized $2$-quasitrace on the factor, where comparison of projections and spectral approximation give the normalized trace.

\smallskip\noindent\emph{Nonexactness in the UHF case.}
For nonexactness put $B:=F_\omega(D_F\otimes U)$.
Choose finite quotients $L_i$ of $F$ separating the balls of radius $i$.
One can extend each generator's left translation on such a ball to a permutation of the next ball and take the finite group generated by the permutations.
In a matrix block beyond the first $n$ tensor factors of $U$ take the regular representations of $L_1,\ldots,L_n$ in direct sum, filling the remaining dimension by trivial representations.
This gives unitaries $v_s\in B$ representing $F$.
Every one of these finite regular representations factors through $C^*(v_s:s\in F)$ by the norm bound on each repeated block.

As in Wassermann's argument \cite{Was76}, there is a state on $B\otimes C^*(F)$ taking $v_s\otimes w_t$ to $\mathbf1_{\{s=t\}}$, where $w_t$ are the universal unitaries.
Indeed on the generated subalgebra take limits of the vector states at $|L_i|^{-1/2}\sum_{x\in L_i}\delta_x\otimes\delta_x$ for the two regular actions and extend.
Its restriction to the second tensor factor is the regular trace, so it vanishes on $B\otimes\ker(C^*(F)\to D_F)$ by Cauchy--Schwarz.
Exactness would give a state on $B\otimes D_F$ taking every $v_s\otimes u_s$ to one.
This is impossible since by absorption the diagonal representation is a multiple of the regular representation of the nonamenable group $F$.
\end{proof}

\subsection{A slice at an amenable subgroup}
For any unital $C^*$-algebra $B$, including the case $T(B)=\varnothing$, we use the same norm ultrapower and relative commutant $F_\omega(B)$ as in Section~\ref{sec:prelim}.
The next lemma gives both a way to recover $F_\omega(B)$ from a tensor product and an obstruction to property \textup{(SI)}.

\begin{lemma}\label{lem:coset-slice}
Let $N\le G$ be amenable and let $K\le G$ normalize $N$.
Suppose conjugation by $K$ on $\ell^2((G/N)\setminus\{N\})$ has spectral gap, in the sense that there exist a finite subset $S\subset K$ and $c>0$ such that $\sum_{k\in S}\|U_k\xi-\xi\|^2\ge c\|\xi\|^2$ for every $\xi\in\ell^2((G/N)\setminus\{N\})$, where $U_k$ is the unitary induced by conjugation on $G/N$.
For every unital $C^*$-algebra $B$ the slice $u_g\otimes b\mapsto\mathbf1_N(g)b$ induces a split surjective $*$-homomorphism
\[
                     F_\omega(D_G\otimes B)\longrightarrow F_\omega(B).
\]
If $N$ is infinite, $D_G$ has unique trace and $T(B)\ne\varnothing$, then $D_G\otimes B$ fails property \textup{(SI)} at every $\omega$.
\end{lemma}

\begin{proof}
The permutation representation $\pi$ of $G$ on $\ell^2(G/N)$ factors through $D_G$.
Indeed its cyclic coefficient $\mathbf1_N$ is a pointwise limit of regular coefficients of normalized indicators of F{\o}lner sets in $N$.
Represent $B$ faithfully on $\mathcal H$ and set $V\xi:=\delta_N\otimes\xi$, $P:=VV^*$ and $X:=(\pi\otimes\id)(x)$ for $x\in D_G\otimes B$.
The slice is $E(x):=V^*XV$.
For $k\in K$, the conjugation operator $U_k$ tensored with $1_{\mathcal H}$ satisfies
\[
 (U_k-1)XV=\big((\pi(k)\otimes1)X(\pi(k)^*\otimes1)-X\big)V
\]
since right translation by $k^{-1}$ commutes with the left action.
Since $U_k$ fixes $\delta_N$, we have $(U_k-1)XV=(U_k-1)(1-P)XV$, where $(1-P)XV$ takes values in $\ell^2((G/N)\setminus\{N\})\otimes\mathcal H$; amplifying the spectral gap inequality therefore gives
\[
          c\|(1-P)XV\|^2\le\sum_{k\in S}\|[u_k\otimes1,x]\|^2 .
\]
Thus $E(xy)-E(x)E(y)=V^*X(1-P)YV$ vanishes on passing to central sequences.
Bimodularity gives centrality of the image and $b\mapsto1\otimes b$ gives the section.

For infinite $N$ average $n$ distinct group unitaries from $N$ to get $v_n$ and put $b:=[(v_n^*v_n)]\in J_{D_G}$, since $\tau(v_n^*v_n)=1/n$.
By \cite[Proposition~4.6]{KR14} take a positive contraction $h\in J_{D_G}\cap F_\omega(D_G)$ with $hb=b$.
Then $h\ge b$ and $E(b\otimes1)=1$, so $E(h\otimes1)=1$.
Every trace on the product restricts to $\tau$ on $D_G$.
Thus $e:=h\otimes1$ and $1-e$ are admissible, while their images $1,0$ admit no witness.
\end{proof}

We will use the gap hypothesis whenever $K$ is nonamenable and all stabilizers off the distinguished coset are amenable.
Indeed the preceding coefficient argument applies to each orbit, so a lower bound for $\sum_{k\in S}(1-u_k)^*(1-u_k)$ in $D_K$ works on every orbit.
For $K=G=F$ and $N=\{1\}$ the stabilizers are cyclic since the centralizer of a nontrivial element acts faithfully by translations on its axis in the Cayley tree.

\begin{corollary}\label{cor:slice-questions}
For any unital $C^*$-algebra $B$, the central sequence algebras of $D_F\otimes B$ and $B$ have characters simultaneously.
If $T(B)\ne\varnothing$, property \textup{(SI)} at $\omega$ passes from $D_F\otimes B$ to $B$.
When $B$ is also separable, $D_F\otimes B$ absorbs $\Zalg$ if and only if $B$ does.
\end{corollary}

\begin{proof}
Compose characters with the slice or its section.
Every trace on $B$ extends by tensoring with $\tau$, so the section preserves admissibility and the slice returns a witness.
For absorption apply \cite[Theorem~2.5]{KR15} to a unital copy of $\Zalg$ in the central sequence algebra and its image under the slice.
The converse follows by associativity.
\end{proof}

\begin{remark}\label{rem:slice-answers}
For a simple separable unital Villadsen algebra $B$ of the first kind without strict comparison \cite{Vil98}, $D_F\otimes B$ is pure by Seth and Vilalta \cite[Corollary~6.8]{SV26}.
Here pureness means almost unperforation and almost divisibility of the Cuntz semigroup \cite[Section~9]{STW25}.
Since $B$ is stably finite and nuclear, $\Zalg$-absorption would imply strict comparison by \cite[Corollary~4.6]{Ror04}.
Corollary~\ref{cor:slice-questions} therefore gives a negative answer to \cite[Question~6.9]{SV26}.
For the algebra $W$ of \cite[Remark~4.4(i)]{KR15}, the character on $F_\omega(W)$ gives one on $F_\omega(D_F\otimes W)$, answering the question at the end of \cite[Example~4.6]{KR15} affirmatively.
\end{remark}

\section{Crossed products with the same invariants}\label{sec:monodromy}

We now apply the two sides of Lemma~\ref{lem:coset-slice} and the relative hyperbolicity result to automorphisms of $D$.
These examples distinguish property \textup{(SI)} from invariants defined using projections, unitaries and traces.

\subsection{Once-punctured torus bundles}
For an action on a unital algebra with unique trace $\tau$, we say the action is \emph{strongly outer} if every nonidentity element acts by an outer automorphism of the factor $\pi_\tau(A)''$ (see \cite[Section~12]{STW25}).
Let $\alpha\in\operatorname{Aut}(F)$ induce $P\in\mathrm{SL}_2(\mathbb Z)$ on the abelianization of $F$.
Define $\beta\in\operatorname{Aut}(D)$ by $\beta(u_x\otimes z):=u_{\alpha(x)}\otimes z$ and write $B_P:=D\rtimes_{\beta,r}\mathbb Z$.
Nielsen's isomorphism $\operatorname{Out}(F)\cong\mathrm{GL}_2(\mathbb Z)$ \cite[Section~1]{BRW17} shows that $P$ determines this algebra up to isomorphism.
Indeed changing $\alpha$ by an inner automorphism just changes the implementing unitary by a group unitary.

\begin{theorem}\label{thm:monodromy}
Suppose that $P$ has infinite order.
Then $\beta$ generates a strongly outer action and $B_P$ is simple, separable, unital, exact, $\Zalg$-stable and has unique trace.
For every free ultrafilter $\omega$,
\[
       B_P\text{ has property \textup{(SI)} at }\omega
       \quad\Longleftrightarrow\quad |\Tr P|>2 .
\]
\end{theorem}

\begin{proof}
\emph{Structural properties and strong outerness.}
Set $\Gamma:=F\rtimes_\alpha\langle t\rangle$, with $txt^{-1}=\alpha(x)$, and let $\ell\colon\Gamma\to\mathbb Z$ be the homomorphism (which we call the height) with kernel $F$ and $\ell(t)=1$.
The regular representation, in the coordinates $t^j x$, identifies $B_P$ with $A_\Gamma$.
An element $g$ centralizing $F$ would give $P^{\ell(g)}=1$, so would lie in the center of $F$.
Thus $\Gamma$ is $C^*$-simple with unique trace by \cite[Theorems~1.3 and~1.4]{BKKO17}.
Exactness follows from exactness of $D_F$ and amenability of $\mathbb Z$.
Tensoring with $\Zalg$ gives the asserted properties of $B_P$.

Write $\pi_\tau(D)''=L(F)\overline\otimes R$ with $R$ the hyperfinite $\mathrm{II}_1$ factor.
A unitary implementing $\beta^n$ would commute with $1\otimes R$, hence be of the form $w\otimes1$.
Then $w=u_{\alpha^n(y)}wu_y^*$ for $y\in F$.
Its Fourier coefficients are constant on each set $\{\alpha^n(y)xy^{-1}:y\in F\}$.
For $n\ne0$ the image $[x]+(P^n-1)\mathbb Z^2$ of this set in the abelianization is infinite.
Square summability would give $w=0$.

\smallskip\noindent\emph{The hyperbolic case $|\Tr P|>2$.}
The group $\Gamma$ is the fundamental group of the once-punctured torus bundle with monodromy $P$ \cite[Section~1]{BRW17}.
For $|\Tr P|>2$, Thurston's hyperbolization theorem \cite[Theorem~0.1]{Thu98}, \cite[Introduction and Section~6.4]{Ota96} gives a complete finite-volume hyperbolic structure on this bundle (see also \cite[Section~4.4]{Hik06}).
Thus $\Gamma$ is hyperbolic relative to the cusp subgroup $\mathbb Z^2$ \cite[Introduction]{Osi06c}.
It is finitely generated, contains $F$ and is torsion-free by the height homomorphism $\ell$.
Corollary~\ref{cor:relative-si} gives property \textup{(SI)}.

\smallskip\noindent\emph{The parabolic case $|\Tr P|\le2$.}
If $|\Tr P|\le2$, the infinite order assumption forces $|\Tr P|=2$ by Cayley--Hamilton.
The square $P^2$ is nontrivial unipotent.
Completing a primitive fixed vector to an integral basis and using Nielsen's isomorphism, we find a free basis $a,b$ in which $\alpha^2$ differs by an inner automorphism from
\[
                          a\longmapsto ab^k,\qquad b\longmapsto b
                          \qquad(k\ne0).
\]
This automorphism fixes the two noncommuting elements $b,aba^{-1}$.
Some element of height two therefore centralizes a nonabelian subgroup of $F$.

Choose $g$ of least positive height $d$ centralizing a nonabelian subgroup of $F$.
Let $K$ be a free subgroup of rank two in $C_F(g)$ and put $N:=\langle g\rangle$.
Each coset $xN$ has a unique representative with $0\le\ell(x)<d$.
Conjugation by $K$ preserves height, so the stabilizer of this coset is $C_K(x)$.
For $xN\ne N$ this is cyclic when $\ell(x)=0$ and abelian by minimality of $d$ otherwise.
The gap criterion following Lemma~\ref{lem:coset-slice} applies.
Since $N$ is infinite cyclic, that lemma with $B=\Zalg$ proves failure at every $\omega$.
\end{proof}

\begin{remark}\label{rem:parabolic-non-biexact}
In the parabolic case Theorem~\ref{thm:monodromy} provides another negative answer to the question in \cite[p.~3198]{Kir12}, now with a finitely presented group $\Gamma=F\rtimes_\alpha\langle t\rangle$.
Indeed one needs only the two relations describing conjugation of a free basis by $t$.
These groups fall outside Theorem~\ref{thm:analytic}.
Indeed, taking the nonabelian free subgroup $K\le F$ and infinite-order element $g\in\Gamma$ centralizing $K$ from the proof above, a map $\mu$ as in Definition~\ref{def:biexact} would give $\|\mu(g^n)-k\mu(g^n)\|_1\to0$ for every $k\in K$.
Pushing the measures forward by a $K$-equivariant map $\Gamma\to K$ obtained by choosing orbit representatives would contradict nonamenability of $K$.
\end{remark}

\subsection{The Elliott invariant and the Cuntz semigroup}
Here the Elliott invariant consists of the ordered $K_0$-group with order unit, $K_1$, the tracial state space and its pairing with $K_0$.
We use $\mathrm{Cu}(A)$ for Cuntz classes of positive elements in $A\otimes\mathcal K$, where $\mathcal K$ denotes the compact operators, with addition by orthogonal sum.
The scale in the unital case is specified by $[1_A]$.

\begin{corollary}\label{cor:equal-invariants}
For the two matrices
\[
             P_+:=\begin{pmatrix}5&1\\4&1\end{pmatrix},\qquad
             P_-:=\begin{pmatrix}-1&1\\0&-1\end{pmatrix},
\]
the crossed products $B_+:=B_{P_+}$ and $B_-:=B_{P_-}$ have isomorphic Elliott invariants and isomorphic scaled Cuntz semigroups.
Both are pure.
Only $B_+$ has property \textup{(SI)}.
In particular property \textup{(SI)} need not pass to crossed products by strongly outer actions of $\mathbb Z$, even when the action fixes a tensor factor isomorphic to $\Zalg$.
\end{corollary}

\begin{proof}
The first matrix has trace six and the second has trace $-2$ and nontrivial unipotent square.
Both have determinant one and infinite order.
Theorem~\ref{thm:monodromy} gives opposite answers for property \textup{(SI)}.

Apply the Pimsner--Voiculescu sequence for free groups \cite[Theorem~3.5]{PV82} (see \cite[Theorem~10.8.1]{Bla98}) to the trivial action of $F$ on $\Zalg$.
Since $K_0(\Zalg)=\mathbb Z[1]$ and $K_1(\Zalg)=0$ \cite{JS99}, we get
\[
                 K_0(D)=\mathbb Z[1_D],\qquad K_1(D)=\mathbb Z^2.
\]
To see that the two generating unitaries of $D_F$ give a basis of $K_1(D)\cong\mathbb Z^2$, it suffices by naturality for $\mathbb C\to\Zalg$ to verify this in $D_F$ with scalar coefficients.
For either positive generator project onto words ending in that letter.
This projection commutes modulo finite rank with left translations since left multiplication by one letter can change the last letter only at the empty word or on cancellation to it.
Compression of the chosen generator is an isometry missing exactly its one-letter word, and compression of the other generator is unitary.
The two index maps thus send the two classes to the negatives of the standard basis vectors and together give an isomorphism.

It follows that $\beta_*$ acts on $K_1(D)$ by $P$, since the class of a word is its exponent vector.
The matrices $1-P_\pm$ have determinants $-4$ and $4$, respectively, and each has an entry $-1$.
Both have zero kernel and cokernel $\mathbb Z/4$.
Since $1-\beta_*$ vanishes on $K_0(D)$, the Pimsner--Voiculescu exact sequence for $\mathbb Z$ \cite[Theorem~2.4]{PV80} (see \cite[Theorem~10.2.1]{Bla98}) gives
\[
 K_0(B_\pm)=\mathbb Z[1],\qquad
 0\longrightarrow\mathbb Z/4\longrightarrow K_1(B_\pm)
                    \longrightarrow\mathbb Z\longrightarrow0 .
\]
Thus $K_1(B_\pm)\cong\mathbb Z\oplus\mathbb Z/4$ since the quotient is free.
The unique trace fixes the pairing and the order on the group generated by the unit.

For each of $D,B_+,B_-$, stable rank one \cite[Theorem~6.7]{Ror04} gives cancellation, so the projection semigroup is $\mathbb N_0$ with unit class one.
Exactness identifies the normalized $2$-quasitraces with the unique trace.
By \cite[Theorem~8 and Proposition~23]{STW25} all three algebras are pure and their scaled Cuntz semigroups are isomorphic to that of $\Zalg$.
\end{proof}

\begin{corollary}\label{cor:tensor-square}
Both factors of $D\otimes D$ have property \textup{(SI)} and $\mathrm{Cu}(D)\cong\mathrm{Cu}(\Zalg)$, but
\[
                       \mathrm{Cu}(D\otimes D)\not\cong\mathrm{Cu}(\Zalg).
\]
\end{corollary}

\begin{proof}
Since $\Zalg\otimes\Zalg\cong\Zalg$, the square is the reduced crossed product of $D$ by the trivial action of $F$.
The Pimsner--Voiculescu exact sequence for $F$ gives
\[
  0\longrightarrow K_0(D)\longrightarrow K_0(D\otimes D)
       \longrightarrow K_1(D)^{\oplus2}\longrightarrow0.
\]
Thus $K_0(D\otimes D)\cong\mathbb Z^5$.
The square is $A_{F\times F}$, simple by \cite[Theorem~1.4]{BKKO17} and stably finite by its faithful trace.
In each of the two semigroups the compact elements are precisely the projection classes.
Indeed projection classes are compact, and by $\Zalg$-absorption and \cite[Proposition~23(viii)]{STW25} the other summand is $(0,\infty]$, whose elements are increasing suprema of strictly smaller elements.
Any isomorphism of Cuntz semigroups preserves compact elements and therefore induces an isomorphism between the Grothendieck groups of their compact submonoids, which here are $K_0(D\otimes D)\cong\mathbb Z^5$ and $K_0(\Zalg)\cong\mathbb Z$, a contradiction.
\end{proof}

\begin{remark}\label{rem:xcv}
Corollary~\ref{cor:tensor-square} gives a negative answer to the first question in \cite[Problem~XCV]{STW25} with two nonnuclear factors satisfying property~\textup{(SI)}.
Here the square is still $\Zalg$-stable and pure, so the example does not decide the second question about preservation of pureness.
\end{remark}

\section{Pureness and equivariant comparison}\label{sec:actions}

Problem~XCII of \cite{STW25} asks when an outer action of a countable discrete amenable group on a simple separable unital pure $C^*$-algebra has pure crossed product.
We give two sufficient conditions in the unique trace setting.
The first uses comparison in the coefficient algebra.
The second uses property \textup{(SI)} to obtain a fixed central copy of $\Zalg$.

\subsection{Comparison modulo the trace-kernel ideal of $A_\omega$}
For a tracial state $\tau$ write $d_\tau(a):=\lim_n\tau(a^{1/n})$ for the trace of the support of a positive element, with unnormalized matrix extensions.
We say that $A$ has \emph{strict comparison by $\tau$} if $d_\tau(a)<d_\tau(b)$ implies $a\precsim b$ for positive matrices over $A$.
We first prove a comparison result in a quotient, without any comparison hypothesis on $A$.

\begin{lemma}\label{lem:coefficient-quotient}
Let $H$ be a countable discrete amenable group and let $\alpha\colon H\curvearrowright A$ be an action on a simple separable infinite-dimensional unital $C^*$-algebra with unique trace $\tau$.
Write $B:=A\rtimes_{\alpha,r}H$, with unitaries $u_g$, and use $\tau$ also for the canonical trace on $B$.
Assume that $B$ is simple with unique trace or that $\alpha$ is strongly outer.
Put
\[
       P:=C^*(A_\omega,u_g:g\in H)\subset B_\omega,\qquad
       I:=J_A,\qquad J:=\overline{\operatorname{span}}\,PIP .
\]
If $a,b\in B_+$ and $d_\tau(a)<d_\tau(b)$, then $a\precsim b$ in $P/J$.
\end{lemma}

\begin{proof}
\emph{Relative commutant and quotient embedding.}
In the tracial GNS representation put $M:=A''$, $N:=B''$ and $R_0:=M'\cap N$, and let $E_{R_0}\colon N\to R_0$ be the unique $\tau$-preserving conditional expectation.
The factor $M$ is diffuse.
For $x\in R_0$ its Fourier coefficients satisfy $yx_g=x_g\alpha_g(y)$ for $y\in M$.
Thus $x_g^*x_g$ and $x_gx_g^*$ are scalar, so every nonzero coefficient is a multiple of a unitary implementing $\alpha_g^{-1}$.
In particular, for each $g\in H$ the $g$-th Fourier coefficient space of $R_0$ has dimension at most one, and $R_0=\mathbb C$ under strong outerness.
Hence $N$ is a factor in both cases, by extremality of $\tau$ in the first case.

Set $Q:=M^\omega$.
The map $A_\omega\to Q$ is onto by Kaplansky density and has kernel $I$.
The map $P\to N^\omega$ kills $J$ and induces an embedding of $P/J$.
Indeed the covariant pair gives surjections
\[
       Q\rtimes_{\alpha^\omega}H\longrightarrow P/J
                  \longrightarrow C^*(Q,u_g:g\in H)\subset N^\omega .
\]
The first crossed product agrees with its reduced version by amenability, and the composite preserves the faithful trace given by the canonical conditional expectation onto $Q$, by Fourier orthogonality.
Moreover every approximate identity for $I$ is one for $J$, since the $u_g$ normalize $I$ and $J=\overline{\operatorname{span}}\,IP$.

\smallskip\noindent\emph{Free semicircular variables over $R_0$.}
We will use finitely many standard semicircular elements in $Q$ which, together with $N$, are free over $R_0$ in $N^\omega$.
Here freeness means that alternating products of centered letters from distinct consecutive algebras have zero conditional expectation.
We explain the application of Popa's relative independence theorem \cite[Theorem~0.1(a), Sections~1.5--1.6]{Pop14}.
For every nonzero projection $p\in M$ the powers $v_n$ of a Haar unitary in $pMp$ tend weakly to zero and satisfy
\[
                    \|E_{R_0}(x v_n y)\|_2\longrightarrow0
                    \qquad(x,y\in N).
\]
Indeed for Fourier polynomials only finitely many degrees occur, each contributing at most one scalar normal functional of $v_n$ by the coefficient computation.
Approximation in $2$-norm, first of $x$ and then of $y$, gives the assertion.
This verifies the nonembedding criterion of \cite[(1.5.1)]{Pop14} in every corner.

The relative commutant of $Q$ in $N^\omega$ is $R_0^\omega$.
The expectation $E$ onto it restricts to $E_{R_0}$ on $N$ and to the scalar trace on $Q$.
Suppose we have chosen $s_1,\ldots,s_m$ so that $P_m:=W^*(N,s_1,\ldots,s_m)$ satisfies $E(P_m)\subset R_0$, starting with $P_0=N$.
Apply Popa's theorem to the closed linear span of a countable set dense in the unit ball of $P_m\cap\ker E$ for the $2$-norm.
It gives a diffuse abelian algebra in $Q$ whose centered elements alternate with these centered letters to give words of expectation zero.
The same holds for all centered letters of $P_m$ by bounded approximation.
Choose $s_{m+1}$ in the new algebra with law $(2\pi)^{-1}\sqrt{4-t^2}\,dt$ on $[-2,2]$.
Since $R_0$ commutes with $s_{m+1}$, moving its coefficients past the new letters gives freeness of $W^*(R_0,s_{m+1})$ and $P_m$ over $R_0$.
Expanding words into centered letters and expectations gives $E(P_{m+1})\subset R_0$, completing the induction.

\smallskip\noindent\emph{Decomposition $s_i=L_i+L_i^*$.}
On the GNS Hilbert space of the von Neumann algebra generated by $N$ and these variables $s_i$ we have
\[
       s_i=L_i+L_i^*,\qquad L_i^*xL_j=\delta_{ij}E_{R_0}(x)
                              \quad(x\in N).
\]
To see this, use the orthonormal polynomials $p_0=1$, $p_1(t)=t$ and $p_{k+1}(t)=tp_k(t)-p_{k-1}(t)$ of the semicircle law.
Let $\mathcal K_i$ be the closed span of $R_0$ and the reduced words not starting in the $i$th variable.
This GNS Hilbert space is the orthogonal sum of $p_k(s_i)\mathcal K_i$ for $k\ge0$, since $E(p_k(s_i)p_l(s_i))=\delta_{kl}1$ and the letters in a reduced word are centered.
Define $L_i$ by sending $p_k(s_i)\xi$ to $p_{k+1}(s_i)\xi$ for $\xi\in\mathcal K_i$.
These isometries have orthogonal ranges and commute with $R_0$.
The recurrence gives the first identity, and multiplication by a centered letter in $N$ sends every such range orthogonally to all the ranges, giving the second.

\smallskip\noindent\emph{Comparison via Dixmier averaging.}
Fix $\delta>0$ and write $c:=(a-\delta)_+$.
Choose $0\le e\le1$ in the hereditary $C^*$-subalgebra generated by $a$ with $ec=c$, and $0\le z\le1$ in the hereditary $C^*$-subalgebra generated by $b$ with $\tau(z)>\tau(e^2)$, using roots of $b$ after normalization.
Choose $\epsilon>0$ with $2\epsilon<\tau(z)-\tau(e^2)$.
There are unitaries $v_1,\ldots,v_l\in B$ with
\[
       \left\|l^{-1}\sum_j E_{R_0}(v_j^*xv_j)-\tau(x)1\right\|
                   <\epsilon\qquad(x=z,e^2).
\]
For $R_0=\mathbb C$ take $v_1=1$.
Otherwise apply the Dixmier property of a simple unital algebra with unique trace \cite[Theorem~1.1]{ART17}, averaging the two elements successively and approximating the weights by rationals.

Take $l^2$ variables as above and put
\[
       T:=l^{-1}\sum_{j,k} v_j s_{jk}v_k^*\in P/J,\qquad
       C:=l^{-1}\sum_{j,k} v_j L_{jk}v_k^*,\qquad Y:=T-C .
\]
Only $T$ needs to belong to the quotient.
On the same GNS Hilbert space the identities above give
\[
 C^*xC=YxY^*=l^{-2}\sum_{j,k}v_k E_{R_0}(v_j^*xv_j)v_k^* .
\]
Thus $C^*zC\ge(\tau(z)-\epsilon)1$ and $\|Ye\|^2=\|Ye^2Y^*\|\le\tau(e^2)+\epsilon$.
For every vector $\xi$, writing $T=C+Y$ and using $ec^{1/2}=c^{1/2}$ together with the reverse triangle inequality $\|z^{1/2}Tc^{1/2}\xi\|\ge\|z^{1/2}Cc^{1/2}\xi\|-\|z^{1/2}Yc^{1/2}\xi\|$, we obtain
\[
 \|z^{1/2}Tc^{1/2}\xi\|
 \ge\left(\sqrt{\tau(z)-\epsilon}-\sqrt{\tau(e^2)+\epsilon}\right)
                                                    \|c^{1/2}\xi\|.
\]
The coefficient is positive.
Since the tracial GNS representation of the algebra generated by $N$ and the variables is faithful, $c$ is dominated in $P/J$ by a scalar multiple of $c^{1/2}T^*zTc^{1/2}$.
Thus $c\precsim b$, and we let $\delta$ tend to zero.
\end{proof}

\begin{theorem}\label{thm:pure-action}
Under the hypotheses of Lemma~\ref{lem:coefficient-quotient}, $B$ is simple with unique trace, and strict comparison by the trace passes from $A$ to $B$.
In particular, if $A$ is pure and every normalized $2$-quasitrace on $A$ is its trace, then $B$ is pure.
\end{theorem}

\begin{proof}
We may apply the lemma after amplification by any fixed matrix size, using the normalized trace on both matrices.
Indeed the action on matrices is strongly outer whenever the original action is, since an implementer would commute with the scalar matrix units.
We retain the notation $A,B$ at a common matrix size and write $M:=\pi_\tau(A)''$ for the GNS von Neumann algebra of $A$.

Let $a,b$ be positive contractions with $d_\tau(a)<d_\tau(b)$.
Given $\eta>0$ lift a comparison in the quotient to $v\in P$ with $\|a-v^*bv+J\|<\eta$.
Take a positive contraction $p\in I$ with
\[
      \|(1-p)(a-v^*bv)(1-p)\|<\eta,\qquad
      \|[p,a^{1/2}]\|<\eta/2.
\]
Indeed an approximate identity of $I$ works for $J$.
Convex combinations of tails give the second estimate since the strong limit in the universal representation is the central support projection of $J$ and the commutators converge weakly to zero.
It follows that
\[
 \|a-(1-p)v^*bv(1-p)-a^{1/2}(2p-p^2)a^{1/2}\|<2\eta .
\]

\smallskip\noindent\emph{Simplicity and uniqueness of trace.}
First every nonzero $b$ dominates in comparison a nonzero $h\in A_+$.
Take $a\in A_+$ of norm one with $d_\tau(a)<d_\tau(b)$, using arbitrarily many orthogonal nonzero elements in $A$.
Choose $\eta<1/4$.
The image of $(1-p)a(1-p)$ in $M^\omega$ has norm one.
At a coordinate where its norm is above $1/2$ and the first estimate holds with error below $1/4$, its cut at $1/4$ gives the desired $h$.
This proves simplicity since $A$ is simple (compare Kishimoto's theorem \cite[Theorem~3.1]{Kis81}, which gives simplicity directly from outerness).
Under strong outerness any tracial state $\varphi$ on $B$ restricts to $\tau$ on $A$, and $a\mapsto\varphi(au_g)$ is bounded in $2$-norm by Cauchy--Schwarz.
Its representing vector $y\in L^2(M)$, written so that $\varphi(au_g)=\tau(ay)$, satisfies $ya=\alpha_g(a)y$ by cyclicity.
The spectral projections of $y^*y$ are central in $M$.
Thus a nonzero vector would implement $\alpha_g$ up to a scalar, impossible for $g\ne1$.
This proves uniqueness of trace.

\smallskip\noindent\emph{Lifting strict comparison.}
Now suppose that $A$ has strict comparison by its trace.
Choose $x$ of norm one in the positive part of the hereditary $C^*$-subalgebra generated by $b$ with $d_\tau(x)<d_\tau(b)-d_\tau(a)$.
Indeed no nonzero hereditary subalgebra has a minimal projection, so it contains arbitrarily many mutually orthogonal positive contractions of norm one.
Put $f:=\min(2x,1)$, $b_0:=(1-f)b(1-f)$ and $b_1:=(x-1/2)_+$.
The last two elements are orthogonal and $b_1\ne0$.
The range of $(1-f)b^{1/2}$ loses at most $d_\tau(x)$ in dimension inside the support of $b$, so $d_\tau(b_0)>d_\tau(a)$.
Find $0\ne h\in A_+$ with $h\precsim_B b_1$ as above.

Apply the approximation to $a,b_0$ and lift $p$ to positive contractions $p_n\in A$ and $v$ to a bounded sequence $(v_n)$ in $B$.
Then $w_n:=(2p_n-p_n^2-\eta)_+$ satisfies $d_\tau(w_n)\le2\tau(p_n)/\eta\to_\omega0$.
Thus $w_n\precsim_A h$ on a set in $\omega$.
At a coordinate in this set with approximation error below $2\eta$, replace $2p_n-p_n^2$ by $w_n$ at cost at most $\eta$, obtaining $\|a-(1-p_n)v_n^*b_0v_n(1-p_n)-a^{1/2}w_na^{1/2}\|<3\eta$.
Standard Cuntz comparison and orthogonality then give
\[
                   (a-3\eta)_+\precsim_B b_0\oplus h
                     \precsim_B b_0\oplus b_1\precsim_B b .
\]
Letting $\eta$ decrease to zero proves comparison in every matrix size.

\smallskip\noindent\emph{Pureness.}
Finally assume the pureness and quasitrace hypotheses on $A$.
By \cite[Proposition~23]{STW25} we have strict comparison by $\tau$ in $A$ and hence in $B$.
Every normalized $2$-quasitrace $\rho$ on $B$ has $d_\rho=d_\tau$ on finite matrices.
Indeed, for any positive matrix $a$ over $B$ and integers $p,q\ge0$, $m\ge1$ with $p/m<d_\tau(a)<q/m$, strict comparison by $\tau$ yields $1_p\precsim a^{\oplus m}\precsim 1_q$, hence $p/m\le d_\rho(a)\le q/m$; letting $m\to\infty$ gives $d_\rho(a)=d_\tau(a)$.
Applying this to all positive cuts and integrating gives $\rho=\tau$.
Finite corner approximation gives comparison on the stabilization, since each positive cut of the source is dominated by a finite compression and the ranks of finite compressions of the target increase to its rank.
All ranks almost occur in $A$ by the same proposition.
With a single normalized quasitrace this means density of ranks among positive real numbers, which passes to $B$ by inclusion.
Another application of \cite[Proposition~23]{STW25} gives pureness.
\end{proof}

\subsection{From ordinary to equivariant property (SI)}
We next ask when the witness itself can be chosen invariant.
Throughout this subsection $A$ is simple, separable and unital with unique trace $\tau$, and $\alpha\colon H\curvearrowright A$ is an action of a countable discrete amenable group.
Write $M:=\pi_\tau(A)''$ and $N_\omega:=M^\omega\cap M'$.
We use $\alpha$ also for the induced actions and write $(\cdot)^\alpha$ for their fixed-point subalgebras.

\begin{definition}\label{def:equivariant-si}
We say that $\alpha$ has \emph{equivariant property \textup{(SI)}} at $\omega$ if each admissible pair $e,f\in F_\omega(A)^\alpha$ admits $s\in F_\omega(A)^\alpha$ with $s^*s=e$ and $fs=s$.
\end{definition}

We use the tracial conditions of \cite[Definitions~5.1 and~5.3 and Remark~5.2]{SW25} at $1_A$, where the only normalized limit trace is $\tau_\omega$.
In particular, being tracially null means membership in $J_A$ as defined in Section~\ref{sec:prelim}.
In the nuclear setting, Szab\'o proved that every amenable action on a non-elementary separable simple nuclear $C^*$-algebra with strict comparison has equivariant property \textup{(SI)} \cite[Theorem~B and Corollary~4.3]{Sza21}, \cite[Theorem~3.2 and Corollary~3.3]{Sza23}.
Without assuming nuclearity of $A$, the next theorem upgrades ordinary property \textup{(SI)} to equivariant property \textup{(SI)} under faithfulness on $N_\omega$.

\begin{theorem}\label{thm:invariant-witness}
Suppose $A$ absorbs $\Zalg$ and has property \textup{(SI)} at $\omega$.
If the action on $N_\omega$ is faithful, then $\alpha$ has equivariant property \textup{(SI)} at $\omega$ and is equivariantly $\Zalg$-stable.
Every intermediate $C^*$-algebra $A\subseteq C\subseteq A\rtimes_{\alpha,r}H$ absorbs $\Zalg$.
In particular the crossed product is pure.
\end{theorem}

\begin{proof}
\emph{Equivariant property \textup{(SI)}.}
The factor $M$ is McDuff since $A$ absorbs $\Zalg$, and has separable predual.
Consider the Bernoulli shift on $\overline{\bigotimes}_{H\times\mathbb N}M_2$ with its product trace, tensored with the trivial action on the hyperfinite $\mathrm{II}_1$ factor.
This action on the hyperfinite factor is outer.
Indeed a nonidentity element moves a rank-one projection at the identity in each $\mathbb N$-indexed copy $\overline{\bigotimes}_{H\times\{k\}}M_2$ by a fixed positive $2$-norm.
An implementing unitary could be approximated in $2$-norm using only finitely many $\mathbb N$-indexed copies and the trivial factor.
By \cite[Remark~1.2 and Theorem~3.11(ii)]{SW24}, applied with trivial normal subgroup, the action on $M$ absorbs this model up to cocycle conjugacy.
Cocycle unitaries act trivially on central sequences, so we may use the tensor product model in $N_\omega$.
In particular $N_\omega^\alpha$ contains unital copies of every matrix algebra from the tail of the trivial factor.

Take an invariant admissible pair $e,f$.
Write $\bar f$ for the image of $f$ under the surjective quotient map $F_\omega(A)\to N_\omega$ with kernel $F_\omega(A)\cap J_A$ \cite[Theorem~3.3]{KR14}.
The invariant projection $p:=\mathbf1_{\{1\}}(\bar f)$ has trace $\lim_m\tau_\omega(f^m)>0$.
For each finite nonempty $S\subset H$ there is a nonzero projection $q\le p$ with pairwise orthogonal $S$-translates.
Indeed, inside a single $\mathbb N$-indexed copy $\overline{\bigotimes}_{H\times\{k\}}M_2$, place the rank-one diagonal projection $e_{11}$ at the identity and $e_{22}$ at each element of $S^{-1}S\setminus\{1\}$ in the corresponding $M_2$ tensor factors.
The resulting projection has trace $2^{-|S^{-1}S|}$ and disjoint $S$-translates.
At coordinate $n$ choose $k>n$ beyond the indices needed to approximate a representative $p_n$ of $p$ within $1/n$ in $2$-norm.
The sequence defines $r\in N_\omega$ commuting with $p$, and tensor independence gives $\tau_\omega(pr)=\tau_\omega(p)\tau_\omega(r)>0$.
Take $q:=pr$.

Lift $q$ to a positive contraction $x\in F_\omega(A)$.
For $h\in S^{-1}S\setminus\{1\}$ the elements $x\alpha_h(x)$, as well as $(1-f)x$, belong to $J_A$.
By \cite[Proposition~4.6]{KR14} choose a positive contraction $z\in J_A$ commuting with $A,x,f$ and the indicated translates and acting as a unit on these errors.
Then $d:=(1-z)x$ satisfies $fd=d$ and $d\alpha_h(d)=0$, since $d\alpha_h(x)=0$ and $0\le\alpha_h(d)\le\alpha_h(x)$.
All positive powers of $d$ have trace $\tau_\omega(q)>0$.
Ordinary property \textup{(SI)} gives $s\in F_\omega(A)$ with $s^*s=e$ and $ds=s$.

For a finite $L\subset H$ choose a finite nonempty F{\o}lner set $K$ for $L$ and perform this construction with $S:=K\cup LK$.
Following the averaging argument of \cite[Proposition~4.11(1)]{GH18}, put
\[
                         v:=|K|^{-1/2}\sum_{g\in K}\alpha_g(s).
\]
We have $fs=s$ and hence $f\alpha_g(s)=\alpha_g(s)$.
For distinct $g,k\in S$ orthogonality of the translates of $d$ gives $\alpha_g(s)^*\alpha_k(s)=0$.
Consequently
\[
             v^*v=e,\qquad fv=v,\qquad
             \|\alpha_h(v)-v\|^2=\frac{|hK\triangle K|}{|K|}\|e\|
                                  \quad(h\in L).
\]
Exhausting $H$ and taking the F{\o}lner errors to zero, diagonal selection including commutators with $A$ gives the invariant witness.

\smallskip\noindent\emph{Equivariant $\Zalg$-stability and intermediate algebras.}
We now lift the fixed matrix algebras using only the trace $\tau$.
Put $\mathcal F:=F_\omega(A)$ and $I:=\mathcal F\cap J_A$, so that $\mathcal F/I\cong N_\omega$ by \cite[Theorem~3.3]{KR14}.
Fix $n\ge2$ and a unital $*$-homomorphism $\psi\colon M_n\to N_\omega^\alpha$.
Lifting the positive matrix $[\psi(e_{ij})]$ to a positive element of $M_n(\mathcal F)$ gives a completely positive lift $\phi_0\colon M_n\to\mathcal F$.
For $b:=\max\{1,\phi_0(1)\}^{-1/2}$ defined by functional calculus, $\phi(x):=b\phi_0(x)b$ is a completely positive contraction lifting $\psi$, since $b+I=1$.

Let $E\subset\mathcal F$ be the separable unital $C^*$-algebra generated by the $H$-translates of $\phi(M_n)$.
By \cite[Proposition~4.6]{KR14} there is a positive contraction $z_0\in I\cap E'$ acting as a unit on $E\cap I$.
Since $E$ and $I$ are invariant, every translate of $z_0$ has the same properties.
Averages over a F{\o}lner sequence therefore have these properties and are asymptotically invariant in norm.
Diagonal selection gives an invariant positive contraction $z\in I\cap E'$ acting as a unit on $E\cap I$ (compare \cite[Proposition~7.3]{GHV22}).
Here we impose the commutator conditions on dense subsets of $A$ and $E$, the unit condition on a dense subset of $E\cap I$, invariance under $H$ and $\tau_\omega(z^2)=0$.

Both $\alpha_h(\phi(x))-\phi(x)$ and $\phi(x)\phi(y)-\phi(xy)$ lie in $E\cap I$ for $h\in H$ and $x,y\in M_n$.
Thus $\theta(x):=(1-z)\phi(x)$ defines a completely positive contraction into $\mathcal F^\alpha$ lifting $\psi$.
It has order zero since $\theta(x)\theta(y)=(1-z)^2\phi(xy)$.
We have $1-\theta(1)\in I$ and $\tau_\omega(\theta(e_{11})^m)=1/n$ for every $m\ge1$.
Equivariant property \textup{(SI)} gives $s\in \mathcal F^\alpha$ with
\[
                  s^*s=1-\theta(1),\qquad \theta(e_{11})s=s .
\]
We finish as in the proof of \cite[Theorem~5.4]{SW25}.
Using \cite[Proposition~5.1]{RW10}, these relations give a unital $*$-homomorphism $I_{n,n+1}\to\mathcal F^\alpha$ from the dimension-drop algebra $I_{n,n+1}$ of Section~\ref{b:drop}.
Since this holds for every $n\ge2$, diagonal selection along a dimension-drop inductive limit for $\Zalg$ gives a unital copy of $\Zalg$ in $\mathcal F^\alpha$, and hence also in the equivariant central sequence algebra $(A_\infty\cap A')^\alpha$ defined modulo $c_0$-sequences.
By \cite[Corollary~3.8]{Sza18}, this yields equivariant $\Zalg$-stability, that is, absorption of the trivial action on $\Zalg$ up to cocycle conjugacy.

This copy of $\Zalg$ commutes with $A$ and the implementing unitaries and hence lies in $F_\omega(C)$ for every intermediate $C$.
Such $C$ is unital and separable, so \cite[Theorem~2.5]{KR15} gives $\Zalg$-absorption.
Faithfulness on $N_\omega$ implies strong outerness since inner automorphisms of $M$ act trivially on $N_\omega$.
The crossed product is therefore simple by Theorem~\ref{thm:pure-action} and stably finite by its faithful trace, so \cite[Proposition~23]{STW25} gives pureness.
\end{proof}

\begin{example}\label{ex:bernoulli-shift}
For any countable discrete amenable group $H$ and $D=D_F\otimes\Zalg$, realize $D$ as $D_F\otimes\bigotimes_{H\times\mathbb N}\Zalg$ and let $H$ shift the first index of the tensor factors, fixing $D_F$.
Place a nonzero trace-zero self-adjoint element of $\Zalg$ at $(1,n)$ in coordinate $n$.
This gives an element of $N_\omega$ orthogonal in $L^2$ to each of its nonidentity translates.
Thus Theorems~\ref{thm:hyp} and~\ref{thm:invariant-witness} apply to this action on $D$.
\end{example}

\begin{remark}\label{rem:central-kernel}
For the strongly outer actions of Theorem~\ref{thm:monodromy} the entire group acts trivially on $N_\omega$.
Indeed the conjugation gap on $\ell^2(F\setminus\{1\})$, amplified by $L^2(R)$, forces each central sequence in $L(F)\overline\otimes R$ to agree in $2$-norm along $\omega$ with its expectation onto $1\otimes R$, which is fixed pointwise.
Thus strong outerness alone does not give the projections used above.
The failure of ordinary property \textup{(SI)} for $B_-$ concerns central sequences in the crossed product.
It leaves open whether the action on $D$ has equivariant property \textup{(SI)}.
More generally, can the faithfulness hypothesis in Theorem~\ref{thm:invariant-witness} be removed for the equivariant property \textup{(SI)} conclusion?
\end{remark}

\bibliographystyle{alpha}
\bibliography{references}

@article{AD02,
  author = {Anantharaman-Delaroche, Claire},
  title = {Amenability and exactness for dynamical systems and their {$C^*$}-algebras},
  journal = {Trans. Amer. Math. Soc.},
  volume = {354},
  year = {2002},
  pages = {4153--4178},
  eprint = {math/0005014},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/math/0005014},
}

@article{AM15,
  author = {Antol{\'i}n, Yago and Minasyan, Ashot},
  title = {Tits alternatives for graph products},
  journal = {J. Reine Angew. Math.},
  volume = {704},
  year = {2015},
  pages = {55--83},
  doi = {10.1515/crelle-2013-0062},
  eprint = {1111.2448},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1515/crelle-2013-0062},
}

@article{ART17,
  author = {Archbold, Robert and Robert, Leonel and Tikuisis, Aaron},
  title = {The {Dixmier} property and tracial states for {$C^*$}-algebras},
  journal = {J. Funct. Anal.},
  volume = {273},
  number = {8},
  pages = {2655--2718},
  year = {2017},
  doi = {10.1016/j.jfa.2017.06.026},
  eprint = {1611.08263},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/1611.08263v2},
}

@article{Arv69,
  author = {Arveson, William B.},
  title = {Subalgebras of {$C^*$}-algebras},
  journal = {Acta Math.},
  year = {1969},
  volume = {123},
  pages = {141--224},
  doi = {10.1007/BF02392388},
  url = {https://doi.org/10.1007/BF02392388},
}

@article{BC24,
  author = {Borst, Matthijs and Caspers, Martijn},
  title = {Classification of right-angled {Coxeter} groups with a strongly solid von {Neumann} algebra},
  journal = {J. Math. Pures Appl. (9)},
  volume = {189},
  year = {2024},
  pages = {103591},
  doi = {10.1016/j.matpur.2024.103591},
  eprint = {2310.14988},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1016/j.matpur.2024.103591},
}

@misc{BGO25,
  author = {Blufstein, Mart{\'i}n and Goldman, Katherine and Oyakawa, Koichi},
  title = {Strong solidity classification of {Coxeter} groups},
  year = {2025},
  eprint = {2511.20559},
  archiveprefix = {arXiv},
  doi = {10.48550/arXiv.2511.20559},
  url = {https://arxiv.org/abs/2511.20559},
  howpublished = {preprint, \href{https://arxiv.org/abs/2511.20559}{arXiv:2511.20559}},
}

@book{BH99,
  author = {Bridson, Martin R. and Haefliger, Andr{\'e}},
  title = {Metric Spaces of Non-Positive Curvature},
  series = {Grundlehren der mathematischen Wissenschaften},
  volume = {319},
  publisher = {Springer-Verlag},
  address = {Berlin},
  year = {1999},
  doi = {10.1007/978-3-662-12494-9},
  url = {https://doi.org/10.1007/978-3-662-12494-9},
}

@article{BK18,
  author = {Bryder, Rasmus Sylvester and Kennedy, Matthew},
  title = {Reduced twisted crossed products over {$C^*$}-simple groups},
  journal = {Int. Math. Res. Not. IMRN},
  year = {2018},
  volume = {2018},
  number = {6},
  pages = {1638--1655},
  doi = {10.1093/imrn/rnw296},
  eprint = {1602.01533},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1093/imrn/rnw296},
}

@article{BKKO17,
  author = {Breuillard, Emmanuel and Kalantar, Mehrdad and Kennedy, Matthew and Ozawa, Narutaka},
  title = {{$C^*$}-simplicity and the unique trace property for discrete groups},
  journal = {Publ. Math. Inst. Hautes {\'E}tudes Sci.},
  year = {2017},
  volume = {126},
  pages = {35--71},
  doi = {10.1007/s10240-017-0091-2},
  eprint = {1410.2518},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://www.numdam.org/item/PMIHES_2017__126__35_0/},
}

@book{Bla98,
  author = {Blackadar, Bruce},
  title = {{$K$}-Theory for Operator Algebras},
  edition = {Second},
  address = {Cambridge},
  publisher = {Cambridge University Press},
  series = {Mathematical Sciences Research Institute Publications},
  volume = {5},
  year = {1998},
  url = {https://www.bruceblackadar.com/Mathematics/book6.pdf},
}

@book{BO08,
  author = {Brown, Nathanial P. and Ozawa, Narutaka},
  title = {{$C^*$}-Algebras and Finite-Dimensional Approximations},
  series = {Graduate Studies in Mathematics},
  volume = {88},
  publisher = {American Mathematical Society},
  address = {Providence, RI},
  year = {2008},
  isbn = {978-0-8218-4381-9},
  doi = {10.1090/gsm/088},
  url = {https://doi.org/10.1090/gsm/088},
}

@misc{BR26,
  author = {Blackadar, Bruce and R{\o}rdam, Mikael},
  title = {On the {OpenAI} resolution of the quasitrace problem for {$C^*$}-algebras},
  year = {2026},
  eprint = {2612.08292},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2612.08292},
  url = {https://arxiv.org/abs/2612.08292},
  howpublished = {preprint, \href{https://arxiv.org/abs/2612.08292}{arXiv:2612.08292}},
}

@article{BRW17,
  author = {Bridson, Martin R. and Reid, Alan W. and Wilton, Henry},
  title = {Profinite rigidity and surface bundles over the circle},
  journal = {Bull. Lond. Math. Soc.},
  volume = {49},
  number = {5},
  pages = {831--841},
  year = {2017},
  doi = {10.1112/blms.12076},
  eprint = {1610.02410},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/1610.02410v2},
}

@article{BW13,
  author = {Bigdely, Hadi and Wise, Daniel T.},
  title = {Quasiconvexity and relatively hyperbolic groups that split},
  journal = {Michigan Math. J.},
  year = {2013},
  volume = {62},
  number = {2},
  pages = {387--406},
  doi = {10.1307/mmj/1370870378},
  eprint = {1211.1993},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1307/mmj/1370870378},
}

@article{CF17,
  author = {Caspers, Martijn and Fima, Pierre},
  title = {Graph products of operator algebras},
  journal = {J. Noncommut. Geom.},
  volume = {11},
  number = {1},
  year = {2017},
  pages = {367--411},
  doi = {10.4171/JNCG/11-1-9},
  eprint = {1411.2799},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.4171/JNCG/11-1-9},
}

@article{CH89,
  author = {Cowling, Michael and Haagerup, Uffe},
  title = {Completely bounded multipliers of the {Fourier} algebra of a simple {Lie} group of real rank one},
  journal = {Invent. Math.},
  volume = {96},
  number = {3},
  year = {1989},
  pages = {507--549},
  doi = {10.1007/BF01393695},
}

@article{CHR13,
  author = {Ciobanu, Laura and Holt, Derek F. and Rees, Sarah},
  title = {Rapid decay is preserved by graph products},
  journal = {J. Topol. Anal.},
  volume = {5},
  number = {2},
  pages = {225--237},
  year = {2013},
  doi = {10.1142/S1793525313500052},
  eprint = {1110.6831},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/1110.6831v1},
}

@article{CM14,
  author = {Collins, Beno{\^\i}t and Male, Camille},
  title = {The strong asymptotic freeness of {Haar} and deterministic matrices},
  journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
  year = {2014},
  volume = {47},
  number = {1},
  pages = {147--163},
  doi = {10.24033/asens.2211},
  eprint = {1105.4345},
  archiveprefix = {arXiv},
  url = {https://www.numdam.org/articles/10.24033/asens.2211/},
}

@article{CS94,
  author = {Christensen, Erik and Sinclair, Allan M.},
  title = {On von {Neumann} algebras which are complemented subspaces of {$B(H)$}},
  journal = {J. Funct. Anal.},
  year = {1994},
  volume = {122},
  number = {1},
  pages = {91--102},
  doi = {10.1006/jfan.1994.1063},
  eprint = {funct-an/9212002},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1006/jfan.1994.1063},
}

@article{Dah03,
  author = {Dahmani, Fran{\c c}ois},
  title = {Combination of convergence groups},
  journal = {Geom. Topol.},
  year = {2003},
  volume = {7},
  number = {2},
  pages = {933--963},
  doi = {10.2140/gt.2003.7.933},
  eprint = {math/0203258},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.2140/gt.2003.7.933},
}

@article{DGO17,
  author = {Dahmani, Fran{\c c}ois and Guirardel, Vincent and Osin, Denis},
  title = {Hyperbolically embedded subgroups and rotating families in groups acting on hyperbolic spaces},
  journal = {Mem. Amer. Math. Soc.},
  year = {2017},
  volume = {245},
  number = {1156},
  pages = {v+152},
  doi = {10.1090/memo/1156},
  eprint = {1111.7048},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1090/memo/1156},
}

@article{Eff75,
  author = {Effros, Edward G.},
  title = {Property {$\Gamma$} and inner amenability},
  journal = {Proc. Amer. Math. Soc.},
  year = {1975},
  volume = {47},
  number = {2},
  pages = {483--486},
  doi = {10.1090/S0002-9939-1975-0355626-6},
  url = {https://doi.org/10.1090/S0002-9939-1975-0355626-6},
}

@article{GH10,
  author = {Guentner, Erik and Higson, Nigel},
  title = {Weak amenability of {CAT(0)}-cubical groups},
  journal = {Geom. Dedicata},
  year = {2010},
  volume = {148},
  number = {1},
  pages = {137--156},
  doi = {10.1007/s10711-009-9408-8},
  eprint = {math/0702568},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1007/s10711-009-9408-8},
}

@misc{GH18,
  author = {Gardella, Eusebio and Hirshberg, Ilan},
  title = {Strongly outer actions of amenable groups on {$\mathcal Z$}-stable {$C^*$}-algebras},
  year = {2018},
  eprint = {1811.00447},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.1811.00447},
  url = {https://arxiv.org/abs/1811.00447},
  howpublished = {preprint, \href{https://arxiv.org/abs/1811.00447}{arXiv:1811.00447}},
}

@article{GHV22,
  author = {Gardella, Eusebio and Hirshberg, Ilan and Vaccaro, Andrea},
  title = {Strongly outer actions of amenable groups on {$\mathcal Z$}-stable nuclear {$C^*$}-algebras},
  journal = {J. Math. Pures Appl. (9)},
  year = {2022},
  volume = {162},
  pages = {76--123},
  doi = {10.1016/j.matpur.2022.04.003},
  eprint = {2110.14387},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1016/j.matpur.2022.04.003},
}

@phdthesis{Gre90,
  author = {Green, Elisabeth R.},
  title = {Graph products of groups},
  school = {University of Leeds},
  year = {1990},
  url = {https://etheses.whiterose.ac.uk/id/eprint/236/},
}

@incollection{Gro87,
  author = {Gromov, Mikhail},
  title = {Hyperbolic groups},
  booktitle = {Essays in Group Theory},
  editor = {Gersten, S. M.},
  series = {Mathematical Sciences Research Institute Publications},
  volume = {8},
  publisher = {Springer},
  address = {New York},
  year = {1987},
  pages = {75--263},
  doi = {10.1007/978-1-4613-9586-7_3},
  url = {https://doi.org/10.1007/978-1-4613-9586-7_3},
}

@article{GRT26,
  author = {Guentner, Erik and Reckwerdt, Eric and Tessera, Romain},
  title = {Proper actions and weak amenability of classical relatively hyperbolic groups},
  journal = {Ann. Inst. Fourier (Grenoble)},
  year = {2026},
  volume = {76},
  number = {4},
  pages = {1369--1399},
  doi = {10.5802/aif.3737},
  url = {https://aif.centre-mersenne.org/articles/10.5802/aif.3737/},
}

@article{Hik06,
  author = {Hikami, Kazuhiro},
  title = {Generalized volume conjecture and the {$A$}-polynomials: {The} {Neumann}--{Zagier} potential function as a classical limit of the partition function},
  journal = {J. Geom. Phys.},
  volume = {57},
  number = {9},
  pages = {1895--1940},
  year = {2007},
  doi = {10.1016/j.geomphys.2007.03.008},
  eprint = {math/0604094},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/math/0604094v1},
}

@misc{Hos26,
  author = {Hoshino, Taisuke},
  title = {Relative bi-exactness and structural results for graph-wreath product von {Neumann} algebras},
  year = {2026},
  eprint = {2601.18185},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2601.18185},
  url = {https://arxiv.org/abs/2601.18185},
  howpublished = {preprint, \href{https://arxiv.org/abs/2601.18185}{arXiv:2601.18185}},
}

@article{Hru10,
  author = {Hruska, G. Christopher},
  title = {Relative hyperbolicity and relative quasiconvexity for countable groups},
  journal = {Algebr. Geom. Topol.},
  volume = {10},
  year = {2010},
  pages = {1807--1856},
  doi = {10.2140/agt.2010.10.1807},
  eprint = {0801.4596},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/0801.4596v3},
}

@article{IS19,
  author = {Ioana, Adrian and Spaas, Pieter},
  title = {A class of {$\mathrm{II}_1$} factors with a unique {McDuff} decomposition},
  journal = {Math. Ann.},
  volume = {375},
  year = {2019},
  pages = {177--212},
  doi = {10.1007/s00208-019-01862-z},
  eprint = {1808.02965},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/1808.02965v1},
}

@article{JS99,
  author = {Jiang, Xinhui and Su, Hongbing},
  title = {On a simple unital projectionless {$C^*$}-algebra},
  journal = {Amer. J. Math.},
  volume = {121},
  number = {2},
  year = {1999},
  pages = {359--413},
  doi = {10.1353/ajm.1999.0012},
  url = {https://muse.jhu.edu/pub/1/article/837/summary},
}

@article{Kap01,
  author = {Kapovich, Ilya},
  title = {The combination theorem and quasiconvexity},
  journal = {Internat. J. Algebra Comput.},
  volume = {11},
  number = {2},
  pages = {185--216},
  year = {2001},
  doi = {10.1142/S0218196701000553},
  url = {https://doi.org/10.1142/S0218196701000553},
}

@misc{KEY26,
  author = {Kunnawalkam Elayavalli, Srivatsav and Yang, Zhiyuan},
  title = {Relative biexactness and mixing in von {Neumann} algebras},
  year = {2026},
  eprint = {2606.11571},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2606.11571},
  url = {https://arxiv.org/abs/2606.11571},
  howpublished = {preprint, \href{https://arxiv.org/abs/2606.11571}{arXiv:2606.11571}},
}

@incollection{Kir12,
  author = {Kirchberg, Eberhard},
  title = {Central sequences of {$C^*$}-algebras and tensorial absorption of {$\mathcal Z$}},
  booktitle = {{$C^*$}-Algebras, Dynamics, and Classification},
  series = {Oberwolfach Reports},
  number = {52/2012},
  address = {Oberwolfach},
  publisher = {Mathematisches Forschungsinstitut Oberwolfach},
  year = {2012},
  pages = {3193--3199},
  doi = {10.4171/OWR/2012/52},
  url = {https://publications.mfo.de/bitstream/handle/mfo/3323/OWR_2012_52.pdf?isAllowed=y&sequence=1},
}

@article{Kis81,
  author = {Kishimoto, Akitaka},
  title = {Outer automorphisms and reduced crossed products of simple {$C^*$}-algebras},
  journal = {Comm. Math. Phys.},
  year = {1981},
  volume = {81},
  number = {3},
  pages = {429--435},
  doi = {10.1007/BF01209077},
  url = {https://doi.org/10.1007/BF01209077},
}

@article{KP00,
  author = {Kirchberg, Eberhard and Phillips, N. Christopher},
  title = {Embedding of exact {$C^*$}-algebras in the {Cuntz} algebra {$\mathcal O_2$}},
  journal = {J. Reine Angew. Math.},
  year = {2000},
  volume = {525},
  pages = {17--53},
  doi = {10.1515/crll.2000.065},
  eprint = {funct-an/9712002},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1515/crll.2000.065},
}

@article{KR14,
  author = {Kirchberg, Eberhard and R{\o}rdam, Mikael},
  title = {Central sequence {$C^*$}-algebras and tensorial absorption of the {Jiang--Su} algebra},
  journal = {J. Reine Angew. Math.},
  volume = {695},
  year = {2014},
  pages = {175--214},
  doi = {10.1515/crelle-2012-0118},
  eprint = {1209.5311},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/1209.5311v5},
}

@article{KR15,
  author = {Kirchberg, Eberhard and R{\o}rdam, Mikael},
  title = {When central sequence {$C^*$}-algebras have characters},
  journal = {Internat. J. Math.},
  volume = {26},
  number = {7},
  pages = {1550049},
  year = {2015},
  doi = {10.1142/S0129167X15500494},
  eprint = {1409.1395},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/1409.1395v2},
}

@article{KW99,
  author = {Kirchberg, Eberhard and Wassermann, Simon},
  title = {Exact groups and continuous bundles of {$C^*$}-algebras},
  journal = {Math. Ann.},
  year = {1999},
  volume = {315},
  number = {2},
  pages = {169--203},
  doi = {10.1007/s002080050364},
  url = {https://doi.org/10.1007/s002080050364},
}

@article{Lan73,
  author = {Lance, Christopher},
  title = {On nuclear {$C^*$}-algebras},
  journal = {J. Funct. Anal.},
  year = {1973},
  volume = {12},
  number = {2},
  pages = {157--176},
  doi = {10.1016/0022-1236(73)90021-9},
  url = {https://doi.org/10.1016/0022-1236(73)90021-9},
}

@misc{MR23,
  author = {Milh{\o}j, Henning Olai and R{\o}rdam, Mikael},
  title = {Around traces and quasitraces},
  year = {2023},
  eprint = {2309.17412},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2309.17412},
  url = {https://arxiv.org/abs/2309.17412},
  howpublished = {preprint, \href{https://arxiv.org/abs/2309.17412}{arXiv:2309.17412}},
}

@article{MS12,
  author = {Matui, Hiroki and Sato, Yasuhiko},
  title = {Strict comparison and {$\mathcal Z$}-absorption of nuclear {$C^*$}-algebras},
  journal = {Acta Math.},
  volume = {209},
  pages = {179--196},
  year = {2012},
  eprint = {1111.1637},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/1111.1637},
}

@article{Osi06c,
  author = {Osin, Denis V.},
  title = {Peripheral fillings of relatively hyperbolic groups},
  journal = {Invent. Math.},
  volume = {167},
  number = {2},
  pages = {295--326},
  year = {2007},
  doi = {10.1007/s00222-006-0012-3},
  eprint = {math/0510195},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/math/0510195v3},
}

@article{Osi16,
  author = {Osin, Denis},
  title = {Acylindrically hyperbolic groups},
  journal = {Trans. Amer. Math. Soc.},
  year = {2016},
  volume = {368},
  number = {2},
  pages = {851--888},
  doi = {10.1090/tran/6343},
  eprint = {1304.1246},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1090/tran/6343},
}

@book{Ota96,
  author = {Otal, Jean-Pierre},
  title = {Le th{\'e}or{\`e}me d'hyperbolisation pour les vari{\'e}t{\'e}s fibr{\'e}es de dimension 3},
  series = {Ast{\'e}risque},
  volume = {235},
  publisher = {Soci{\'e}t{\'e} Math{\'e}matique de France},
  address = {Paris},
  year = {1996},
  url = {https://www.numdam.org/item/AST_1996__235__R1_0/},
}

@misc{Oya24,
  author = {Oyakawa, Koichi},
  title = {Infinite graph product of groups {II}: Analytic properties},
  year = {2024},
  eprint = {2412.18313},
  archiveprefix = {arXiv},
  doi = {10.48550/arXiv.2412.18313},
  url = {https://arxiv.org/abs/2412.18313},
  howpublished = {preprint, \href{https://arxiv.org/abs/2412.18313}{arXiv:2412.18313}},
}

@article{Oza00,
  author = {Ozawa, Narutaka},
  title = {Amenable actions and exactness for discrete groups},
  journal = {C. R. Acad. Sci. Paris S{\'e}r. I Math.},
  year = {2000},
  volume = {330},
  number = {8},
  pages = {691--695},
  doi = {10.1016/S0764-4442(00)00248-2},
  eprint = {math/0002185},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1016/S0764-4442(00)00248-2},
}

@article{Oza04,
  author = {Ozawa, Narutaka},
  title = {Solid von {Neumann} algebras},
  journal = {Acta Math.},
  year = {2004},
  volume = {192},
  number = {1},
  pages = {111--117},
  doi = {10.1007/BF02441087},
  eprint = {math/0302082},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1007/BF02441087},
}

@article{Oza06b,
  author = {Ozawa, Narutaka},
  title = {Boundary amenability of relatively hyperbolic groups},
  journal = {Topology Appl.},
  year = {2006},
  volume = {153},
  number = {14},
  pages = {2624--2630},
  doi = {10.1016/j.topol.2005.11.001},
  eprint = {math/0501555},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1016/j.topol.2005.11.001},
}

@article{Oza08,
  author = {Ozawa, Narutaka},
  title = {Weak amenability of hyperbolic groups},
  journal = {Groups Geom. Dyn.},
  year = {2008},
  volume = {2},
  pages = {271--280},
  doi = {10.4171/GGD/40},
  eprint = {0704.1635},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.4171/GGD/40},
}

@book{Pis20,
  author = {Pisier, Gilles},
  title = {Tensor Products of {$C^*$}-Algebras and Operator Spaces: The {Connes}--{Kirchberg} Problem},
  publisher = {Cambridge University Press},
  address = {Cambridge},
  year = {2020},
  isbn = {9781108479011},
  doi = {10.1017/9781108782081},
  url = {https://doi.org/10.1017/9781108782081},
}

@article{Pis22,
  author = {Pisier, Gilles},
  title = {On the lifting property for {$C^*$}-algebras},
  journal = {J. Noncommut. Geom.},
  year = {2022},
  volume = {16},
  number = {3},
  pages = {967--1006},
  doi = {10.4171/JNCG/473},
  eprint = {2009.12911},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.4171/JNCG/473},
}

@article{Pop14,
  author = {Popa, Sorin},
  title = {Independence properties in subalgebras of ultraproduct {$\mathrm{II}_1$} factors},
  journal = {J. Funct. Anal.},
  year = {2014},
  volume = {266},
  number = {9},
  pages = {5818--5846},
  doi = {10.1016/j.jfa.2014.02.004},
  eprint = {1308.3982},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1016/j.jfa.2014.02.004},
}

@article{PS79,
  author = {Paschke, William L. and Salinas, Norberto},
  title = {{$C^*$}-algebras associated with free products of groups},
  journal = {Pacific J. Math.},
  year = {1979},
  volume = {82},
  number = {1},
  pages = {211--221},
  doi = {10.2140/pjm.1979.82.211},
  url = {https://doi.org/10.2140/pjm.1979.82.211},
}

@article{PTV25,
  author = {Perera, Francesc and Thiel, Hannes and Vilalta, Eduard},
  title = {Centrally pure {$C^*$}-algebras},
  journal = {J. Funct. Anal.},
  year = {2026},
  volume = {291},
  number = {8},
  pages = {111578},
  eprint = {2512.17261},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.1016/j.jfa.2026.111578},
  url = {https://arxiv.org/abs/2512.17261v1},
}

@article{PV14,
  author = {Popa, Sorin and Vaes, Stefaan},
  title = {Unique {Cartan} decomposition for {$\mathrm{II}_1$} factors arising from arbitrary actions of hyperbolic groups},
  journal = {J. Reine Angew. Math.},
  year = {2014},
  volume = {694},
  pages = {215--239},
  doi = {10.1515/crelle-2012-0104},
  eprint = {1201.2824},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1515/crelle-2012-0104},
}

@article{PV80,
  author = {Pimsner, Mihai and Voiculescu, Dan},
  title = {Exact sequences for {$K$}-groups and {Ext}-groups of certain cross-product {$C^*$}-algebras},
  journal = {J. Operator Theory},
  volume = {4},
  number = {1},
  pages = {93--118},
  year = {1980},
  url = {https://www.theta.ro/jot/archive/1980-004-001/1980-004-001-005.pdf},
}

@article{PV82,
  author = {Pimsner, Mihai and Voiculescu, Dan},
  title = {{$K$}-groups of reduced crossed products by free groups},
  journal = {J. Operator Theory},
  volume = {8},
  number = {1},
  pages = {131--156},
  year = {1982},
  url = {https://www.theta.ro/jot/archive/1982-008-001/1982-008-001-006.pdf},
}

@article{Rec17,
  author = {Reckwerdt, Eric},
  title = {Weak amenability is stable under graph products},
  journal = {J. Lond. Math. Soc. (2)},
  volume = {96},
  number = {1},
  pages = {133--155},
  year = {2017},
  doi = {10.1112/jlms.12054},
  eprint = {1511.04645},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/1511.04645v3},
}

@article{Ror04,
  author = {R{{\o}}rdam, Mikael},
  title = {The stable and the real rank of {$\mathcal Z$}-absorbing {$C^*$}-algebras},
  journal = {Internat. J. Math.},
  volume = {15},
  number = {10},
  year = {2004},
  pages = {1065--1084},
  doi = {10.1142/S0129167X04002661},
  eprint = {math/0408020},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/math/0408020v2},
}

@article{RW10,
  author = {R{\o}rdam, Mikael and Winter, Wilhelm},
  title = {The {Jiang--Su} algebra revisited},
  journal = {J. Reine Angew. Math.},
  volume = {642},
  pages = {129--155},
  year = {2010},
  doi = {10.1515/crelle.2010.039},
  eprint = {0801.2259},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://doi.org/10.1515/crelle.2010.039},
}

@article{Sat09,
  author = {Sato, Yasuhiko},
  title = {Certain aperiodic automorphisms of unital simple projectionless {$C^*$}-algebras},
  journal = {Internat. J. Math.},
  volume = {20},
  number = {10},
  pages = {1233--1261},
  year = {2009},
  doi = {10.1142/S0129167X09005741},
  eprint = {0807.4761},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/0807.4761v1},
}

@article{Sat10,
  author = {Sato, Yasuhiko},
  title = {The {Rohlin} property for automorphisms of the {Jiang--Su} algebra},
  journal = {J. Funct. Anal.},
  volume = {259},
  number = {2},
  pages = {453--476},
  year = {2010},
  doi = {10.1016/j.jfa.2010.04.006},
  eprint = {0908.0135},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://arxiv.org/abs/0908.0135v1},
}

@book{Ser80,
  author = {Serre, Jean-Pierre},
  title = {Trees},
  publisher = {Springer-Verlag},
  address = {Berlin, Heidelberg},
  year = {1980},
  isbn = {9783540101031},
  doi = {10.1007/978-3-642-61856-7},
  url = {https://doi.org/10.1007/978-3-642-61856-7},
  note = {Translated from the French by John Stillwell.},
}

@misc{STW25,
  author = {Schafhauser, Christopher and Tikuisis, Aaron and White, Stuart},
  title = {Nuclear {$C^*$}-algebras: 99 problems},
  year = {2025},
  eprint = {2506.10902},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2506.10902},
  url = {https://arxiv.org/abs/2506.10902},
  howpublished = {preprint, \href{https://arxiv.org/abs/2506.10902}{arXiv:2506.10902}},
}

@article{SV26,
  author = {Seth, Apurva and Vilalta, Eduard},
  title = {Continuous functions over a pure {$C^*$}-algebra},
  journal = {Int. Math. Res. Not. IMRN},
  volume = {2026},
  number = {24},
  pages = {rnag304},
  year = {2026},
  doi = {10.1093/imrn/rnag304},
  eprint = {2602.14809},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/2602.14809v2},
}

@article{SW24,
  author = {Szab{\'o}, G{\'a}bor and Wouters, Lise},
  title = {Dynamical {McDuff}-type properties for group actions on von {Neumann} algebras},
  journal = {J. Inst. Math. Jussieu},
  year = {2024},
  volume = {23},
  number = {6},
  pages = {2593--2629},
  doi = {10.1017/S1474748024000057},
  eprint = {2301.11748},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/2301.11748v3},
}

@article{SW25,
  author = {Szab{\'o}, G{\'a}bor and Wouters, Lise},
  title = {Equivariant property {Gamma} and the tracial local-to-global principle for {$C^*$}-dynamics},
  journal = {Anal. PDE},
  year = {2025},
  volume = {18},
  number = {6},
  pages = {1385--1432},
  doi = {10.2140/apde.2025.18.1385},
  eprint = {2301.12846},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/2301.12846v3},
}

@article{Sza18,
  author = {Szab{\'o}, G{\'a}bor},
  title = {Strongly self-absorbing {$C^*$}-dynamical systems},
  journal = {Trans. Amer. Math. Soc.},
  volume = {370},
  number = {1},
  pages = {99--130},
  year = {2018},
  doi = {10.1090/tran/6931},
  eprint = {1509.08380},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  url = {https://doi.org/10.1090/tran/6931},
}

@article{Sza21,
  author = {Szab{\'o}, G{\'a}bor},
  title = {Equivariant property {(SI)} revisited},
  journal = {Anal. PDE},
  year = {2021},
  volume = {14},
  number = {4},
  pages = {1199--1232},
  doi = {10.2140/apde.2021.14.1199},
  eprint = {1904.10897},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.2140/apde.2021.14.1199},
}

@misc{Sza23,
  author = {Szab{\'o}, G{\'a}bor},
  title = {Equivariant property {(SI)} revisited, {II}},
  year = {2023},
  eprint = {2308.08878},
  archiveprefix = {arXiv},
  primaryclass = {math.OA},
  doi = {10.48550/arXiv.2308.08878},
  url = {https://arxiv.org/abs/2308.08878},
  howpublished = {preprint, \href{https://arxiv.org/abs/2308.08878}{arXiv:2308.08878}},
}

@misc{Thu98,
  author = {Thurston, William P.},
  title = {Hyperbolic structures on 3-manifolds, {II}: Surface groups and 3-manifolds which fiber over the circle},
  year = {1998},
  eprint = {math/9801045},
  archiveprefix = {arXiv},
  primaryclass = {math.GT},
  url = {https://arxiv.org/abs/math/9801045},
  howpublished = {preprint, \href{https://arxiv.org/abs/math/9801045}{arXiv:math/9801045}},
}

@article{TW07,
  author = {Toms, Andrew S. and Winter, Wilhelm},
  title = {Strongly self-absorbing {$C^*$}-algebras},
  journal = {Trans. Amer. Math. Soc.},
  volume = {359},
  number = {8},
  year = {2007},
  pages = {3999--4029},
  doi = {10.1090/S0002-9947-07-04140-9},
  eprint = {math/0502211},
  archiveprefix = {arXiv},
  url = {https://doi.org/10.1090/S0002-9947-07-04140-9},
}

@article{Vil98,
  author = {Villadsen, Jesper},
  title = {Simple {$C^*$}-algebras with perforation},
  journal = {J. Funct. Anal.},
  volume = {154},
  number = {1},
  year = {1998},
  pages = {110--116},
  doi = {10.1006/jfan.1997.3168},
  url = {https://doi.org/10.1006/jfan.1997.3168},
}

@article{Was76,
  author = {Wassermann, Simon},
  title = {On tensor products of certain group {$C^*$}-algebras},
  journal = {J. Funct. Anal.},
  volume = {23},
  number = {3},
  pages = {239--254},
  year = {1976},
  doi = {10.1016/0022-1236(76)90050-1},
  url = {https://doi.org/10.1016/0022-1236(76)90050-1},
}
\end{document}